\documentclass[11pt,a4paper,twoside]{article}
\usepackage[width=153mm,top=28mm,bottom=28mm,headheight=15pt,headsep=7.5mm,footskip=12mm,centering]{geometry}
\usepackage{iftex}
\ifPDFTeX
  \usepackage[T1]{fontenc}
  \usepackage{lmodern}
  \input{glyphtounicode}
\fi
\usepackage{amsmath,amssymb,amsthm,mathtools,needspace,fancyhdr,booktabs,microtype}
\usepackage[unicode,hypertexnames=false,hidelinks,bookmarksnumbered,bookmarksopen,bookmarksopenlevel=1]{hyperref}
\hypersetup{pdftitle={Highly supersymmetric backgrounds of eleven-dimensional supergravity},pdfauthor={Bodi Shaibat},pdfsubject={Mathematical physics}}
\allowdisplaybreaks[1]
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{\mbox{arXiv:#1}}}
\newcommand{\pub}[2]{\href{https://doi.org/#1}{#2}}
\makeatletter
\renewcommand{\section}{\@startsection{section}{1}{0pt}{-3ex plus -.7ex minus -.2ex}{1.35ex plus .25ex}{\normalfont\large\bfseries\raggedright}}
\renewcommand{\subsection}{\@startsection{subsection}{2}{0pt}{-2.7ex plus -.7ex minus -.2ex}{1ex plus .2ex}{\normalfont\normalsize\bfseries\raggedright}}
\renewcommand{\@seccntformat}[1]{\csname the#1\endcsname.\enspace}
\renewcommand{\l@section}[2]{\@dottedtocline{1}{0pt}{1.75em}{#1}{#2}}
\renewcommand{\tableofcontents}{\par\medskip\centerline{\normalsize\bfseries Contents}\smallskip\begingroup\small\@starttoc{toc}\endgroup}
\makeatother
\newtheorem{theorem}{Theorem}

\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\Spin}{\operatorname{Spin}}
\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\sub}[1]{\par\smallskip\needspace{3\baselineskip}\noindent\textit{#1.}\quad}

\newcommand{\ad}{\operatorname{ad}}
\newcommand{\id}{\mathbf1}
\newcommand{\one}{\mathbf1}
\newcommand{\op}{\mathrm{op}}
\newcommand{\eqn}[1]{\hyperref[eq:#1]{(\ref*{eq:#1})}}
\newcommand{\stepref}[1]{\hyperref[step:#1]{\S\ref*{step:#1}}}
\newcommand{\rstep}[2]{\hyperref[step:#1]{\S\S\ref*{step:#1}}--\hyperref[step:#2]{\ref*{step:#2}}}
\newcommand{\claim}[2]{\par\needspace{5\baselineskip}\subsection{#2}\label{step:#1}}
\hypersetup{bookmarksdepth=2}
\begin{document}
\thispagestyle{plain}
\pdfbookmark[0]{Local classification}{first}
\begin{center}
{\LARGE\bfseries Highly supersymmetric backgrounds of\\[3pt] eleven-dimensional supergravity\par}
\vspace{10pt}
{\large Bodi Shaibat\par}
\vspace{4pt}
{\small Undergraduate student, UNSW Sydney\par}
\end{center}
\begin{abstract}
Which local geometries in eleven-dimensional supergravity admit more than sixteen independent real Killing spinors?
We propose an exhaustive list for smooth bosonic solutions of the classical source-free equations. Apart from the maximally supersymmetric backgrounds, the list consists of plane waves and three magnetic G\"odel families. The waves are parametrised by a three-form on Euclidean nine-space and a unit spinor. A finite linear test counts the supersymmetries, including when the flux rotates. For nonmaximal backgrounds, we use the isotropy of the spinor currents to obtain either a parallel null vector or a stationary metric with flat orbit space. The wave parameters can describe the same background more than once.
\end{abstract}

\section{Introduction}
A plane wave can have exactly seventeen Killing spinors. A G\"odel universe can have eighteen. The first metric admits a parallel null vector. The second has a rotating timelike field. Why should every nonmaximal solution with more than half the supersymmetry have one of these two forms?

Consider a point $o$ in an oriented and time-oriented Lorentzian spin manifold of dimension eleven. Write $N$ for the real dimension of the space of germs of Killing spinors at $o$. We count solutions on a neighbourhood, so the question is insensitive to global identifications. The fields to be classified are the metric and the four-form together.

\begin{theorem}[Proposed local classification]\label{thm:main}
Let $(g,F)$ be a smooth bosonic solution of the classical source-free equations \eqn{HA1}. If $N>16$, then, locally at $o$, one of the following holds.
\begin{enumerate}
\item The background is maximally supersymmetric.
\item In a parallel transverse frame the background is a plane wave of the form \eqn{4}, constructed from a nonzero three-form and a unit real spinor as in \eqn{2}--\eqn{3}. The spacetime flux in \eqn{HA1} is $F=-\mathcal F$ in the notation of \eqn{4}.
\item The background has the metric and four-form \eqn{GD1} with one of the three rows of \eqn{GD2}, including its nonzero scale. The respective counts are $20$, $20$ and $18$.
\end{enumerate}
Conversely every entry has $N>16$. For the waves the exact count is given by \eqn{19}.
\end{theorem}
\medskip
\noindent{\footnotesize\itshape Draft, 1 January 2027.}

\clearpage
\noindent The maximal plane wave occurs in the first two entries. The four maximal geometries are Minkowski space, the two Freund--Rubin products $\mathrm{AdS}_4\times S^7$ and $\mathrm{AdS}_7\times S^4$, and the maximally supersymmetric wave, with their standard fluxes and allowed scales \cite{Max}. A choice of extra spinor marks a wave. Forgetting the mark can identify different inputs. Theorem~\ref{thm:main} gives representatives and a counting procedure. A description of the quotient of the parameter space, or a list of all integers attained by the counting procedure, would require further work.

\sub{A consequence for the flux}
For a nonmaximal solution on the proposed list there is a nonzero causal vector $v$ with $\iota_v F=0$. On a wave take $\partial_v$ in the coordinates of \eqn{4}. On the stationary metrics take the unit time in \eqn{GD1}. The maximal solutions also have a nontrivial contraction kernel, although it need not contain a causal vector. Thus injectivity of $v\mapsto\iota_vF$ at one point would force $N\le16$. Section~\ref{sec:edge} exhibits equality.

\sub{The role of the earlier gap result}
Our earlier preprint \cite{Gap} concerns $N>24$. It proposes that only Michelson's wave \cite{Michelson} and the maximal solutions occur there. Here we retain the full wave family, including its time dependence. The reduction to the list does not use uniqueness at $26$ or exclusion of $25$. The wave calculation is restated with the conventions needed for both branches of this proof.
\tableofcontents

\clearpage
\subsection*{Why the threshold is sixteen}
The spinor bundle has real rank $32$. At a point the kernel of Clifford multiplication by a nonzero null vector $p$ has dimension $16$. If $W$ is the space of values of Killing spinors, then
\[
            \dim(W\cap\ker\Gamma_p)\geq N-16.
\]
For $N>16$ we can therefore choose a nonzero spinor $s$ in this intersection for \emph{each} null direction. Its vector current is causal, nonzero and perpendicular to $p$, so it lies on that very ray. We need no continuous choice of $s$.

Here is one use of this observation. Let $K$ be the current of $s$, and let $v$ be a vector field invariant under the currents. At the chosen point $g(K,K)$ reaches its maximum of zero. Since $[v,K]=0$,
\[
                g(\nabla_Kv,K)=\tfrac12 v\big(g(K,K)\big)=0.
\]
The symmetric part of $\nabla v$ thus vanishes on the null cone as a quadratic form. It is proportional to the metric. If $v$ has constant nonzero length the multiple is zero, so $v$ is Killing. This argument produces a symmetry of the metric. A later step must still produce a \emph{current} whose action on the Killing spinors vanishes.

\subsection*{Relation to previous work}
Local homogeneity above half supersymmetry follows from the span of the Dirac currents \cite{FH}. The spinorial description of these currents and their brackets is developed in \cite{FMP,FS,GP}. Santi's reconstruction theorem \cite[Theorem~6]{Santi} identifies the geometric problem with one about algebraic symbols. The task here is to identify which local metrics and fluxes actually occur. Di Bella, de Graaf and Santi \cite[Theorem~1.2]{DGS} prove local maximality for $N>26$ when the four-form has Euclidean support of rank at most six. Our starting assumptions allow arbitrary support and rank.

The examples suggest two different problems. Earlier studies of extra supersymmetry on waves include \cite{BMO,GH,Michelson,OS}. Rotation of the flux makes it necessary to transport the spinor as well as to solve an algebraic equation at one point. In the stationary case Harmark and Takayanagi \cite{HT} gave the three examples in \eqn{GD2}. Here the problem is to derive the stationary metric and then justify simultaneous reduction of its rotation and flux. Section~\ref{sec:boundary} also treats their five-rotation question at the threshold itself, with the metric fixed.

\subsection*{What a measurement at one point misses}
Consider two homogeneous waves with the same metric and, in a common parallel frame, the same initial flux and first derivative of the flux. Even these data need not determine $N$. In the example in \stepref{NW7} the initial equations leave four extra spinors for every value of a real parameter $h$. At $h=0$ the spinor evolution preserves all four. At every $h\ne0$ it carries each nonzero candidate out of the allowed subspace. The count changes from twenty to sixteen. This is why the wave entry of Theorem~\ref{thm:main} includes the transport test.
\clearpage
\subsection*{How the proof fits together}
Take the Lie algebra spanned by the vector currents of local Killing spinors. Those fields that vanish at $o$ act on the tangent space by their first derivatives. We divide the argument according to whether the connected group they generate there is bounded. This distinction concerns the linear action at a point. It requires no complete group action on spacetime.

\sub{The null branch}
A parallel null vector forces either flatness or pure radiation by two components of the Einstein equation. Section~\ref{sec:theorem} starts directly from pure radiation. It gives the wave construction, proves its converse and counts spinors. One can read this part independently after the conventions in Section~\ref{sec:shared}.

\sub{Unbounded isotropy}
Sections~\ref{sec:chart} and~\ref{sec:lift} pass to a limit in null frames. The limiting equations constrain the zero-weight part of the four-form. The hard step is the return to the original fields. A spinor with two nonzero components can survive even when neither component separately describes a solution. We keep the map between these components in the magnetic and electric cases.

\sub{Bounded isotropy}
Sections~\ref{sec:null}--\ref{sec:rank} begin with an invariant time direction. For $17\leq N\leq22$ the intermediate goal is \eqn{HA22}. Either a parallel null vector exists or one can choose a central timelike current acting trivially on all of $W$. The argument at $N\geq23$ is shorter. In particular the low counts cannot be handled by simply continuing a high-dimensional rank estimate.

\sub{The stationary branch}
With a central time in hand, Sections~\ref{sec:pair} and~\ref{sec:invariant} deal with additional invariant directions. The rotation formula \eqn{CC23} retains the action on the orthogonal complement of the spinor projection. The three-dimensional case uses both columns of a spinor and allows a graph over a proper subspace. Sections~\ref{sec:moving} and~\ref{sec:triangles} use the null rays a second time, to bound the curvature of the remaining homogeneous factor. This leads to a flat base. Sections~\ref{sec:godel} and~\ref{sec:nondiagonal} then restrict the flux and count the solutions.

The argument is assembled in Section~\ref{sec:verdict}. The two results at $N=16$ that follow have separate hypotheses. Neither is needed for the main reduction.

\sub{Where the curvature bound enters}
Let $u$ be the unit time selected in the stationary case. What remains of the spatial base after splitting off the flat directions is a homogeneous factor $H$. The field equations give
\[
        {\rm Scal}_{H}=-\tfrac12|\iota_uF|^2 .
\]
The right side is nonpositive. In general a compact homogeneous space can also have negative scalar curvature. The missing information comes from the currents. Every null ray occurs as a square, so the corresponding positive functionals determine a full unit ball in the dual of the remaining tangent space. Invariance of the cone of positive functionals constrains the metric coefficients in each root triangle. The resulting curvature sum is strictly positive if $H$ has positive dimension. Thus $H$ disappears and the electric component vanishes with it.

\medskip
\noindent{\small\textit{MSC 2020.} 83E50, 53C50, 17B66.\quad
\textit{Keywords.} Killing spinors, plane waves, G\"odel metrics.}
\clearpage

\par\needspace{10\baselineskip}
\section{Local spinors and the isotropy of their currents}\label{sec:shared}
We fix the signs in the spinor equation before taking any limit. The same signs will enter the magnetic examples at the end of the argument.

\claim{HA1}{Inputs and conventions}

Use a smooth bosonic solution of the classical
source-free equations in signature $(-,+,\ldots,+)$.
Put $W$ equal to the space of all real local
Killing spinor germs, also identified with
their values at $o$ since evaluation is
injective. Throughout $N=\dim W>16$.
We identify vectors and covectors using the metric.
With increasing blades counted once, the
equations used here are
\[
\begin{split}
 dF=0,\quad &d{*}F+F\wedge F/2=0,\qquad
 {\rm Ric}(v,w)=
 \tfrac12(\iota_v F,\iota_w F)-\tfrac16 |F|^2g(v,w),\\
 \nabla_v s=\beta_v s,\quad
 &24\beta_v=\Gamma_v\Gamma(F)-3\Gamma(F)\Gamma_v,\qquad
 \Gamma_v^2=g(v,v).
\end{split}                                                     \tag{1}\label{eq:HA1}
\]
Use the convention of \stepref{GD2}, $\Gamma(t)=-\Gamma_1\cdots
\Gamma_{10}$ in a positive orthonormal frame
with unit time $t$ first. In the wave argument
use $\mathcal F=-F$ to compare the spin equations
with \stepref{NW1}. At that interface $F\wedge F=0$.
This change of convention for the spin equation
does not authorise reversing only $F$ in the
general field equations.

Use the skew Majorana form $C$, chosen so the
current $g(\kappa(s,s'),v)=C(s,\Gamma_v s')$
has future causal diagonal. For instance in a
unit time metric on spinors the temporal component
is the spin norm squared and a unit spatial
component is the quadratic form of the symmetric
involution $\Gamma(t)\Gamma(x)$.
Majorana adjoint on grade $j$ has sign
$(-1)^{j(j+1)/2}$. For $K=[s,s']=\kappa(s,s')$
and $A_K v=\nabla_v K$ the derivative is skew, with
\[
 g(A_K v,w)=\tfrac16 C\big(s,\big[
  \Gamma(v\wedge w\wedge F)
            -2\Gamma(\iota_v\iota_w F)\big]s'\big).             \tag{2}\label{eq:HA2}
\]
Indeed $12\beta_v=-\Gamma(v\wedge F)+
2\Gamma(\iota_v F)$. In $\Gamma_w\beta_v$
only grades six and two contribute to the
symmetric bilinear. For $Z=v\wedge w$ the
bracketed operator in \eqn{HA2} is equivalently
\[
    L_Z-3R_Z,\qquad L_Z=\tfrac12\{\Gamma(Z),\Gamma(F)\},
             \qquad R_Z=\Gamma(\iota_v\iota_w F).
\]
The order of contractions matters. These are
linear tests on bivectors. If a given test
vanishes for all combinations of currents with
value zero, its bilinear is a vector gamma
pairing on $W$, by linear factorisation.

We use the actual current superalgebra,
with even part $\mathfrak g$ the span of
currents as fields, linear isotropy
$\mathfrak h$ the kernel of evaluation, and
\[
   [K,s]=M_Ks=(\beta_{K_o}-\rho(A_K))s,\qquad
   [\rho(A),\Gamma_x]=\Gamma_{Ax}.
\]
For the infinitesimal rotation
$(v\wedge w)x=(v,x)w-(w,x)v$, $v\perp w$,
the lift is $-\Gamma_v\Gamma_w/2$. Equivariance
and the three-odd Jacobi identity are used in
their full field form \eqn{CC1}. See
\href{https://arxiv.org/pdf/hep-th/0409170}{%
Figueroa-O'Farrill, Meessen and Philip, section 4}.
Flux invariance by the currents follows from
$d\,C(s,\Gamma_{(2)}s)=\iota_K F$ for $K=[s,s]$
and closure, with a direct check in \stepref{HI1}.
\stepref{HI2} below verifies the bracket signs algebraically. Hence the spinorial Lie derivatives
do preserve $W$ for these fields.
Local flows suffice. A finite basis of germs is
defined on a common neighbourhood. Identities
of germs and their brackets can be used there
after shrinking. Killing fields are determined
by value and first derivative by the Jacobi
equation on geodesics.

The current values span. Otherwise a nonzero
vector annihilates every square. For a non-null
vector the Clifford pairing is nondegenerate on
the real 32, and for a null vector semidefinite
of rank sixteen. Neither admits a totally null
space of dimension $N$. In particular the
currents act transitively locally. All algebraic
data at a point preserved by these flows propagate.
The spinor values at nearby points are transported
as a plane because the space of fields spanned
by the chosen solutions is stable under the
infinitesimal actions. It also realises the full
germ count locally by local transitivity.
For each real null line there is a nonzero
member of $W$ annihilated by its Clifford
generator, by dimension. Its square has that
direction by causality.

Any vector fixed by $\mathfrak h$ has an
extension $v$ invariant under the currents
by transport under their local group. Locally
one may use a section in the group and the
connected isotropy near the identity. Its
derivative $T_v$ satisfies
\[
 T_v\kappa(s,s')=\kappa(\beta_v s,s')
                              +\kappa(s,\beta_v s') .          \tag{3}\label{eq:HA3}
\]
Indeed $\nabla_K v=\nabla_v K$. For a null value $K_o$ of a
spinor square the function $g(K,K)$ is
everywhere nonpositive and attains zero
at $o$. Thus
\[
 g(T_vK_o,K_o)=g(\nabla_vK,K)_o
               =\tfrac12 v(g(K,K))_o=0 .
\]
The local maximum is essential. The Killing
equation by itself need not give this derivative.
Every null ray is attained up to sign and scale.
Testing the symmetric part of $g(T_v-,-)$ on
$t+x$ and $t-x$ for every spatial unit $x$
kills its mixed part and makes the spatial
diagonal constant on the sphere. Polarisation
therefore makes $T_v$ skew plus a scalar.
For non-null $v$ the scalar vanishes since
$g(T_v v,v)=0$ by constant norm. No flux invariance
of an arbitrary invariant field follows just
from this observation.

Two exits are used repeatedly. If $F$ is zero
at one point it vanishes throughout a patch
and the parallel currents give flatness.
For a nonzero simple four-form with
nondegenerate support, \eqn{HA2} has zero mixed
components between the support and its
orthogonal complement. Since all currents
preserve the form, this forces $\nabla F=0$.
Every supercovariant curvature operator is now
a spin bivector. Indeed on either factor
$\beta_v$ is a fixed multiple of
$\Gamma_v\Gamma(F)$, with $\Gamma(F)$ of
scalar square anticommuting on the support
and commuting on its complement. Commutators
are bivectors within each factor and vanish
across the two. A spin bivector annihilating
$W$ is zero by infinitesimal equivariance of
the spanning current values. Thus the connection
is flat and all 32 germs exist. If instead
there is a parallel null vector, the two
Einstein contractions in \stepref{NW2} imply pure null
flux along it or zero. The marked wave
parametrisation can then be used.

\claim{HA2}{The two forms of unbounded isotropy}

Consider the connected group generated on the
tangent space by the current isotropy. It
preserves the form and its spin lift preserves
$W$. If bounded, its compact closure fixes a
timelike vector by averaging. If some element
has an eigenvalue of modulus different from
one, its eigenvector is real up to scale,
since its real and imaginary parts are mutually
orthogonal null vectors by Lorentz invariance.
There are reciprocal real positive eigenvalues
on two null lines and a rotation on the screen.
The two spin weights of the boost have different
moduli, so the invariant plane splits by those
weights using the real spectral projections.
The flux has weight zero. Thus a pure boost
preserves the point data, even if absent from
the actual isotropy group.

In the remaining unbounded case let
$g_j/\|g_j\|$ tend to a nonzero matrix along
a sequence of diverging Euclidean matrix norms.
Its image and the image of its Lorentz adjoint
are totally null. Thus the limit has form
$p\otimes q^\flat$ for real nonzero null
vectors. For each fixed group element $h$ the
traces of $h g_j$ are bounded by eleven by the
eigenvalue assumption. Consequently $(q,hp)=0$.
Taking also $h=1$ shows that the group fixes
the line of $p$, and it fixes the vector by
the same eigenvalue assumption.

Now choose a null pair $(p,q)=1$ with $p$
future, using the expanding pair in the first
unbounded case and the fixed $p$ with a new
complement $q$ in the second. Write $E$ for
the Euclidean nine-screen. In the latter
case the group has unbounded translation
components in the null little group, rotations
being bounded. In
\[
 F=p\wedge\phi+p\wedge q\wedge A+B+q\wedge\psi
\]
the zero-weight components under a null
translation generated by $p\wedge x$ change
by $x\wedge\psi,\iota_x\psi$ up to signs.
Their combined squared norm is
$|x|^2|\psi|^2$, so $\psi=0$. The positive
component then changes by
$x\wedge A-\iota_x B$ up to the convention
for the generator. The two terms are orthogonal
for each $x$. Consequently in the fixed-vector
case the following space is nonzero:
\[
        D=\{x\in E:x\wedge A=0,\ \iota_x B=0\}.                \tag{4}\label{eq:HA4}
\]
Indeed an injective linear map on this finite
dimensional space has a positive lower norm
bound. These computations take translations
first, followed by rotations. The relative
translation sign will not be used.

In both cases put $F_0=p\wedge q\wedge A+B$.
In the expanding case $F=F_0$. In the fixed
case apply frame boosts $p\mapsto\delta p$,
$q\mapsto\delta^{-1}q$ as $\delta\downarrow0$.
Use
\[
 \Gamma_p=\sqrt2 E_{12},\quad
 \Gamma_q=\sqrt2 E_{21},\quad
 \Gamma_x=\operatorname{diag}(\gamma_x,-\gamma_x),\quad
 C=E_{12}-E_{21}
\]
on two real spin sixteens, $x\in E$.
The transverse generators are symmetric.
The limiting data are $F_0$ and the direct
sum $U_+\oplus U_-$ of the original upper
intersection and lower projection, since
the spin weights are $\delta^{1/2}$ and
$\delta^{-1/2}$. In the expanding case the
data already split in this way.

No convergence of spacetime patches is being
asserted. At the limiting plane the current
map is still onto. Use any continuously
invertible minor in converging bases to lift
a basis of tangent vectors, and to approximate
any current relation by relations. Thus the
zero-value derivatives still preserve $F_0$
and in the fixed case fix $p$. The tensors
$\nabla F$ converge by current invariance,
\eqn{HA2} and the chosen lifts. The curvatures
converge as well, since for currents $K,L$
\[
 R(K,L)=\nabla[K,L]-[A_L,A_K] .                               \tag{5}\label{eq:HA5}
\]
For $R(X,Y)=[\nabla_X,\nabla_Y]-\nabla_{[X,Y]}$
this follows by $\nabla_X A_K=R(X,K)$ and
the first Bianchi identity. The derivative of
$[K,L]$ is obtained by \eqn{HA2} on the two pairs
formed by acting with $M_K$ on the entries of
$L$. All these data are continuous. Hence the
Einstein and Bianchi identities, closure and
the spinor integrability equations on the limit
plane hold for the limiting tensors.

\claim{HI1}{Current preservation with the indicated sign}

Here is a pointwise verification of the
two less immediate spinor identities of \stepref{HA1}
and \stepref{CC1}. It makes the proof independent of
translating Majorana conventions in the
Killing-superalgebra reference. The wave
identities \eqn{14}--\eqn{16} in \stepref{NW5} are used only
as Clifford algebra. Their proof in nine
dimensions requires no superalgebra.

For $\omega(v,w)=C(s,\Gamma(v\wedge w)s)$,
$K=\kappa(s,s)$, we have
\[
                          d\omega=\iota_K F .                  \tag{6}\label{eq:HI1}
\]
Indeed it suffices by linearity in \eqn{HA1} to
take a single coordinate four-blade with
support $D$, Clifford image $f$. For distinct
pseudo-orthonormal axes $i,j,k$, at a point
in a normal frame,
\[
       \nabla_i\omega_{jk}=
         \tfrac{c_i}{12} C(s,\Gamma_i\Gamma_j\Gamma_k f s),
       \qquad c_i=4\ (i\in D),\quad c_i=-2\ (i\notin D).
\]
Use the symmetry of $C(-,\Gamma_{jk}-)$
and $24\beta_i=c_i\Gamma_i f$.
If $l$ of the three indices belong to $D$,
the cyclic coefficient is $(l-1)/2$.
For $l=0,2$ the grade $7-2l$ has zero
diagonal pairing, and $l=1$ contributes
zero. For $l=3$ the blade equals
$-\Gamma(\iota_k\iota_j\iota_i F)$, giving
$-F(e_i,e_j,e_k,K)$, as required. Closure
and polarisation yield flux invariance by
all currents. The action \eqn{CC1} on solutions
is the infinitesimal pullback by local spin
isometries. Its sign can be seen at a point
by comparing the transported frame with
parallel transport, whose infinitesimal
difference on vectors is $A_K$. Thus the
spin action subtracts $\rho(A_K)$ from the
covariant derivative. This also gives the
commutator and bracket equivariance laws.

\claim{HI2}{The three-odd Jacobi identity and marked-wave transport}

For each real spinor $s$ define
$A_s v=2\kappa(\beta_v s,s)$ at the point.
We verify
\[
                          (\beta_K-\rho(A_s))s=0               \tag{7}\label{eq:HI2}
\]
without assuming that $s$ extends to a
solution. This expression is linear in $F$.
The four-forms $p\wedge\phi$ with $p$ null
and $\phi$ on a Euclidean screen span.
Indeed combine a coordinate four-blade
axis with an orthogonal axis of opposite
causal type outside that blade, choosing
the time axis inside the blade if present.
Use their two real null combinations with
the same remaining three axes.

Take $F=-6p\wedge\phi$ with $(p,q)=1$
in the null frame of \stepref{HA2}. Put $T=\gamma(\phi)$
as in \stepref{NW1}, $s=(a,b)$ and
\[
 A=-3T/2,\quad D=T/2,\quad m=|b|^2,\qquad
           E_x=\gamma_x b,\quad B_x=(\gamma_x D-A\gamma_x)b .
\]
Thus on an arbitrary input $\beta_p=0$,
$\beta_q=\diag(A,D)$, and $\beta_x$ sends
the lower component to the upper by
$(\gamma_xD-A\gamma_x)/\sqrt2$, killing the
upper. This is \eqn{8} with the symmetric
normalisation of the two null gammas.
Write $R=E^tB$. The current and its derivative
are
\[
 \begin{split}
  K&=\sqrt2 |a|^2 p-\sqrt2 m q-2E^t a ,\\
  A_s p&=0,\qquad A_s q=-2B^t a,\qquad
  A_s x=2(a,B_x)p-\sqrt2 R x .
 \end{split}                                                    \tag{8}\label{eq:HI3}
\]
These follow by inserting the two components
of $\beta_v s$ into the polarised first line.
Here $R$ is skew, $S(R)$ is the screen spin
matrix and the spin lift of $p\wedge z$
has upper-right block $\gamma_z/\sqrt2$.
It follows that
\[
 \frac{(\beta_K-\rho(A_s))s}{\sqrt2}
   =\binom{(S(R)-m A-B E^t+E B^t)a}
                 {(S(R)-m D)b}.                              \tag{9}\label{eq:HI4}
\]
The lower term vanishes by the first identity
in \eqn{14}, scaled by $m$ if $b\ne0$. For $m=1$
the two skew matrices $S(R)-A$ and
$B E^t-E B^t$ agree on the columns of $E$
by \eqn{16} and have zero compression on the
complement by the second identity in \eqn{14}.
They agree everywhere, and rescaling covers
all $b$. Thus \eqn{HI4} vanishes and polarisation
proves the full odd identity.

Conversely, testing \eqn{HI4} on $b$ of norm
one and every $a$ recovers both identities
in \eqn{14}. The same pointwise identities that
close the cubic bracket permit arbitrary
marked initial data in \stepref{NW6}. The converse
here tests arbitrary spinors, a stronger
input than testing just the actual solutions
of a given background.

\sub{Frame and four-form signs at the wave interface}

Take $p$ future, $t=(p-q)/\sqrt2$,
$z=(p+q)/\sqrt2$. Orient the screen so
$(t,z,e_1,\ldots,e_9)$ is positive. Since
$\Gamma_t\Gamma_z=\diag(I,-I)$ and
$\Gamma(t)=-\Gamma(z)\Gamma_1\cdots\Gamma_9$,
the upper screen volume is $+I$ as in \stepref{NW1}.
For $p=\partial_v$, $p^\flat=du$ in \eqn{4},
the corresponding oriented volume is
$dv\wedge du\wedge d^9y$. The upper and lower
blocks in \stepref{NW2} differ from those in \stepref{HA2} by
a constant reciprocal rescaling. In \eqn{6}
take $\mathcal F=-F$. Indeed
$24\beta_v=-2\Gamma_v\Gamma(F)+6\Gamma(\iota_v F)$.
The change to the wave convention preserves
both field equations there, since the wedge
square vanishes and $d{*}F=0$. This does
not change the sign in \eqn{GD7}.

\par\needspace{10\baselineskip}
\section{Plane waves and transport of the extra spinors}\label{sec:theorem}
We first solve the null case. In this section $F$ denotes a three-form on the Euclidean screen. We write $\mathcal F$ for the spacetime flux in the wave convention, the negative of the four-form in \eqn{HA1}. The operators $W$ and $T$ in the counting test act on the sixteen-dimensional screen spinors.

\claim{NW1}{The marked wave construction}

Consider classical source-free bosonic
eleven-dimensional supergravity with
ordinary Lorentzian signature, one time
direction, the real 32-component spin
module and the usual two-derivative
equations. Use smooth local solutions,
with a chosen orientation and time
orientation, and count real Killing
spinors. We will derive a parametrisation
of the solutions admitting more than
sixteen Killing spinors and having Ricci
tensor of pure radiation type at one point,
\[
                    {\rm Ric}=\ell\otimes\ell,\qquad
                 \ell\ne0,\quad g^{-1}(\ell,\ell)=0 .         \tag{10}\label{eq:1}
\]
We do not posit the existence of a wave
coordinate, a flat transverse metric,
a homogeneous three-form, or a Killing
spinor of a prescribed causal type.
We use the classical field equations
and supersymmetry as given physical input.

Use a real Euclidean nine-dimensional space $V$ with
spin space $\Sigma=\R^{16}$, symmetric
Clifford generators $\gamma_i$ satisfying
$\{\gamma_i,\gamma_j\}=2\delta_{ij}$,
volume $\gamma_1\cdots\gamma_9=I$, and
the ordinary invariant spin inner product.
For a spatial three-form $F$, define
\[
 \begin{split}
 T&=\gamma(F)=\sum_{i<j<k} F_{ijk}\gamma_i\gamma_j\gamma_k,
       \qquad S(L)=\tfrac14\sum_{ij}L_{ij}\gamma_i\gamma_j
                                    \quad(L^t=-L),\\
 E_i(\eta)&=\gamma_i\eta,\qquad
 B_i(F,\eta)=b_i(F)\eta,\qquad
                 b_i(F)=\tfrac12(\gamma_i T+3T\gamma_i).
 \end{split}                                                 \tag{11}\label{eq:2}
\]
Here $E,B$ are matrices with nine columns
in $\Sigma$. The spatial matrix convention
is $[S(L),\gamma(x)]=\gamma(Lx)$.

Choose \emph{any} nonzero three-form $F_0$
and any real unit spinor $\eta_0$. At the
initial point put
\[
    R=E^t B,\quad M_0=B^tB,\qquad
    O(u)=e^{uR},\quad
    F(u)=O(u)\cdot F_0,\quad M(u)=O(u) M_0 O(u)^t ,           \tag{12}\label{eq:3}
\]
where $E,B$ use $(F_0,\eta_0)$ and the
three-form transformation rotates every
index using the Euclidean metric. In
particular $R$ is skew. The conclusion is
\[
 \boxed{\begin{aligned}
   g&=2\,du\,dv+|dy|^2-y^t M(u)y\,du^2,\\
   \mathcal F&=6\,du\wedge F(u),\qquad
                   \eta(u)=e^{u S(R)}\eta_0 .
 \end{aligned}}                                                \tag{13}\label{eq:4}
\]
Here $\mathcal F$ is the spacetime four-form
and $\eta$ is the extra spinor modulo the
sixteen standard spinors, in a parallel
transverse frame along the central ray.
Every \eqn{4} is a solution with at least
seventeen spinors. Conversely all the
specified solutions have this form locally.
The entire construction uses ordinary
matrix operations on $F_0,\eta_0$, with
no algebraic conditions on this pair
besides those just stated. Redundancies
of the data and the exact spin count
are addressed below. There are solutions
with \emph{exactly} seventeen, and that is
the generic count in these marked data.
The statement of genericity is not about
all supergravity solutions or all forms
of matter in a given plane-wave metric.

The analytic and algebraic arguments are
separated below. \rstep{NW2}{NW3} establish the
geometric reduction, \stepref{NW4} gives the
parallel spinor equations, \rstep{NW5}{NW6} solve
the arbitrary-flux problem, and \rstep{NW7}{NW8}
give exact count tests and a concrete
example. These claims concern local
backgrounds and their universal wave
extensions. Spin structures and
identifications on further quotients
can reduce the global count. No conclusion
about quantisation of these backgrounds
or the validity of supergravity as a
microscopic theory is assumed or implied.

\sub{Conventions and external dependencies}

Use the Einstein equation
\[
  {\rm Ric}(X,Y)
      =\tfrac12\langle\iota_X\mathcal F,
                              \iota_Y\mathcal F\rangle
        -\tfrac16|\mathcal F|^2 g(X,Y)                        \tag{14}\label{eq:5}
\]
with the form inner product including the
inverse factorial. Impose $d\mathcal F=0$
and the ordinary four-form equation
$d{*}\mathcal F+\mathcal F\wedge\mathcal F/2=0$,
where reversal of the Chern--Simons sign
will not affect the null case. The Killing
equation in the convention used for the
wave is
\[
       \nabla_X\epsilon=\Omega_X\epsilon,\qquad
  \Omega_X=\tfrac1{288}
     (\Gamma_X{}^{ABCD}-8 X^A\Gamma^{BCD})\mathcal F_{ABCD}, \tag{15}\label{eq:6}
\]
where the first Clifford tensor is
antisymmetrised on all five slots, with
the metric on the contracted $X$ slot.
Equivalently this is
$\Gamma(X)\Gamma(\mathcal F)/12-
\Gamma(\iota_X\mathcal F)/4$.
These are the classical supergravity
inputs. Compare the equations of
\href{https://arxiv.org/pdf/hep-th/0306161}{Blau, Meessen and O'Loughlin},
(3.15)--(3.20), and
\href{https://arxiv.org/pdf/hep-th/0305215}{Ohta and Sakaguchi},
(2.5)--(2.16). We keep the sign of the
flux and the spatial Clifford volume
together. We use the ordinary Majorana
current identity and homogeneity above
half supersymmetry. For context see
\href{https://arxiv.org/pdf/hep-th/0212008}{Gauntlett and Pakis}
and
\href{https://arxiv.org/pdf/1208.0553}{Figueroa-O'Farrill and Hustler}.
We recall the parts of these facts that
enter the reduction. We do not use a
classification catalogue as input.

\claim{NW2}{Pure radiation becomes a parallel null direction}

The Majorana pairing is skew and Clifford
multiplication by a vector is skew for
this pairing. Write the real symmetric
current as $g(K,X)=\bar\epsilon\Gamma(X)\epsilon$.
For a spinor solving \eqn{6} this is a Killing
field. In fact the adjoint of a Clifford
$p$-blade for this pairing has sign
$(-1)^{p(p+1)/2}$. The grade five and
three terms of \eqn{6} are
$\Gamma(X^\flat\wedge\mathcal F)/12$ and
$-\Gamma(\iota_X\mathcal F)/6$.
In the derivative of the current, with
both slots $X$, the first gives the
commutator with $\Gamma(X)$ proportional
to the repeated wedge, the second gives
the anticommutator proportional to the
repeated contraction. Both vanish.

These real squares span the tangent space
at each point if the solution space of
\eqn{6} has dimension greater than sixteen.
Evaluation is injective since the equation
is parallel transport for a linear connection.
If a nonzero $X$ annihilates all squares,
the evaluated spinors are a totally
isotropic subspace for the symmetric
bilinear form with matrix $C\Gamma(X)$.
For non-null $X$ the form is nondegenerate
on 32 dimensions, so such a subspace has
dimension at most sixteen. For null $X$
the form is semidefinite of rank sixteen,
as follows immediately from the null
frame below, again a contradiction.
This is the required homogeneity argument.
Thus the algebraic type \eqn{1} at one point
holds locally by the flows of a spanning
set of isometries. It propagates on a
connected region with these spinors. One
can choose $\ell$ smoothly locally, with
only the sign to fix.

Choose null covectors $\ell,n$ with
$\ell\cdot n=1$, let $k=\ell^\sharp$,
$p=n^\sharp$, and use the orthogonal
Euclidean screen of dimension nine.
Decompose
\[
 \mathcal F=\ell\wedge n\wedge a
        +\ell\wedge b+n\wedge c+d_4
\]
with Euclidean forms on that screen.
By \eqn{5},
$0={\rm Ric}(k,k)=|c|^2/2$.
Then
\[
   0={\rm Ric}(k,p)=-|a|^2/3-|d_4|^2/6 .
\]
It follows that $\mathcal F=\ell\wedge b$
and $|b|^2=2$ for this normalisation of
$\ell$. Conversely any nonzero pure
null flux of this form up to scaling
gives \eqn{1}. The vanishing of the Lorentzian
scalar $\mathcal F^2$ alone is a weaker
condition. The same decomposition shows
that starting with a parallel nonzero
null vector in an on-shell solution also
forces pure null flux or zero flux by
${\rm Ric}(k,\cdot)=0$. If the Ricci
tensor vanishes anywhere in the highly
supersymmetric case it vanishes locally
by homogeneity, and the same calculation
gives zero flux. The current frame is then
parallel, giving flat space.

Here is the additional step when only
\eqn{1} is assumed. For every current
\[
                      \ell(\nabla_X K)=0                     \tag{16}\label{eq:7}
\]
at the given point, without taking any
derivative of $\ell$. To check it use
\[
   N=\Gamma(\ell)=\begin{pmatrix}0&I\\0&0\end{pmatrix},
   \qquad \bar N=\Gamma(n)=\begin{pmatrix}0&0\\2I&0\end{pmatrix},
   \qquad
   \Gamma_i=\begin{pmatrix}\gamma_i&0\\0&-\gamma_i\end{pmatrix}.
\]
A Majorana matrix is
$C=\left(\begin{smallmatrix}0&-I\\I&0\end{smallmatrix}\right)$,
up to sign and scale. This rational
choice of null blocks has
$N\bar N+\bar N N=2I$. Thus $C N$ pairs
just the lower components with the
Euclidean spin inner product. For
$\mathcal F=\ell\wedge b$, \eqn{6} is upper
block triangular, with lower diagonal
block $\ell(X)\gamma(b)/12$, which is
skew. Equivalently, for a null coframe
$e^-,e^+,e^i$ with
$\mathcal F=e^-\wedge b$ and $N=\Gamma(e^-)$,
the connection right hand sides on the
dual frame vectors are
\[
     \Omega_+=0,\quad
     \Omega_-=-\tfrac1{12}\Gamma(b)(N\bar N+1),\quad
     \Omega_i=\tfrac1{24}(3\Gamma(b)\Gamma_i+
                                    \Gamma_i\Gamma(b))N .    \tag{17}\label{eq:8}
\]
These follow by the Clifford product rule
in \eqn{6}. They give \eqn{7} by differentiating
the current with a parallel test vector
at the point. Signs for the current or
a constant null-frame rescaling do not
affect the result.

Because $K$ is Killing, it preserves the
Ricci tensor. The nonzero rank-one
factorisation implies $\mathcal L_K\ell=0$.
Using \eqn{7},
\[
             0=(\mathcal L_K\ell)(X)
                 =(\nabla_K\ell)(X)+\ell(\nabla_X K)
                 =(\nabla_K\ell)(X).
\]
Spanning by the currents proves
$\nabla\ell=0$. It is important here that
the Ricci tensor fixes the scale of the
null covector. A recurrent line alone
would not supply this argument.

\claim{NW3}{The transverse metric and connection are forced}

Locally choose a coordinate $u$ with
$du$ a constant multiple of $\ell$,
$v$ along $(du)^\sharp$ and transverse
coordinates $x^i$ constant along that
parallel vector field. The metric and
flux have the form
\[
 \begin{split}
  g&=2du(dv+A_i\,dx^i+H\,du/2)+h_{ij}\,dx^i dx^j,\\
  \mathcal F&=6\,du\wedge F(u,x).
 \end{split}                                                 \tag{18}\label{eq:9}
\]
Here $h$ is positive definite, the metric
coefficients are independent of $v$ by
parallelism, and the same independence
for the spatial representative $F$
follows by closure. Keep the freedom of
constant rescaling of $u$ to express the
solutions of \stepref{NW1}. In particular $|F|_h$
is constant by the fixed Ricci scale.

To analyse the screen use an adapted null
coframe with $e^-=du$, a spatial orthonormal
frame for $h$ and $e^+$ the indicated
parenthesis in \eqn{9}. The Levi-Civita
connection fixes $du$ and takes values
in the Lie algebra of spatial rotations
and null translations. In the blocks of
\stepref{NW2} the latter act by upper triangular
matrices with zero diagonal (linear
combinations of $\Gamma_i N$). On the
upper submodule $\ker N$ and on its
quotient the remaining action is the
ordinary spin action of the orthogonal
screen connection on
$(du)^\sharp{}^\perp/\R(du)^\sharp$.
By \eqn{8} both the submodule and quotient
inherit connections also for the Killing
equation. The extra diagonal terms are
constant multiples of $du\,\gamma(F)$,
with respective factors $-3/2,1/2$
on the right side.

Let $a$ be the number of independent
solutions taking values in $\ker N$ and
$b$ the dimension of the image of all
solutions in the quotient. The projected
solutions are parallel for their induced
connection and remain independent upon
evaluation. Hence $a+b>16$ and one of
the two screen spinor connections has
at least nine independent parallel
spinors. A nonzero element of
$\mathfrak{so}(9)$ in the spin
representation cannot kill that many.
Indeed put it into four real rotation
blocks and a zero direction. The sixteen
complex spin weights have values
$i(\pm\omega_1\pm\omega_2\pm\omega_3
\pm\omega_4)/2$, once with each choice
of signs. Pair the signs differing on
a nonzero frequency. At most one in
each pair gives zero. This proves the
same real kernel bound. On purely spatial
pairs the extra diagonal connection
terms contribute no curvature, so the
screen curvature there is zero.
The spatial screen connection is exactly
the Levi-Civita connection of $h(u,\cdot)$,
by the metric formula. Thus $h$ is flat
on each slice. We may choose local
$u$-dependent Euclidean coordinates,
for instance by parallel frames based
on a smooth transverse section followed
by integration of the coframe. The
change of coordinates is absorbed into
$A_i,H$.

With $h_{ij}=\delta_{ij}$, closure and
the Maxwell equation give
$d_x F=0$ and $d_x{*}_9 F=0$. Indeed the
spacetime star of $du\wedge F$ is, up
to a fixed sign, $du\wedge{*}_9 F$
in the adapted coframe, and the
Chern--Simons term is zero. Each spatial
coefficient of $F$ is harmonic and its
combined norm is constant. The Euclidean
Laplacian of this norm squared is twice
the sum of the squared spatial gradients.
Thus $F$ depends only on $u$.

In these Euclidean coordinates the screen
connection on the coordinate spatial frame
is zero in spatial directions. Along
$\partial_u$ its matrix is
\[
        C^i{}_j=\tfrac12(\partial_j A_i-\partial_i A_j).
\]
This follows by projecting the ordinary
Christoffel symbol onto the screen.
The mixed curvature of each of the two
spin connections just used is now
$S(\partial_i C)$ up to the order of
the two arguments, since $\partial_i F=0$.
The same nine-spinor test forces $C$
to depend only on $u$. Locally
$A=C(u)x+\nabla_x f$ by the Poincar\'e
lemma. Replace $v$ by $v+f$ to remove the
gradient, updating $H$. A rotation
$x=O(u)y$ with $O'=-C O$ removes the
remaining cross term, again changing
$H$ and rotating $F$ by a function of
$u$ only. This obtains a flat screen
with zero cross term. Up to here we have
not assumed $H$ quadratic or prescribed
any evolution of the three-form.

\claim{NW4}{From the extra spinor to an orthonormal frame equation}

We now have
\[
 g=2du\,dv+|dy|^2+H(u,y)du^2,\qquad
               \mathcal F=6du\wedge F(u).
\]
Use \eqn{8} in the rational null frame with
$e^+=dv+Hdu/2$. Write the spinor as
$(\psi,\eta)$ in the two 16-component
blocks. The spin connection along $u$
has additional term
$-\sum_i(\partial_i H)\Gamma_i N/4$,
with no such term in the other directions.
This follows by differentiating $e^+$,
or by (2.4)--(2.8) of Ohta and Sakaguchi.
Equation \eqn{6} is independent of $v$ on
solutions and gives
\[
 \begin{split}
       \partial_i\eta&=0,\qquad \dot\eta=T\eta/2,\\
       \partial_i\psi&=B_i/2,\qquad
       \dot\psi=-3T\psi/2+
                 \tfrac14\sum_i(\partial_i H)\gamma_i\eta .
 \end{split}                                                 \tag{19}\label{eq:10}
\]
Indeed $N$ takes the lower spinor to
an upper one with factor one. With
$\eta=0$ these are sixteen independent
standard solutions for every $H,F$ of this
form. Above half supersymmetry choose
a solution with $\eta\ne0$ and normalise
$|\eta|=1$, possible since $T$ is skew.
The columns $E_i=\gamma_i\eta$ are
orthonormal by the Clifford relation.
Integration in $y$ gives
$\psi=\chi(u)+\sum_i y_i B_i/2$.
The last equation now says that
$\sum_i\partial_i H E_i$ is affine in
the transverse variables. Hence so is
each $\partial_i H$.

Write $H=-y^t M(u)y+2c(u)\cdot y+d(u)$
with $M$ symmetric. The affine terms
can be eliminated locally. Substitute
$y=z+a(u)$ and
$v=w-a'(u)\cdot z+b(u)$. The linear term
vanishes if $a''+M a=c$, and the scalar
term can then be canceled by $2b'$.
These ordinary differential equations
are locally soluble. The spatial flux
in $du\wedge F$ is unchanged, and the
spinor quotient is unaffected by a null
translation of the frame. Use the new
variables and restore the letters $y,v$.
The equation of $\chi$ is just the
standard upper transport in \eqn{10}.
After setting
\[
                         D=\partial_u+3T/2,
\]
the exact remaining system is
\[
             \dot\eta=T\eta/2,\qquad
                        D E=B,\qquad D B=-E M .              \tag{20}\label{eq:11}
\]
The middle equation follows from the
first and the definition of $B$. The
last one is exactly the coefficient of
$y$ in \eqn{10}. Conversely these equations
produce an extra spinor by the same
affine formula. The metric field equation
is $\tr M=18|F|^2$ in this normalisation,
since ${\rm Ric}_{uu}=-\Delta_y H/2$.
The remaining bosonic equations hold
automatically for smooth $F(u)$.

In particular $E^t B=R$ is skew, by
differentiating $E^tE=I$ with the metric
derivative $D$. A second differentiation
gives
\[
               R'=B^tB-M,\qquad
               R'=0,\quad M=B^t B.                           \tag{21}\label{eq:12}
\]
The two sides of the first equality are
skew and symmetric, respectively. Thus
the full restoring matrix of any such
wave is positive semidefinite at each
time. The trace identity is algebraic:
\[
                   \sum_i b_i(F)^t b_i(F)
                                    =18 |F|^2 I .            \tag{22}\label{eq:13}
\]
Define
$\mathcal C(A)=\sum_i\gamma_i A\gamma_i$,
now a Clifford contraction. On a pure
$p$-blade it acts by $(-1)^p(9-2p)$.
The square $T^2$ has only scalar and
four-blade components, since distinct
coordinate triples contribute to the
symmetrised cross term only when sharing
one index. Its scalar part is $-|F|^2$.
Expanding the left side of \eqn{13} times
four gives
$-9T^2-3T\mathcal C(T)-3\mathcal C(T)T
-9\mathcal C(T^2)=9(T^2-\mathcal C(T^2))$,
using $\mathcal C(T)=-3T$.
This proves \eqn{13}. In particular
$F\mapsto B(F,\eta)$ is injective for
every fixed unit $\eta$.

\claim{NW5}{Two spin identities for arbitrary initial flux}

We next work entirely at one point.
For $E,B,R$ of \eqn{2}--\eqn{3} put
$P=\eta\eta^t$, $P_E=EE^t$ and
$Q=I-P_E$. For every $F,\eta$ as above,
\[
 \boxed{\displaystyle
      S(R)\eta=T\eta/2,\qquad
             Q\big(S(R)+3T/2\big)Q=0 .}                      \tag{23}\label{eq:14}
\]
In these identities $R$ is already skew
for arbitrary input. Indeed
$E^t B=E^t E(T\eta)/2+3 E^t T E/2$
where $E(w)_i=\gamma_i w$. The symmetric
part of $E^t E(w)$ is
$\langle\eta,w\rangle I$, here zero.

\sub{The spinor projection}

Let $n_i=\eta^t\gamma_i\eta$.
Then $|n|=1$ and $\gamma(n)\eta=\eta$.
To see this, split $\eta=\eta_++\eta_-$
under $\gamma_9$. The two eigenspaces
have dimension eight by anticommutation.
For nonzero $\eta_+$, the eight vectors
$\gamma_i\eta_+$ for $i<9$ are orthogonal
of norm $|\eta_+|$ and fill the negative
space. Hence $\sum_{i<9} n_i^2
=4|\eta_+|^2|\eta_-|^2$, valid also when
$\eta_+=0$, and
$n_9=|\eta_+|^2-|\eta_-|^2$. The unit
length follows. The expectation of the
symmetric involution $\gamma(n)$ is then
one. Applying $\gamma(x)$ for $x\perp n$
to $\eta$ fills its negative eigenspace.
We obtain
\[
         \mathcal C(P)=P_E=P+\tfrac12(I-\gamma(n)),\qquad
         \mathcal C^2(P)=P+5I+3\gamma(n).                    \tag{24}\label{eq:15}
\]

For direct computation of $S(R)\eta$
use the identities
\[
 \begin{split}
    \sum_{ij}\gamma_i\gamma_j P\gamma_i\gamma_j
                              &=18P-\mathcal C^2(P),\\
    \sum_{ij}\gamma_i\gamma_j P\gamma_i T\gamma_j
                              &=2P\mathcal C(T)
                                  -\mathcal C(\mathcal C(P)T).
 \end{split}
\]
Both follow by a single anticommutation.
Insert $R_{ij}=\eta^t\gamma_i b_j(F)\eta$
in the spin representation. Since
$P T\eta=0$,
\[
       8 S(R)\eta=-\mathcal C^2(P)T\eta
                                 -3\mathcal C(P_E T)\eta .
\]
Now $\mathcal C(P T)\eta=-P_E T\eta$
by skewness of $T$, and
$\mathcal C(\gamma(n)T)=2T\gamma(n)-
\gamma(n)\mathcal C(T)$. Using \eqn{15},
\[
             \mathcal C(P_E T)\eta
                             =-(3I+\gamma(n))T\eta .
\]
Thus the right side of the preceding
spin formula is $4T\eta$, giving the
first equation of \eqn{14}.

\sub{The remaining seven-dimensional block}

Let $L$ vary over all real skew spatial
matrices with $S(L)\eta=0$. Then
$S(L)E=E L$ by the spin commutator.
The full Frobenius pairing satisfies
$\langle S(L),S(K)\rangle=2\langle L,K\rangle$
by orthogonality of the two-blades.
The block on $E(V)$ has squared norm
$\|L\|^2$, so the skew block on the
seven-space $Q\Sigma$ has that same
squared norm. It is therefore faithful.
Since the kernel of $L\mapsto S(L)\eta$
has dimension at least $36-15=21$ and
$\dim\mathfrak{so}(7)=21$, these blocks
span every skew endomorphism there.

Put $Z=S(R)+3T/2$. The first equation of
\eqn{14} and rotation covariance give
\[
                          Z E=B+E R.                         \tag{25}\label{eq:16}
\]
Consequently $E^t Z E=2R$. The full
pairing of $Z$ with $S(L)$ for the
above $L$ is $2\langle R,L\rangle$,
since three-blades and two-blades are
trace orthogonal. This is already the
pairing of the two $E(V)$ blocks. There
are no mixed blocks of $S(L)$. It follows
that $Q Z Q$ is orthogonal to every skew
endomorphism of $Q\Sigma$, which proves
the second equation of \eqn{14}. This proof
uses neither a matrix-model square nor
a choice of commuting Clifford monomials
for $F$.

\claim{NW6}{Construction, uniqueness and rotations of the marked data}

Use \eqn{3}, set $U(u)=e^{uS(R)}$ and take
$\eta(u)=U(u)\eta_0$. Then
$T(u)=U(u)T(0)U(u)^{-1}$, and by \eqn{14}
$\dot\eta=T(u)\eta/2$. Both $E$ and $B$
transform by $U$ on the left and $O^t$
on the right. Thus the derivative $D$
of either moving matrix, transported back
to its initial frame, is the action
$C\mapsto Z C-C R$ with $Z$ at the
initial point. By \eqn{16} this gives
$D E=B$. Also
\[
    E^t(Z B-B R)=-B^t B,\qquad
           Q(Z B-B R)=Q Z Q B=0 .                            \tag{26}\label{eq:17}
\]
Indeed $E^t Z=-B^t+R E^t$, and
$Q Z E=Q B$. These identities prove the
last equation of \eqn{11} with exactly the
matrix $M(u)$ of \eqn{3}. By \eqn{13} all the
bosonic equations hold. This proves
existence for unrestricted initial data.

For the converse, once the frame of
\stepref{NW4} has been reached the remaining functions
are determined pointwise. The first
equation of \eqn{11} determines $\dot\eta$,
\eqn{12} determines $M$, and the last
equation of \eqn{11} then determines
$b_i(\dot F)\eta$ for every $i$.
By \eqn{13} there is at most one such
$\dot F$. We have just constructed the
solution through every pair of initial
values with $\dot F=R\cdot F$, where the
dot on the right means the infinitesimal
tensor rotation. Hence that identity
holds at each point of every solution.
As $R$ is constant by \eqn{12}, integration
gives \eqn{3}--\eqn{4}, including the stated
spinor. This is a local converse, with
the smooth coefficients extending to
all real $u$ in this gauge. With $u$
affine along a geodesic the transverse
equation is a linear system with smooth
bounded coefficients, and the remaining
coordinate is obtained by integration.
For constant $u$ the geodesic equations
are affine in the transverse and null
coordinates. This gives a complete
wave extension on $\R^{11}$, with no
assertion that an arbitrary given patch
or discrete quotient is that extension.

\sub{What has been parametrised}

Fix an origin for $u$, a central ray,
the scale and sign of $du$, and an
oriented parallel transverse frame there.
Mark an extra spinor through its unit
quotient value, identifying additions
of a standard spinor. In this convention
the data are exactly $F_0,\eta_0$, up to
the spin-frame convention. The tensors
in the form and the first spinor value
recover the data, and \eqn{17} proves
sufficiency. Allowing simultaneous constant
spin rotations gives the orbit problem of
a three-form under the stabiliser of a unit
spinor. Transitivity follows already from
\stepref{NW5}. The stabiliser Lie algebra has dimension
21, so the orbit has dimension fifteen,
is open on the sphere and is compact.
The stabiliser is the usual $\Spin(7)$.
For example it fixes $n$ of \eqn{15} and
within $\Spin(8)$ it fixes a unit chiral
spinor. The chiral orthogonal action
has surjective Lie algebra map to
$\mathfrak{so}(8)$ by simplicity and
dimension, hence is a universal double
cover. The preimage of the vector
stabiliser $SO(7)$ is $\Spin(7)$ by
the isomorphism on fundamental groups
of these two orthogonal groups.

Shifting $u$ rotates both data, already
included above. A positive rescaling
$u=c\,\tilde u,\ v=\tilde v/c$ multiplies
$F_0$ by $c$, $M_0$ by $c^2$ and $R$ by
$c$. A quotient spinor can be renormalised
after the corresponding boost. The
identification of signs, disconnected
isometries and orientation reversals is
not built into this marked convention.
On solutions with more spinors, different
markings can give the very same metric
and flux. A finite test for the entire
space of possible markings follows.
The parametrisation does not assert an
irredundant normal form for the general
unmarked orbit.

\claim{NW7}{Counting extra supersymmetries, including the time constraint}

Take any prescribed homogeneous data
$F(u)=e^{uR}\cdot F_0$,
$M(u)=e^{uR}M_0 e^{-uR}$ with $R$ skew
and $M_0$ symmetric. Here $R$ need not
be recovered from a particular spinor.
Use \eqn{2} at zero, and let
\[
 \begin{split}
      W &= T-2S(R),\\
      L_i &= 2b_i(R\cdot F_0)+b_i(F_0)T
                  +3T b_i(F_0)+2\sum_j (M_0)_{ji}\gamma_j .
 \end{split}                                                 \tag{27}\label{eq:18}
\]
Then the exact real count is
\[
         16+\dim\bigcap_{\substack{1\le i\le9\\0\le a<16}}
                                 \ker(L_i W^a).              \tag{28}\label{eq:19}
\]
Indeed, evaluating $2(D B+E M)$ from
\eqn{11} on an arbitrary $\eta$ obeying the
time equation gives $L_i\eta$ at zero.
The nine equations at time $u$ are
transported by the same spin and vector
rotations. The quotient spinor in the
rotating frame is $e^{uW/2}\eta(0)$.
Vanishing throughout an open interval
is equivalent to vanishing of all Taylor
coefficients at the origin by analyticity
in this frame. Cayley--Hamilton reduces
the list to \eqn{19}. One may not generally
replace \eqn{19} by the instantaneous kernel
without checking its evolution.

For \eqn{3} the marked input lies in the
kernel of every $L_i$ and of $W$.
Furthermore, an example with joint
instantaneous kernel dimension one
proves genericity of exactly seventeen
in this parameter space. Indeed
the entries of the stack of $L_i$ are
polynomial in $F_0,\eta_0$ and a nonzero
minor of order fifteen has a zero set
with empty interior and measure zero
on the connected real analytic parameter
manifold. Outside that zero set the
kernel is one-dimensional and preserved
since it contains the marked spinor.
The same argument at a fixed marked
spinor follows by transitivity. The
example below supplies this minor also
for \eqn{3}: it suffices either to check
\eqn{3} on the example or to observe that
the instantaneous equations of a given
parallel wave use only $F,\dot F,M$ at
the point, which are unchanged by
reconstructing any of its markings in
\stepref{NW6}.

\sub{The same metric and different spinor counts}
To see what transport detects, prescribe homogeneous wave data before choosing any extra spinor. Let
\[
\begin{split}
 f&=e^{123}+e^{456},\\
 M&=\diag(5,5,5,5,5,5,2,2,2)-3(e_3e_4^t+e_4e_3^t),\\
 (R_h)_{39}&=(R_h)_{49}=-1,\qquad (R_h)_{79}=h .
\end{split}
\]
Complete $R_h$ by skew symmetry, setting the remaining independent entries to zero. Use the three-form $e^{uR_h}\cdot f$ in \eqn{4}. The rotation acts within the eigenvalue-two space of $M$, so the metric is the same for every $h$. The Einstein trace is $\tr M=36=18|f|^2$. The flux at zero and its first derivative there are independent of $h$ because the $79$ rotation fixes $f$.

Let $\gamma_{i_1\cdots i_k}$ denote an ordered product of screen generators. With $L_i,W_h$ as in \eqn{18}, put
\[
 P=\tfrac14(1+\gamma_{1256})(1+\gamma_{5678}),
 \qquad J=\gamma_{79}.
\]
The two four-blades are commuting symmetric involutions. Their product is $-\gamma_{1278}$, so $P$ is an orthogonal projector of trace four. Multiplication in the Clifford algebra gives
\[
\begin{split}
 \sum_i L_i^t L_i
   &=432I-144\gamma_{1256}+144\gamma_{1278}-144\gamma_{5678}
     =576(I-P),\\
 W_h&=\gamma_{123}+\gamma_{456}+\gamma_{39}+\gamma_{49}-hJ,\\
 W_0P&=0,\qquad PJP=0,\qquad J^2=-I.
\end{split}
\]
Thus all four initial solutions survive when $h=0$. For $h\ne0$, $W_h$ takes each nonzero vector of $\operatorname{im}P$ to a nonzero vector perpendicular to that space. The first derivative already excludes all four. The resulting counts are $20$ and $16$. Only the former belongs to the marked family in Theorem~\ref{thm:main}. The script \texttt{transport.py} checks the constant and linear coefficients in $h$ using exact blade products.

\claim{NW8}{A nonsymmetric wave with exactly seventeen real supercharges}

Take, in the parallel frame conventions
of \eqn{18},
\[
 \begin{split}
       F_0&=-e^{379}+e^{578},\\
       R_{15}&=-1,\quad R_{26}=1,\quad
           R_{37}=-2,\quad R_{48}=1,\quad R_{69}=1,\\
       M_0&=\diag(2,2,5,2,5,2,8,5,5)
                           -3(e_2 e_9^t+e_9 e_2^t).
 \end{split}                                                 \tag{29}\label{eq:20}
\]
The listed rotation entries determine
the skew matrix, all unlisted independent
entries zero. Use \eqn{4} with the tensors
rotated by $e^{uR}$. Here $\tr M_0=36$
as required by \eqn{13}. In fact $M_0$ is
positive definite, as the nontrivial
block has determinant one and positive
trace. Since $[R,M_0]\ne0$, the derivative
of the null tidal curvature along the
central affinely parametrised geodesic
in the parallel frame is nonzero. This
is not a locally symmetric metric.

There is a short, representation-independent
count certificate. Put
\[
       A=\gamma_{1234},\quad B=\gamma_{1256},\quad
       C=\gamma_{2358},\qquad D=\gamma_9 .
\]
These letters refer only to this count.
They are commuting symmetric involutions,
with $ABC=-\gamma_{2468}$. The only
scalar term in the product
\[
                  P_*=(I-D)(I-A)(I-B)(I-C)/16
\]
is $I/16$. Every other term has zero
trace since it is a proper nonempty
Clifford monomial. Hence this is a rank
one projection, independent of the
chosen real spin basis. For the $L_i,W$
of \eqn{18} one finds
\[
 \begin{split}
   \tfrac1{144}\sum_i L_i^t L_i
          &=8I+4D+A+B+C+ABC,\\
         W&=\gamma_{15}-\gamma_{26}+2\gamma_{37}
               -\gamma_{48}-\gamma_{69}
                            -\gamma_{379}+\gamma_{578},\\
         W P_*&=0 .
 \end{split}                                                 \tag{30}\label{eq:21}
\]
The first line is positive, with zero
possible only for all four signs negative.
Thus \eqn{19} gives exactly one extra real
spinor, also after imposing transport.
The two identities involving the projector
or the Gram matrix can be checked using
the following finite product rules.
They are supplied to make the certificate
reproducible without constructing
a $32$-dimensional spin representation.

For an increasing index list $I$ denote
the corresponding blade by $e_I$. Multiply
by
\[
 e_I e_J=(-1)^{\#\{(i,j)\in I\times J:i>j\}}
                                   e_{I\triangle J},\qquad
 e_I^t=(-1)^{|I|(|I|-1)/2}e_I .
\]
Reduce lengths above four by
$e_1\cdots e_9=I_{16}$. Start with
$T=-e_{379}+e_{578}$ and $\phi=W-T$.
To form each row of \eqn{18} set
\[
 \begin{split}
    b_i&=(e_i T+3T e_i)/2,\qquad
    d_i=-\big(e_i[\phi,T]+3[\phi,T] e_i\big)/2,\\
    L_i&=d_i+b_i T+3T b_i+2\sum_j(M_0)_{ji}e_j .
 \end{split}
\]
Here $d_i=2b_i(R\cdot F_0)$ since
$S(R)=-\phi/2$. Multiply and collect as
above. As a check on signs, for
$G_*=\sum L_i^t L_i/576$ the traces of
powers one through five are
$32,84,248,780,2552$. The eigenvalues
$0,1,2,3,4$ have multiplicities
$1,6,2,6,1$. These also follow by
enumerating the four independent signs.
The Clifford coefficient computation,
the projector and negative controls
are supplied in the companion
\texttt{killing\_clifford.py}.
The test uses arbitrary-size integers and
rational numbers. 

In the notation
of Blau, Meessen and O'Loughlin,
$f=-R$, $A_{\rm stat}=-M_0-f^2$,
$\xi=6F_0$. The stationary variable
is $x=e^{u f}y$, which cancels the
mixed term in (3.12) there.
This distinction fixes the signs in
the parallel transport derivative.

\sub{Scope check from scalar curvature invariants}

The radiation condition also has a scalar test. In this signature an
on-shell solution has
$\mathrm{Ric}_{ab}\mathrm{Ric}^{ab}=0$
if and only if its Ricci tensor is zero
or of the form \eqn{1}. Indeed the null
energy condition follows from \eqn{5}, since
the norm of a form contracted with a
null vector is nonnegative in its
annihilator. For a real symmetric tensor
with this condition write its time-time
entry as $\rho$, mixed entries as a
spatial vector of length $j$ rotated to
axis one, and spatial block as $S$.
The two null tests give
$\rho+S_{11}\ge2j$. Its Lorentzian
squared contraction is at least
\[
      \rho^2-2j^2+S_{11}^2
        \ \ge\ \tfrac12(\rho+S_{11})^2-2j^2
        \ \ge\ 0 .
\]
Equality requires all other spatial
entries zero and $\rho=S_{11}=j$.
This proves the assertion and supplies
a scalar test for the whole branch. To
avoid confusion, a zero scalar curvature
alone would not be this test.

\par\needspace{10\baselineskip}
\section{Unbounded isotropy and the boost limit}\label{sec:chart}
We return to the notation of Section~\ref{sec:shared}. The boost limit controls the part of the flux of weight zero. The first task is to see what the limiting spinor subspaces allow.

\claim{HA3}{A vertical map on nine or ten spinors}

This lemma in the transverse spin sixteen
$\Sigma$ treats the case $D=0$ in \eqn{HA4}.
To avoid ambiguity, \emph{vertical} below means
only the linear condition
\[
      (\gamma_x s,Ls)=0\quad(s\in U,\ x\in E),                \tag{31}\label{eq:HA6}
\]
where $U\subset\Sigma$ and $L$ is an endomorphism
of $\Sigma$.

If $\dim U\ge10$ and the skew part of $L$ is
a transverse spin bivector, then $LU=0$.
If $\dim U=9$ and $LU\ne0$, any Lie algebra
of transverse spin rotations preserving $U$
and commuting with $L$ fixes a nonzero vector
of $U$. No skew-part assumption is needed in
this second assertion. We give the details since the statement in dimension ten would be false in dimension nine.

Reduce to dimension nine or ten, taking each
ten-dimensional space separately if necessary. By \stepref{NW5} a
nonzero spinor $s$ has a unique unit vector
$n_s$ with $\gamma(n_s)s=s$. The map is
smooth away from zero, being the normalised
vector of gamma expectations. For a generic
axis $n$ the two projections of $U$ to the
eights $S_\pm$ of $\gamma_n$ are onto.
Otherwise $n$ or $-n$ is in the image of the
unit sphere of $U^\perp$, of dimension at
most six, under this smooth map to $S^8$.
Choose unit vectors in the two pure intersections.
Use
\[
       (y,\mu(a,b))=(\gamma_y a,b),\qquad y\in n^\perp,
                      \quad a\in S_+,\ b\in S_-.
\]
The eight transverse gamma images of a unit
$a$ are orthonormal, so $|\mu(a,b)|=|a||b|$.
Identify both eights with $n^\perp$ by $\mu$
against the chosen unit in the opposite column.
The product $ab=\mu(a,b)$ has multiplicative
norm and unit $1$ given by the common image
of the chosen vectors. For imaginary $w\perp1$
both left and right multiplication are skew
and square to $-|w|^2$ by comparing coefficients
in multiplication by $1+t w$. Each set of
multiplications gives the negative Clifford
identities by polarisation. Write
$\bar a=2(a,1)1-a$.

On an input $(a,0)\in U$, transverse tests
in \eqn{HA6} force the opposite component of the
output to vanish, and the same holds for
$(0,b)\in U$. Thus $L(a,b)=(Pa,Qb)$ on $U$
for maps on the entire eights. Polarisation
against $(1,0)$ and $(0,1)$ yields
\[
           Pa=a w,\quad Qb=-w b,\quad w=P1\perp1 .
\]
For instance $\mu(P1,b)+\mu(1,Qb)=0$, and
$w\perp1$ follows from the axial test. If
$LU\ne0$, rescale so $|w|=1$. The displayed
map on the two full eights is an orthogonal
complex structure $J$. On $U$ we also have
\[
                          (a w)b=a(w b).                      \tag{32}\label{eq:HA7}
\]

Put $C_0=\langle1,w\rangle_\R$. Only
$a_1,b_1$, the components in $C_0^\perp$,
matter in \eqn{HA7} by the square identities.
For a unit $a_1$, the kernel in $b$ of
$L_{a_1 w}-L_{a_1}L_w$ with $L_v$ here
denoting left multiplication is
$\langle1,w,a_1,a_1w\rangle_\R$.
In fact $a_1,w,a_1w$ are orthonormal
imaginaries. The product of their three
left multiplications is an involution of
zero trace by anticommutation with a fourth,
so the appropriate eigenspace has dimension
four. The listed vectors belong to the kernel
by the Clifford identities, using for instance
$(a_1w)a_1=w$ and $w(a_1w)=a_1$.
Hence $b_1\in C_0 a_1$ if $a_1\ne0$.
If $a_1=0$, add the pair to elements with
arbitrary nonzero $a_1$ to obtain $b_1=0$
by intersection of these complex lines.
Thus $b_1$ is a real linear function of $a_1$
on $C_0^\perp$, multiplication by a common
$\lambda\in C_0$ by comparing two independent
complex directions and their sum.

We have placed $U$ in the ten-dimensional space
$\mathcal A=\{(a,b):b_1=\lambda a_1\}$,
which is $J$-stable since right multiplication
by $w$ is minus left multiplication on
$C_0^\perp$. If $\dim U=9$, then
$\mathcal A=U+JU$ by odd dimension.
Any of the specified infinitesimal rotations
commutes with $J$ on $U$ and hence on
$\mathcal A$ by $J^2=-1$. It kills the real
normal line of $U$ there, so kills also its
$J$ image inside $U$, as claimed.

\claim{HA4}{The factor of two in dimension ten}

If $\dim U=10$ we have equality $U=\mathcal A$.
Clifford multiplication by $y\in n^\perp$ from
the first eight to the second is $\bar a y$
on input $a$, by the adjoint formula for left
multiplication. For $y=-\bar\lambda$ this
agrees with $\lambda a$ on $C_0^\perp$ and
preserves $C_0$. Thus $U$ contains the graph
$(a,\gamma_y a)$ on the full positive eight.
This graph is the positive eight for the axis
$((1-|y|^2)n+2y)/(1+|y|^2)$ by Clifford
multiplication. Use that new axis, relabeling
it $n$. Then $U=S_+\oplus V$ with $V$ a
two-plane in $S_-$.

By \eqn{HA6}, $L$ maps $S_+$ to itself and $V$
into $S_-$. Its compression to each is skew.
For unit $v\in V$, put $w=Lv$ and
$R_v a=\mu(a,v)$ in this frame. Polarisation gives
$P=L|_{S_+}=-R_v^t R_w$.
The diagonal blocks of the ambient skew part
of $L$ arise from a single bivector on the
eight transverse axes. Its positive block is
$P$, its negative block denoted by $B$. For
a coordinate bivector with spin matrices
$S^\pm=\gamma_i\gamma_j|_{S_\pm}$,
\[
\begin{split}
 {\rm tr}(B^t S^-)
 &= {\rm tr}(P^t S^+)
  =-\sum_{k=1}^8 (\gamma_k v,S^+\gamma_k w)\\
 &=-4(v,S^-w)=4(w,S^-v).
\end{split}
\]
The sum is Clifford contraction on a two-blade.
The 28 matrices on either eight are trace
orthogonal of the same norm by inserting
$(1\pm\gamma_n)/2$, hence a basis of skew
matrices. This proves
\[
                         B=2(wv^t-vw^t).
\]
If nonzero, its image contains every unit
$v\in V$ by this same formula, so is $V$.
Then $w\in V$ and the skew compression of $L$
to $V$ gives $Bv=w$, contradicting $Bv=2w$.
Thus $B=0$, and $L$ kills $U$. The proof
requires the ambient skew part, even though
the vertical equation is tested only on $U$.

\claim{HA5}{The expanding case with trivial translation space}

Assume $D=0$ in \eqn{HA4}. The group alternative puts us in the expanding case at the original point.
Write $f=\gamma(B)$, $a=\gamma(A)$.
The flux acts by $\operatorname{diag}(f+a,f-a)$.
Its infinitesimal stabiliser lies in the boost
plus the transverse rotations. Indeed its two
nonzero boost-weight spaces would be
$p\wedge D$ and $q\wedge D$ by the null
variation used in \eqn{HA4}. Thus the isotropy
has a nonzero boost projection, since otherwise
its connected group is bounded.

The square of any unit pure upper spinor gives
one and the same field $P$, with value $\sqrt2 p$.
By boost covariance of \eqn{HA2} its derivative
has only the $p\wedge E$ component, so any
difference is an isotropy of that type and
must vanish. Equality of jets gives equality
of fields. Similarly the pure lower units give
a field $Q$ of value $-\sqrt2 q$. Mixed
currents $C(x,y)=[x_+,y_-]$, $x\in U_+$,
$y\in U_-$, have transverse values and
derivatives in the boost plus rotations.
Here the two-input letter $C(x,y)$ denotes
a field, in distinction to the Majorana
matrix. The actions of mixed currents preserve
both columns. The actions of $P,Q$ are
\[
       [P,x_+]=[Q,y_-]=0,\qquad
       [P,y_-]=(A_0y)_+,\qquad [Q,x_+]=(B_0x)_- .
\]
These block restrictions follow either from
the same weights or by direct Clifford blocks.

We first show that the columns have equal
dimension, using Jacobi instead of selecting
one of the two signs of the opposite lift.
For any mixed field $K$ the action on the
upper space is skew plus scalar since
$[K,[x_+,x_+]]$ is $|x|^2[K,P]$ and also
$2(x,M_K x)P$. Denote the scalar by $r_+(K)$
and use the analogous $r_-$ below. Three-odd
Jacobi gives
\[
    2r_+(C(x,y))=-(x,A_0 y),\qquad
    2r_-(C(x,y))=-(y,B_0 x).
\]
The first is nonzero for some pair since
the isotropy consists entirely of mixed
fields and has a boost component. But
\[
     [P,Q]=2 C(A_0y,y)/|y|^2=-2 C(x,B_0x)/|x|^2 .
\]
Applying $r_+$ shows that $A_0$ is a nonzero
similarity and $B_0$ is nonzero, applying
$r_-$ shows $B_0$ is also a similarity.
Thus both are bijections. The two factors
are equal by taking the trace of $A_0B_0$
and $B_0A_0$ in the resulting identities.
Identifying the columns by the positive
normalisation of $B_0$, we have
$B_0=b I$, $A_0=-b I$, $b>0$ by equality
in Cauchy--Schwarz. In detail
$(x,A_0B_0x)=-b^2|x|^2$ and the product has
norm $b^2$ on unit inputs.

On the upper column \eqn{HA2} on the tests
$q\wedge z$ gives a unique vector $\lambda$
such that
\[
        (\gamma_z x,(f-2a)x)=(z,\lambda)|x|^2 ,
                                 \qquad x\in U_+ .
\]
Indeed the symmetric part of $\gamma_z(f-2a)$
is $\gamma(z\wedge B)-2\gamma(\iota_z A)$,
the same matrix up to a common sign from the
null test. Here $L=f-2a-\gamma_\lambda$
satisfies \eqn{HA6}. If $LU_+=0$, the boost
derivative on mixed pairs, proportional by
\eqn{HA2} with $Z=p\wedge q$ to $(y,(f-2a)x)$,
factors through their transverse current.
It is already zero on pure pairs. The
isotropy would have no boost projection.
By \rstep{HA3}{HA4} the common column dimension is
therefore nine. Recall that its double
must exceed sixteen.

\claim{HA6}{The sphere argument for two nine-dimensional spaces}

Write $U_\pm$ as two copies of a Euclidean
nine-dimensional space $D_9$ under the identification
just made. By the commutator formula
\[
 C(x,x)=|x|^2 H,\qquad H=[Q,P]/(2b),
                \qquad M_H=\operatorname{diag}(b/2,-b/2).
\]
The alternating part $K(x,y)=C(x,y)-(x,y)H$
commutes with $P,Q$ by equivariance, and
hence with $H$. It acts by a common skew map
$R(x,y)$ on both columns, again by equivariance
and the nonzero connecting maps. Odd Jacobi gives
\[
          R(x,y)x=\tfrac b2(|x|^2 y-(x,y)x).                  \tag{33}\label{eq:HA8}
\]
The span $\mathfrak b$ of these fields is
a Lie algebra, the quotient of
$\Lambda^2 D_9$ as a module by equivariance.
Its action on $D_9$ is irreducible by \eqn{HA8}.
Any commuting skew endomorphism would have
an invariant nonzero kernel by odd dimension,
so is zero. Thus the exterior square has
no invariants, nor does its quotient by
taking invariant orthogonal complements.
The kernel of the action on $D_9$ would be
central since every field is generated by
odd brackets. Hence $\mathfrak b$ acts faithfully.

The mixed fields form the direct sum
$\R H+\mathfrak b$, by the scalar versus skew
actions. Their evaluation is onto $E$ by
spanning. Its kernel $\mathfrak h$ projects
onto $\R H$, as a nonzero boost acts with
nonzero scalar part on a column. Therefore
$\mathfrak h_0=\mathfrak b\cap\mathfrak h$
has codimension nine in $\mathfrak b$.
It acts by transverse spin rotations, since
its boost part must vanish. They preserve
$U_+$ and commute with $L$ by invariance
of $F$ and uniqueness of $\lambda$.
Thus $\mathfrak h_0$ fixes a unit vector
$\ell$ of $D_9$ by \stepref{HA3}. The stabiliser
$\mathfrak b_\ell$ has codimension eight by
\eqn{HA8}. It has a codimension-one subalgebra.

For completeness this last conclusion is
impossible without any need to identify the
transitive group from a list. The connected
rotation group with algebra $\mathfrak b$
is compact. Its closure preserves the algebra,
so that the orthogonal complement in the Lie
algebra of the closure commutes with
$\mathfrak b$, hence vanishes. By \eqn{HA8} the
group acts transitively on $S^8$. Its point
stabiliser is connected by simple connectivity
and the homotopy sequence. The orthogonal
complement of the codimension-one subalgebra
in $\mathfrak b_\ell$ for an invariant positive
metric gives a nonzero central element $Z$ of
$\mathfrak b_\ell$, by skewness on a line.
Thus
\[
                  \Omega_\ell(X\ell,Y\ell)
                                = (Z,[X,Y])
\]
defines an invariant two-form on $S^8$. It
is closed since its pullback to the group
is minus the derivative of a left invariant
one-form. It is nonzero since $Z$ cannot
centralise all of $\mathfrak b$. But the
two-form must be exact by the cohomology
of the sphere. Averaging a primitive gives
an invariant one-form, nonzero and hence
nowhere zero. Its unit dual tangent field
would homotope the identity to the antipodal
map on an even sphere by great semicircles,
contrary to the degrees. This eliminates
$D=0$ in \eqn{HA4} altogether.

\claim{HA7}{A Lorentzian factor at the limit}

Take $D\ne0$ in \eqn{HA4}, and put
$P=\langle p,q\rangle+D$, $d=\dim P\ge3$,
$Q=P^\perp$. For the moment all tensors,
including derivatives, are the limit data
of \stepref{HA2}. We can suppose $F_0\ne0$.
One spin column $U$ has dimension at
least nine. The null bivector test in \eqn{HA2}
on that column for $x\in Q$ yields
\[
         \Pi_U\big(\gamma(x\wedge B)\pm2\gamma(\iota_x A)
                         +\lambda_x I\big)|_U=0 .             \tag{34}\label{eq:HA9}
\]
Indeed the two nonzero boost-weight pieces
of the stabiliser are $p\wedge D,q\wedge D$
as in \stepref{HA5}. Thus the tested derivative
factors through the pure column current,
giving only a scalar correction. This uses
the stabiliser of the limit form as an
upper bound for zero-value derivatives.

For a unit $u\in D$ the first term anticommutes
with $\gamma_u$. If $\dim D=1$ then
$A=u\wedge v$ and $\iota_x A$ is parallel
to $u$. The two nonempty intersections of
$U$ with the $\gamma_u$ eights give opposite
tests, forcing $\lambda_x=0$ and $A=0$.
If $\dim D>1$, the definition of $D$ already
forces $A=0$ except when $D$ is a two-plane,
when $A$ is a multiple of its area. Again the
scalar is zero. Consequently
\[
                 F_0=\alpha\,{\rm vol}_P+B,\qquad
                B\in\Lambda^4 Q,\quad \alpha=0\ (d\ne4).
\]
The stabiliser preserves the splitting.
For $\alpha=0$ this follows from the exact
kernel of the contraction with $B$. Otherwise
a mixed variation of the volume term has
three legs on $P$ and the variation of $B$
only one, with the former injection faithful
on all mixed variations.

In fact \emph{all} the current derivatives
preserve the splitting. For $t\in P,x\in Q$
the mixed test now factors through the current.
The remaining equation is
\[
 C(s,\Gamma_t\Gamma(x\wedge B)s')
             =C(s,\Gamma(z(t,x))s')                            \tag{35}\label{eq:HA10}
\]
for all preserved inputs at the limit.
The vector is unique and bilinear by spanning.
For null $t$, the left side is zero on any
first input in $K_t=\ker\Gamma_t$. Taking
the same nonzero preserved input in both
slots gives $z\perp t$. Were $z$ spacelike,
$\Gamma_z$ would be invertible on $K_t$.
But the image of $W_0\cap K_t$ under this
map is perpendicular for $C$ to the projection
of $W_0=U_+\oplus U_-$ on the quotient
$S/K_t$. This pairing with $K_t$ is perfect,
since $K_t=\operatorname{im}\Gamma_t$ and is
its own symplectic annihilator. The dimensions
sum to $N>16$, a contradiction. Thus $z$
is proportional to every null input $t$.
For fixed $x$, linearity and $d\ge3$ make
the proportionality scalar constant, by
testing each time plus and minus a spatial
axis. It is zero by \eqn{HA9}. This proves the
assertion.

Equation \eqn{HA5} shows that every curvature
operator preserves the splitting at the
limit. Pair symmetry thus gives zero mixed
curvature operators. Also $\nabla F_0$
has only four-$Q$ components in its form
indices by current invariance and \eqn{HA2}.
The one-$P$ component of closure then gives
$\nabla_t F_0=0$ for every $t\in P$.

\claim{HA8}{The Einstein trace and a multiplicity constraint}

Write $f=\Gamma(B)$ on the full 32 in this
step. For $t\in P$ we have
$12\beta_t=\Gamma_t(2\alpha\Gamma({\rm vol}_P)-f)$.
When present the Lorentzian four-volume
anticommutes with the $P$ generators, commutes
with $f$ and squares to $-1$. Thus for
$v,t\in P$ and $s\in W_0$,
\[
    R^{\rm spin}(v,t)s=-[\beta_v,\beta_t]s
      =-\tfrac1{72}\Gamma(v\wedge t)(4\alpha^2+f^2)s .
\]
Left Clifford contraction on the first
argument over an orthonormal frame with metric
signs gives $\Gamma({\rm Ric}^\sharp t)/2$
by the first Bianchi identity and the spin
lift convention. The mixed contributions
are zero. The Ricci endomorphism on $P$ is
$-\alpha^2/3-|B|^2/6$ by \eqn{HA1}. Taking a
non-null $t$ and using $d=4$ whenever
$\alpha\ne0$ gives
\[
                       f^2 s=\frac{6|B|^2}{d-1}\,s.           \tag{36}\label{eq:HA11}
\]
The symmetric $f$ satisfies ${\rm tr}(f^2)=32|B|^2$.
For $d=3,4$ a nonzero $B$ would require
$6N/(d-1)\le32$, impossible. For $d=5$
the six-dimensional Hodge dual of $B$
has three real rotation rates. The eigenvalues
of $f^2$ are the squared signed sums of these
rates, since the Clifford six-volume commutes
with the rotation and squares to $-1$.
Each sign pattern has complex multiplicity
four, by the trace of products of the plane
generators. Opposite signs give the same
square. Thus the real multiplicity in \eqn{HA11}
is divisible by eight and at least 24,
again impossible by the trace when $B\ne0$.
For $d\ge6$ every four-form on $Q$ is simple,
as $\dim Q\le5$. Hence a nonzero $F_0$ is a
nondegenerate simple volume multiple.

This completes the expanding case by \stepref{HA1}.
In the fixed case $F_0=0$ already gives
$F=p\wedge\phi$ and $\beta_p=0$, so \eqn{HA3}
gives $\nabla p=0$. It remains to rule out
a deformation of a nonzero simple limit
at the original point.

\par\needspace{10\baselineskip}
\section{Returning from the limit to the original flux}\label{sec:lift}
The limit forgets the positive-weight part of the four-form. We recover its constraints before drawing a conclusion about the original geometry. In particular, we keep the upper component of a lift from the lower projection.

\claim{HA9}{Null rotations and the spinor space before the limit}

Return to the fixed-vector case with $F_0\ne0$.
In the screen $E=D\oplus Q$ the two cases are
\[
\begin{array}{c|c|c}
 & (\dim D,\dim Q) & F_0\\\hline
\text{magnetic}&(5,4)&B\text{ a volume multiple on } Q\\
\text{electric}&(2,7)&p\wedge q\wedge A,\quad A\text{ an area multiple on }D.
\end{array}
\]
The adjectives refer only to the weight-zero
term in this part. Set $f=\gamma(B)$ and
$a=\gamma(A)$ on the spin sixteen.
Change the null complement by a null rotation
so that the remaining $\phi$ is perpendicular
to the translation image in \stepref{HA2}. This is a
linear change on the triple as $\psi=0$.
The isotropy now lies in the sum of $p\wedge D$
and the transverse rotations preserving
$A,B,\phi$. Indeed the rotation part preserves
$A,B$ and hence the translation image. The
rotation and translation variations of $\phi$
therefore lie in orthogonal spaces.

Let $U_+$ be the pure upper intersection and
$U_-$ the lower projection of the original $W$
in this frame. Recall $u+r=N$ with $u=\dim U_+$,
$r=\dim U_-$. Do not assume $W$ splits.
The invariant extension of $p$ has derivative
$T_p$ skew plus scalar by \eqn{HA3}.
The operator $\beta_p$ has just the upper-right
block $-\sqrt2(f+2a)/12$. Thus $T_p p=0$
by applying \eqn{HA3} to a pure upper square.
Mixed currents of pure uppers and arbitrary
lower lifts span the transverse directions
modulo $p$, since otherwise an invertible
transverse gamma would take $U_-$ into
$U_+^\perp$. Their images under $T_p$ are on
$p$ by the same formula. The zero transverse
block forces the scalar to vanish, so $T_p$
is a null rotation.

By infinitesimal equivariance, the difference
$\beta_p-\rho(T_p)$ makes zero polarised
change of each current on $W$ by \eqn{HA3}. It
has only the upper-right block proportional to
\[
                    L=f+2a+\gamma_z
\]
for some transverse $z$, a fixed nonzero
multiple of the null rotation vector when
that vector is nonzero. Testing against pure
uppers gives $L U_-\perp U_+$. Since $u+r>16$
this forces a nonzero kernel of $L$.
On unit vectors the squared norm has lower
bound
\[
   (c-|z_D|)^2+|z_Q|^2,\qquad
   c=|B|\text{ or }2|A|
\]
respectively. Indeed $f$ commutes with
$\gamma_{z_D}$ and anticommutes with
$\gamma_{z_Q}$ in the magnetic case, while
$[\gamma_z,a]=2\gamma(\iota_z A)$ and
$a^t=-a$ in the electric case.
Thus $z\in D$, $|z|=c>0$.
The transverse rotation isotropy fixes $z$
by invariance of $T_p$. Put $e=z/c$.
The operator $\gamma_z(f+2a)/c^2$ is a
trace-free symmetric involution, so
\[
           L=2\gamma_z\Pi_{\Delta^\perp},
                    \qquad \Delta=\ker L,\quad\dim\Delta=8 .
\]
The transverse test of the zero change of a
square of any lower lift gives
$(\gamma_z b,L b)=0$ for $b\in U_-$.
The left side is $2c^2|\Pi_{\Delta^\perp}b|^2$.
It follows that $U_-\subset\Delta$ and $u>8$.
In particular $\beta_p-\rho(T_p)$ vanishes
on $W$ here, without a general assertion of
trivial action for invariant fields.

The isotropy contains $p\wedge D$ in full.
In fact the upper-upper derivatives lie there,
since \eqn{HA2} gives only the contribution of
$F_0$ on this pair, supported on that space.
For any nonzero $x\in D$ the opposite test
$q\wedge x$ is proportional to the compression
of a symmetric traceless involution, from
$\gamma(x\wedge B)$ or $\gamma(\iota_x A)$.
A scalar compression is impossible since
$U_+$ meets both eights. Thus the zero-current
combinations span all the claimed derivatives.
Applying the spin lift gives
$\gamma(D)U_-\subset U_+$.

For a current lift with value $q$, the
lower-left block of its action is proportional
to $f-2a+\gamma_y=L^t+\gamma_{y-z}$ for some
$y\in E$. This follows from $\beta_q$ and
the opposite null-rotation block. It takes
$U_+$ into $U_-$. Projection to $\Delta^\perp$
therefore gives $\Pi_{\Delta^\perp}
\gamma_{y+z} U_+=0$, forcing $y=-z$ since
$u>8$. The lower-left block is now proportional
to $\Pi_\Delta\gamma_z$. Consequently
\[
       \gamma_e U_-\subset U_+
                \subset\gamma_e(U_-\oplus\Delta^\perp),
              \qquad 17\le N\le 2r+8,\quad 5\le r\le8 .       \tag{37}\label{eq:HA12}
\]

In the magnetic case put $D_0=D\ominus\R e$.
The space $\Delta$ is one chirality of the
four-volume of $D_0$ since $\gamma_e f$
is proportional to that volume. The span
$\gamma(D_0)U_-$ is $\Delta^\perp$, since a
missing spinor would give four orthogonal
gamma images in $\Delta\ominus U_-$ of
dimension at most three. Thus
\[
             U_+=\Delta^\perp\oplus\gamma_e U_- .
\]
In the electric case choose the unit $n\in D$
perpendicular to $e$ so that $\Delta$ is the
positive eight of $\gamma_n$. Then
\[
     U_+=V\oplus\gamma_e U_-,\qquad
        U_-\subset V\subset\Delta,\quad N=2r+\dim V .         \tag{38}\label{eq:HA13}
\]
Here $\gamma_n U_-=U_-$ and $\gamma_e$ exchanges
halves. For both cases write an arbitrary lower
lift as $(G b,b)$ with $G b\perp U_+$ by
subtracting a pure upper. In particular $G=0$
for $r=8$.

\claim{HA10}{Two quaternionic lines in the magnetic limit}

Consider the magnetic case of \stepref{HA9}. Put $U=U_-$.
Only the zero-weight term $B$ enters the
transverse rotation test of \eqn{HA2} on the pair
$(\gamma_e b',0),(G b,b)$ for $b',b\in U$.
The positive-weight term pairs two lower
components. The vector current is transverse
by orthogonality of the graph term. For
$Z=Z_0+Z_Q$ in
$\mathfrak{so}(D_0)+\mathfrak{so}(Q)$, the
lower block of the derivative test is
$(\gamma(Z_0)-2\gamma(Z_Q))f$ by disjoint
and contained blades respectively. Thus if
$Z$ is perpendicular to the rotation isotropy,
using $f|_\Delta=-c\gamma_e$ gives
\[
  \Pi_U\big(\gamma(Z_0)-2\gamma(Z_Q)
                    +\gamma_e\gamma_y\big)|_U=0,\quad y\in Q .
                                                                  \tag{39}\label{eq:HA14}
\]
Indeed a $D_0$ component of the vector correction
flips chirality, and the $e$ component is
scalar so vanishes by skewness.

One Hodge ideal of $\mathfrak{so}(D_0)$ acts
trivially on $\Delta$, the other acts by the
three quaternionic units, as follows by
multiplying the plane generators by the
four-volume. Take left notation for this
action. The ten bivectors of $\R e+Q$ give
all skew quaternionic-linear maps on
$\Delta\cong\mathbb H^2$. They commute with
the left units, are independent by the
Clifford trace with the chirality projector,
and have the requisite dimension ten.
The two eigenspaces of $\gamma_e$ in
$\Delta$ are quaternionic lines, of equal
size by anticommutation with $\gamma(Q)$.
The six rotations on $Q$ give all independent
right multiplications on these two lines,
by dimension and preservation of the lines.
Thus the active ideal and the $Q$ rotations
form a nine-dimensional algebra $\mathfrak a$
acting by $(L_a+R_b,L_a+R_{b'})$ for
imaginary quaternions $a,b,b'$.
Let $\mathfrak k$ be the projection of the
rotation isotropy onto $\mathfrak a$. It
preserves $U$ and its perpendicular
$P_0=\Delta\ominus U$.

On $\Delta$ write $\mathcal K$ for the space
of skew matrices in $\mathfrak{sp}(1)+
\mathfrak{sp}(2)$ with zero compression to
$U$. The four corrections $\gamma_e\gamma_y$
are perpendicular to $\mathfrak a$ by trace.
The coefficients $1,-2$ in \eqn{HA14} act by
an invertible diagonal map on $\mathfrak a$.
Hence
\[
                     \dim\mathfrak k\ge9-\dim\mathcal K .
\]
If $P_0$ lies in a quaternionic line, the
other line lies in $U$. Compression to that
line forces the left part of any element of
$\mathcal K$ to vanish, since it would otherwise
be a quaternionic-linear left imaginary unit
up to scale. Thus \eqn{HA14} forces the whole
active left ideal into $\mathfrak k$, making
$r$ divisible by four. This leaves only eight.

Otherwise $P_0$ has dimension two or three.
We have $\dim(\mathcal K\cap\mathfrak{sp}(2))
\le2$. In fact a nonzero such matrix has
real rank at most $2\dim P_0\le6$, hence
exactly four by quaternionic linearity. Its
image is a quaternionic line $A_0$ and it
vanishes on the opposite line by skewness.
The projection of $U$ to $A_0$ is isotropic
for an invertible skew form there, so has
dimension at most two. Thus $\dim(P_0\cap A_0)
\ge2$. There is only one possible line since
two such intersections would meet, and the
intersection has dimension exactly two since
$P_0$ lies in no line. On that line the space
of skew quaternionic-linear matrices has
dimension three and zero compression to the
projected two-plane is a nontrivial equation
since the imaginary right multipliers fill
the perpendicular of any unit vector.
This proves the bound, hence
$\dim\mathcal K\le5$ and $\dim\mathfrak k\ge4$.

Yet $\dim\mathfrak k\le3$. The two projections
of $P_0$ to the $\gamma_e$ lines are invariant
and have dimensions one, two or three. For
one or three the fixed line or fixed normal
determines the corresponding right multiplier
from the left one. For two the stabiliser in
$\mathfrak{so}(4)$ is abelian, so each of its
projections to the two quaternionic ideals has
dimension at most one. Whether a two-plane
occurs or not, these constraints leave at most
three dimensions in the triple $(a,b,b')$.
This excludes $5\le r\le7$.

\claim{HA11}{The last magnetic deformation}

When $r=8$, the upper column is full and
$U=\Delta$. Then $\mathcal K=0$. There is
also no hidden graph of rotations from the
active algebra into the inactive Hodge ideal.
Indeed \eqn{HA14} holds for arbitrary $Z_0+Z_Q$
perpendicular to the \emph{whole} rotational
isotropy, so this perpendicular lies entirely
in the inactive ideal by faithfulness and trace.
The rotations thus contain the entire active
ideal and $\mathfrak{so}(Q)$. By invariance
$\phi$ can have no $Q$ leg. The active ideal
has no invariant vectors or triples on $D_0$
and its invariant bivectors are precisely the
inactive ideal. Hence the only possibility is
\[
            F=B+\Psi,\quad \Psi=p\wedge e\wedge\omega,\qquad
                       \gamma(\omega)|_\Delta=0 .
\]
Write $P=\langle p,q\rangle+D$. All current
derivatives still preserve $P\oplus Q$.
In \eqn{HA2} for $t\in P$, $x\in Q$ the only
possible mixed term is the wedge with $\Psi$.
It vanishes for $t=p,e$. For $t=q$ the matrix
pairs opposite columns and vanishes by the
inactive action on $\Delta$. For $t\in D_0$
it pairs two lower inputs and flips $D_0$
chirality by the three $D_0$ slots. Also
$\Gamma(\Psi)W=0$ from its upper-right block.

The splitting extends by current transport
since it is isotropy invariant. Its projector
is parallel since its derivative along any
current is the commutator with a splitting
preserving derivative, with currents spanning.
Consequently mixed curvature vanishes, $B$
is parallel as a constant multiple of the
volume of $Q$, and $\Psi$ is a form on $P$
with $\nabla_x\Psi=0$ for $x\in Q$ by closure.
The preceding annihilation holds throughout
by homogeneity. Thus on actual solutions
\[
       \nabla_x s=\Gamma_x\Gamma(B)s/6,\qquad
       \nabla_t s=\beta_t s,\qquad x\in Q,\quad t\in P .
\]
Differentiate the first identity along $t$
and the second along $x$ using frames stationary
at the point. This is valid for the simplified
first equation as a field identity. For nonzero
$x$, $\Gamma_x\Gamma(B)$ is invertible,
commutes with $\Gamma_t\Gamma(B)$ and
anticommutes with odd blades supported on $P$.
The zero mixed curvature therefore gives
\[
   (-\Gamma_t\Gamma(\Psi)+3\Gamma(\iota_t\Psi))s=0 .
\]
Use $t=q$ on the full upper sixteen. The first
term kills $W$, so $\gamma_e\gamma(\omega)=0$.
It follows that $\omega=0$.

\claim{HA12}{Both mixed equations at the electric limit}

Use \stepref{HA9} in the electric case, with $U=U_-$,
$D=\langle n,e\rangle$, $\Delta=S_+(n)$
and $U\subset V\subset\Delta$.
Equation \eqn{HA13} implies $\dim V\ge7$ except
for $(r,\dim V)=(6,6)$. In the adapted complement
write
\[
   F=c_0 p\wedge q\wedge n\wedge e+p\wedge\phi,\quad
   \phi=\phi_3+e\wedge\sigma_e+n\wedge\sigma_n,\quad c_0\ne0 ,
\]
with $\phi_3,\sigma_e,\sigma_n$ on $Q$.
The missing $e\wedge n\wedge Q$ is exactly
the translation image in \stepref{HA2}.
Test \eqn{HA2} on $q\wedge x$ for $x\in Q$.
This bivector is perpendicular to the
isotropy. On pairs $(s,0),(Gb,b)$ for
$s\in U_+$, $b\in U$, only a transverse
vector correction is needed. Up to its
normalisation we get
\[
     (s,(\gamma_x T+3T\gamma_x)b)=(s,\gamma_y b),
          \qquad T=\gamma(\phi),\quad y=y(x)\in E .            \tag{40}\label{eq:HA15}
\]
To check the sign, $\Gamma(F)$ has diagonal
$c_0\gamma_n\gamma_e,-c_0\gamma_n\gamma_e$
and upper-right $-\sqrt2 T$. Then
$24\beta_q$ has diagonal $6T,-2T$ and
lower-left $4\sqrt2 c_0\gamma_n\gamma_e$.
In the symmetrisation with $C\Gamma_x$ the
upper-upper term vanishes by skewness of
$\gamma_x\gamma_n\gamma_e$. Thus $G$ drops out.

On $\Delta$ put
\[
 \tau_x=\gamma_e\gamma_x,\quad
 H=\gamma_e\gamma(\phi_3)+\gamma(\sigma_e),\quad
 K=\gamma(\sigma_n).
\]
With $P_U,P_V$ the projections to $U,V$,
testing respectively on $V$ and $\gamma_e U$
gives
\[
\begin{split}
 P_V(\tau_x H+3H^t\tau_x)P_U&=\lambda_x P_U,\\
 P_U(\tau_x K-3K\tau_x)P_U&=P_U(\mu_x I+\tau_{z_x})P_U ,
                  \qquad z_x\in Q .
\end{split}                                                    \tag{41}\label{eq:HA16}
\]
Indeed $T_0=\gamma(\phi_3)+\gamma_e\gamma(\sigma_e)$
switches halves and $T_0\gamma_e=-H^t$,
$\gamma_x T_0=-\tau_x H$. The $\gamma_n K$
part preserves halves and supplies the second
equation after multiplication by $\gamma_e$.

Compress the first row also on the left to
$U$. For $A=P_U\tau_x H P_U$ the condition
that $A-3A^t$ be scalar makes $A$ scalar.
For $b\in U$ and unit $b'\perp b$ in $U$,
$H b$ is perpendicular to all $\tau_x b'$,
which span $(b')^\perp$ by Clifford
multiplication. Two independent choices give
$H U=0$ and $\lambda_x=0$. Since the
$\tau_x U$ span $\Delta$, \eqn{HA16} gives
$H V=0$. A nonzero spin rotation on seven
axes has rank at least four on $\Delta$ by
varying one of the three plane signs. Thus
if $\dim V\ge7$, the skew part
$\gamma(\sigma_e)$, of rank at most two,
vanishes. The symmetric trace-free part
of rank at most one vanishes too. The
four-blades with one index $e$ are independent
on $\Delta$ by the chiral trace, since products
of two cannot contain the eight-volume.
Thus $\sigma_e=\phi_3=0$ in this range.

For all $r\ge5$, the symmetric part of the
second equation imposes scalar compression
on $U$ of every
\[
             \tfrac12\{\tau_x,K\}
                    =\gamma_e\gamma(x\wedge\sigma_n).
\]
If the skew form $\sigma_n$ has rank two or
four, take $x$ perpendicular to the support
or in one rotating plane, respectively.
The resulting nonzero multiple of a traceless
involution cannot have scalar compression to
a space of dimension greater than four.
For rank six with unequal absolute rates take
$x$ on an axis leaving two different nonzero
rates. The two blades commute and both them
and their product have trace zero. Thus the
four ordered distinct eigenvalues each have
multiplicity two. After subtracting a scalar
one inertia index is always at least four,
whereas $U$ would require both indices at
most three. This also covers $r=5$.

The last nonzero case is
$\sigma_n=a_0\omega$, $a_0>0$, with $\omega$
the sum of three unit area forms. On the
unit kernel axis $d_0\in Q$ the three blades
are commuting involutions with product a
signed identity by the chirality of $\Delta$.
The eigenvalues are $3a_0,-a_0$ or their
negatives with multiplicities two and six.
Scalar compression meets the six-space and
therefore must have its extremal eigenvalue.
Thus $U$ is contained in the six-space and
\[
          \gamma(\omega)|_U=\pm J|_U,\qquad
                          J=\tau_{d_0}.                         \tag{42}\label{eq:HA17}
\]
Here $J$ preserves that six-space. It need
not preserve $U$ when $r=5$.

\claim{HA13}{The exceptional pair of six-spaces}

Only for this paragraph assume $r=\dim V=6$.
Write $P_0=\Delta\ominus U$, of dimension two.
The transverse rotation isotropy $\mathfrak k$
lies in $\mathfrak{so}(Q)$ by \stepref{HA9} and
preservation of the area on $D$. It lifts
as pure rotations since the full $p\wedge D$
lies in isotropy. In particular $U,P_0$ are
invariant. Also $\dim\mathfrak k\ge8$.
Indeed for $Z\in\mathfrak{so}(Q)$ perpendicular
to the rotation isotropy use the transverse
test on $(\gamma_e b',0),(G b,b)$.
The lower block from \eqn{HA2} is $-\gamma(Z)a$.
After multiplying by $\gamma_e$ and restricting
to $\Delta$, it is proportional to $\gamma(Z)$.
Of the vector correction the $n$ term switches
halves and the scalar part drops by skewness,
so we get
\[
                    P_U(\gamma(Z)+\tau_y)|_U=0
                           \quad\text{for some }y\in Q .
\]
The 21 bivectors and seven $\tau_y$ give a
basis for the skew matrices on $\Delta$ by
chiral trace. The kernel of skew compression
has dimension $28-15=13$, so the perpendicular
in the 21 has dimension at most thirteen.

For an oriented orthonormal pair $v,w$ in
$P_0$, the equation $\tau_d v=w$ has a unique
unit solution $d\in Q$. It is unchanged by
oriented basis changes since $\tau_d^2=-I$,
so is fixed by $\mathfrak k$.
Then $\tau_d$ preserves both $P_0$ and $U$.
The action on $U$ is faithful since the spin
rank on $\Delta$ cannot be two. It cannot
preserve a real two-plane since
$\dim\mathfrak{so}(2)+\dim\mathfrak{so}(4)=7$,
nor a real line since adjoining its $\tau_d$
image would give such a plane. Hence there
are no nonzero intertwiners between $P_0$
and $U$. The equivariant graph
$G:U\to P_0\oplus\gamma_e P_0$ is zero.

Since $H U=0$ and $H$ commutes with
$\mathfrak k$, it is supported on $P_0$.
Its skew part again has rank at most two
and gives $\sigma_e=0$. Thus the remaining
$H$ is symmetric and trace-free on the
two-plane. It anticommutes with $\tau_d$,
so $\gamma(\iota_d\phi_3)|_\Delta=0$
by the Clifford anticommutator, giving
$\iota_d\phi_3=0$ by faithfulness. If
$\sigma_n\ne0$ then the stabilising kernel
axis $d_0$ in \eqn{HA17} satisfies $d_0=\pm d$
by uniqueness, since $U$ is then the entire
six-space. In particular it too annihilates
$\phi_3$ by contraction.

\claim{HA14}{An angular test and the horizontal Maxwell equation}

Suppose $\sigma_n=a_0\omega\ne0$ as in \eqn{HA17}.
The kernel unit axis $d=d_0$ is fixed
infinitesimally by the isotropy since
$\omega$ is preserved and the null rotations
are in $p\wedge D$. It thus extends to a
unit spacelike invariant Killing field by
\eqn{HA3}. Throughout a patch $\iota_d F=0$
and $F\wedge F=0$. Its derivative commutes
with every $p\wedge D$ and kills $d$, hence
has form
\[
             T_d=p\wedge u+R,\qquad u\in E\cap d^\perp,
                       \quad R\in\mathfrak{so}(Q),\ Rd=0 .
\]
Indeed the opposite null block would produce
boost and transverse components in the commutator
with $p\wedge D$. The remaining boost plus
rotation acts trivially on $D$, forcing the
boost scalar zero by skewness.

Use \eqn{HA3}. Both diagonal blocks of
$\beta_d=-\Gamma_d\Gamma(F)/12$ equal
$A=-c_0\gamma_d\gamma_n\gamma_e/12$. Its
upper-right block acts on $b\in U$ by
$\sqrt2 a_0\gamma_d\gamma_n\gamma(\omega)b/12$.
The possible extra term from $\phi_3$ in
\stepref{HA13} vanishes because $H U=0$ and
$\sigma_e=0$. On $b,\gamma_e b$ the two
diagonal actions are $-c_0 Jb/12$ and
$-c_0\gamma_e Jb/12$. Pair $(\gamma_e b',0)$
and $(Gb,b)$ in \eqn{HA3} against $x\in Q$.
The transverse current component is
$-(b',\tau_x b)$ and the pairing with
$p$ is zero. Only the diagonal blocks enter.
We obtain
\[
       P_U\tau_{Rx}P_U=\tfrac{c_0}{12}
                                   P_U[\tau_x,J]P_U .
\]
Equation \eqn{HA17} permits replacing $J$ in
the commutator by $\pm\gamma(\omega)$,
since both endpoints are in $U$ and the
operators are skew. The commutator is now
$\pm 2\tau_{\iota_x\omega}$. Compression of
$\tau_y$ is injective in $y$ since $r>4$
and a nonzero $\tau_y$ is invertible. Thus
the rotation form of $R$ is $\pm c_0\omega/6$.

Use $(G b,b)$ twice in \eqn{HA3} against $e$.
The left side has magnitude
$\sqrt2 |(u,e)|\,|b|^2$. The two diagonal
contributions cancel since $A$ is skew and
commutes with $\gamma_e$. By \eqn{HA17} the
remaining Clifford product
$\gamma_d\gamma_n\gamma(\omega)b$ equals
$\pm\gamma_e b$. Thus the right side has
magnitude $\sqrt2 |a_0|\,|b|^2/6$ and
$|(u,e)|=|a_0|/6$. The two tests have
kept the graph in the formula even for
the five-space.

Now $d{*}F=0$. As $F$ is horizontal with
respect to $d$, write $ {*}F=d^\flat\wedge
H_6$ with $H_6$ the horizontal Hodge dual
up to sign. Restrict the exterior derivative
to $d^\perp$, giving
$({\rm d}d^\flat)\wedge H_6=0$ there.
Since $ {\rm d}d^\flat$ is twice the form of
$T_d$, this is $\iota_{T_d}F=0$ on that
nondegenerate complement. But the coefficient
on $p\wedge n$ has just two contributions
of magnitudes
\[
         |c_0|\,|(u,e)|=|c_0a_0|/6,\qquad
        |a_0|\,|(\omega,R^\flat)|=|c_0a_0|/2 .
\]
The possible $p\wedge\phi_3$ has no $n$
slot. These magnitudes are incompatible with
cancellation. Thus $\sigma_n=0$.

\claim{HA15}{The last component fails the Einstein equation}

The only remaining deformation is the
exceptional case of \stepref{HA13},
\[
        F=F_0+\Psi,\qquad F_0=c_0 p\wedge q\wedge n\wedge e,
                        \quad \Psi=p\wedge\phi_3 .
\]
Here $\gamma(\phi_3)$ annihilates
$U+\gamma_e U$ by $H U=0$ and anticommutation
with $\gamma_e$. The graph vanishes. For
$P=\langle p,q,n,e\rangle$,
$\Gamma(\Psi)$ and $\Gamma(\iota_t\Psi)$
annihilate $W$ for all $t\in P$. Hence
$\beta_t(\Psi)W=0$. The mixed derivatives
of currents have just the simple $F_0$
contribution, which is zero as in \stepref{HA1}.
The splitting extends as a parallel one
by the same projector argument as \stepref{HA11}, and
$F_0$ is parallel. On the Lorentzian factor
\[
    \nabla_t s=\Gamma_t\Gamma(F_0)s/6,\qquad
    R^{\rm spin}(v,t)s=-\tfrac{c_0^2}{18}\Gamma(v\wedge t)s
                         \quad(v,t\in P).
\]
The first identity holds as a field identity
by transitivity, so there is no differentiation
of a discarded flux term. Contract as in \stepref{HA8}.
We obtain $\Gamma({\rm Ric}^\sharp t+c_0^2 t/3)W=0$.
No nonzero Clifford vector can kill $W$ by
dimension. In particular $ {\rm Ric}(q,q)=0$,
whereas \eqn{HA1} gives $|\phi_3|^2/2$. Thus
$\phi_3=0$. All nonzero simple limits in
the fixed-vector case have now reduced to
nondegenerate simple flux itself.

Combining \rstep{HA1}{HA15} yields the following
proposed implication for the actual current
isotropy with no restriction on the number
of spinors beyond the strict half bound.
\[
 \boxed{\quad\text{Unbounded current isotropy}
 \quad\Longrightarrow\quad
 \begin{array}{l}
    \text{local maximal supersymmetry, or}\\
    \text{a parallel nonzero null vector.}
 \end{array}\quad}
\]
The second alternative was treated in Section~\ref{sec:theorem}. In particular this
calculation uses no information about which
enhanced wave counts are realised.

\par\needspace{10\baselineskip}
\section{Central currents and opposite null directions}\label{sec:null}
We turn to bounded isotropy. The compact closure fixes a timelike vector. To use it in the spin representation we need more information about its extension. The next identities separate the action of a current from that of a vector field invariant under all currents.

\claim{TC1}{Screen obstruction for a null Killing field}

Take a smooth local bosonic solution
of the ordinary source-free eleven-dimensional
supergravity equations, in signature $(-,+,\ldots,+)$
and assume that a space of $N\ge21$ independent
real Killing spinors has zero spinorial Lie
derivative along a nonvanishing null Killing
vector field $p$. Here null means identically
null, and the vanishing is required on the whole
indicated space. Then the screen component of
$\iota_p F$ vanishes, and
\[
        (\nabla p)_o\in p\wedge p^\perp,\qquad
                     {\rm Ric}(p,p)=0 .                     \tag{43}\label{eq:TC1}
\]
The notation for the skew endomorphism is
$X\mapsto\nabla_X p$. The field need not be
parallel by this test alone.

Use the sign of the covariance calculations,
\[
          \nabla_X s=\beta_X s,\qquad
    \beta_X=\tfrac1{24}(\Gamma_X\Gamma_F-3\Gamma_F\Gamma_X).
\]
This is the opposite flux convention to \stepref{NW1},
so $F=-\mathcal F$ for the same spin equation.
The Einstein equation and the estimates below
are unchanged. In particular
$D_p=\beta_p-\rho(\nabla p)$ kills the evaluated
spinor plane, with spin lift normalised by
$[\rho(T),\Gamma(X)]=\Gamma(TX)$.

Fix a second null vector $q$, $(p,q)=1$, and
write the flux at the point as
\[
              F=p\wedge\phi+q\wedge\psi
                           +p\wedge q\wedge A+B ,
\]
identifying vectors with covectors. The
coefficient forms on the right are on the
Euclidean nine-screen. The null Killing
condition and constant norm imply
$(\nabla p)p=0$. Decompose $\nabla p$ into
a transverse rotation $R$ and a null rotation
$p\wedge z$ for $z$ transverse. In the null
spinor frame use upper and lower
sixteens, with
\[
  \Gamma(p)=\sqrt2\begin{pmatrix}0&I\\0&0\end{pmatrix},
\quad
  \Gamma(q)=\sqrt2\begin{pmatrix}0&0\\I&0\end{pmatrix},
\quad
  \Gamma(x)=\begin{pmatrix}\gamma_x&0\\0&-\gamma_x\end{pmatrix}
\]
for transverse $x$. The diagonal blocks of
$-D_p$ and their norm data are
\[
 \begin{split}
     A_1&=r-P,\qquad A_2=r+3P,\qquad
       r=S(R),\quad P=\gamma(\psi)/12,\\
   \langle r,P\rangle&=0,\qquad
   \|r\|^2=\tfrac18{\rm Ric}(p,p)
          =\tfrac1{16}|\psi|^2=9\|P\|^2 .
 \end{split}                                                \tag{44}\label{eq:TC2}
\]
In fact the other terms in $\beta_p$
contribute only above the diagonal, as does
the null rotation. Direct substitution of
$\Gamma(q)\Gamma(\psi)$ gives the two
coefficients of $P$. Use
$\|L\|^2=\tr(L^t L)/16$ on each real sixteen.
The two skew grades are trace orthogonal.
The constant-norm Killing identity
${\rm Ric}(p,p)=\nabla_i p_j\nabla^i p^j$
follows by applying the scalar Laplacian to
$|p|^2$ and using the Killing identity. The
null rotation has zero norm and pairs to zero
with the transverse rotation. Each orthogonal
two-plane with angular rate $a$ contributes
$2a^2$ here and $a^2/4$ to $\|r\|^2$.
Finally $(\iota_p F)^2$ in the form norm
equals $|\psi|^2$. These computations use the
spacetime Einstein equation, not a condition on
a limiting wave metric.

Suppose $r\ne0$. Upper triangularity and
the even skew ranks give
\[
            k_1+k_2\le 32-N\le11,\quad
                 k_1+k_2\le10,\quad
      k_j=\mathop{\rm rank} A_j,\quad
                  \mathop{\rm rank} r\le k_1+k_2 ,
                                                              \tag{45}\label{eq:TC3}
\]
the last bound from $4r=3A_1+A_2$.
For either $j$, write $\Pi_j$ for projection
onto the image of $A_j$. Since
$\langle A_j,r\rangle=\|r\|^2$, Cauchy--Schwarz
with \eqn{TC2} gives
\[
     \frac{\|\Pi_1 r\|^2}{\|r\|^2}\ge\frac9{10},
            \qquad
     \frac{\|\Pi_2 r\|^2}{\|r\|^2}\ge\frac12 .                \tag{46}\label{eq:TC4}
\]
These are bounds on two possibly overlapping
subspaces. No assumption on their relative
position is needed.

The spin rotation on the sixteen has signed
frequencies $\sum_{i=1}^4\pm a_i/2$, all
sign choices once. This follows by simultaneous
diagonalisation in orthogonal planes, with
all nonempty products of the four spin
generators traceless. The squared norm
fraction on a $k$-dimensional range is at
most the fraction in the largest $k$ squared
frequencies. In a singular basis the diagonal
of the projection has entries in $[0,1]$
and sum $k$.
If the rank is at most ten, at least six
sign choices give zero. Take the $a_i$
nonnegative and omit the zero frequencies
when comparing sign choices.
With two active rates they must agree, giving
rank eight with eight equal nonzero singular
values. With one or three active rates
there are fewer than six zeros, since with
three the largest must equal the sum of the
others for any cancellation.
With four active rates the positive sign sets
giving zero are incomparable under inclusion.
If one is a singleton its complement is the only
other possible one. Thus at least six require
all six pairs to be present, so all four rates
agree. This gives rank ten with two squared
frequencies four times the other eight.
In this case the largest eight carry only
$14/16$ of the total. Thus \eqn{TC4} needs
$k_1\ge10$ and $k_2>0$. For rank eight
it needs $k_1\ge8$ and $k_2\ge4$. Both
contradict \eqn{TC3}. Hence $r=P=0$, proving \eqn{TC1}.

\claim{TC2}{Two fixed directions rule out a nonflat geometry under trivial spin action}

Suppose now that there are orthonormal
invariant vector fields $t,x$, timelike
and spacelike respectively, both Killing
and both acting trivially on the same
$N\ge21$ Killing spinors. Here only their
constant mutual metric and these Killing
and spinor properties are needed.
Then the geometry is locally flat and the
flux vanishes.

Indeed apply \stepref{TC1} to $p=t+x$ and $q=t-x$.
The normalisations of the dual null vectors
used to compute \eqn{TC2} can be adjusted
independently. With the common transverse
nine-dimensional space,
\[
             \nabla p=p\wedge z,\qquad
              \nabla q=q\wedge z',\qquad z,z'\perp t,x .
\]
The constant-norm Killing condition for $t$
gives $(\nabla t)t=0$, hence $z'=-z$.
In particular $T=\nabla t=x\wedge z$ is
a simple spatial rotation. Its spin lift
$C_T$ has all singular values equal.
For the positive definite spin metric from
$t$, define the norm by normalised trace on
the 32. Split $F=B_t-t\wedge E_t$ into
spatial forms, $E_t=\iota_t F$. Then
\[
   \|\beta_t\|^2=(|B_t|^2+4|E_t|^2)/144,\qquad
   \|C_T\|^2={\rm Ric}(t,t)/8
            =(3|B_t|^2+6|E_t|^2)/144 .                     \tag{47}\label{eq:TC5}
\]
Here the spatial Clifford generators are
symmetric and $J=\Gamma(t)$ is skew. The
operators $-J\Gamma(B_t)/12,\Gamma(E_t)/6,C_T$
are mutually orthogonal skew matrices by
their spatial grades $6,3,2$. The signs
do not enter \eqn{TC5}. The first two terms sum
to $\beta_t$. Thus a nonzero flux would give
$C_T\ne0$, and projecting $C_T$ on the image
of $\beta_t-C_T$ as in \eqn{TC4} would require
a squared norm fraction at least
\[
             \frac{\|C_T\|^2}{\|C_T\|^2+\|\beta_t\|^2}
                            \ \ge\ \frac35 .
\]
It is at most $11/32$ since this image has
dimension at most eleven. This proves
$F=0$. The current vectors are now parallel
and span by the elementary argument of \stepref{NW2},
so the Riemann tensor vanishes.

The hypothesis on the action on spinors is
substantive. For a vector fixed by the
isotropy of the algebra of currents, extend it
by local transitivity. If non-null this
extension is Killing by \stepref{HA1}, whose proof
up to its conformal factor only needs $N>16$.
For clarity, the constant norm and
commutation with all currents give
$g(v,\nabla_X v)=0$ and
$\nabla_K v=\nabla_v K$. For every null $l$
one can choose a nonzero Killing spinor in
$\ker\Gamma(l)$ at the point by dimension,
whose current is parallel to $l$ by the
semidefinite null test and causality. For that square $K$,
$g(K,K)\le0$ on the neighbourhood with
equality here. Hence
$g(K,\nabla_K v)=g(K,\nabla_v K)
=\tfrac12 v(g(K,K))=0$ at this point.
Rescale to get $g(l,\nabla_l v)=0$.
Use the opposite rays $t\pm x$ of \stepref{HA1}.
By polarisation,
$\nabla v$ is a skew map plus a scalar, the
scalar being zero for non-null $v$. Constant
norms and inner products are preserved
by the transitive action. To apply \stepref{TC2} one
must still establish that both spinorial
Lie derivatives vanish. Equivalently one
needs this for every timelike vector in
their plane, by linearity. At $N\ge23$ the
linear argument of \stepref{HA23} supplies it.
At 22 one must address the exceptional
images or assume zero restriction. No
such automatic step is assumed here at 21.

\claim{TC3}{A forced central rotation and its signed frequencies}

Let $N>16$ and use the full space $W$ of
Killing spinor germs, identified at a chosen
point $o$. Suppose the current isotropy
fixes the unit time direction $t$ and has
no nonzero fixed vector in $V=t^\perp$.
Use the invariant extension of $t$.
It is Killing by the argument of \stepref{TC2}.
Put $T=\nabla t$ and
$U_x=J\Gamma(x)$ for $x\in V$, $J=\Gamma(t)$.
The latter are real symmetric Clifford
matrices for the positive spinor metric
$-C(\cdot,J\cdot)$ with an appropriate sign
of the Majorana form $C$. Use
\[
       g(t,\kappa(s,s'))=-\langle s,s'\rangle,
 \qquad
       g(x,\kappa(s,s'))=\langle s,U_x s'\rangle .
\]
Write $P$ for orthogonal projection to $W$,
$Q=I-P$ and define the positive symmetric
operator $H$ on $V$ by
\[
   (x,H y)=\frac1N\tr(P U_x P U_y),\qquad
     (2-32/N)I\ \le H\le I.                                  \tag{48}\label{eq:TC6}
\]
In fact for a unit $x$ the trace is at most
$N$ and is $2N-32+\tr(Q U_x Q U_x)$ by
the Clifford relation. This estimate uses
positivity on the real spin representation.

With any orthonormal basis $s_a$ of $W$ at
$o$, take the actual vector field
\[
                   X_*=\frac1N\sum_a\kappa(s_a,s_a).
\]
At $o$ its value is $t$, since the sum is
invariant under the current isotropy and
there is no spatial fixed vector. Its flows
commute with $t$. Thus $X_*-t$ vanishes
at $o$ and has spatial derivative
$Z=(\nabla X_*)_o-T$. Then
\[
              \boxed{\quad Z=-2H T,\qquad HT=TH .\quad}       \tag{49}\label{eq:TC7}
\]
In particular $\ker Z=\ker T$. This includes
zero eigenvalues and eigenvalue degeneracies.

To prove this, take any infinitesimal current
symmetry $K$ with value $y$ spatial, possible
by the spanning argument. Its action on
Killing spinors by spinorial Lie derivative
is a matrix $A_y$ on $W$ in the above basis.
Different choices of lift differ by a skew
matrix. Differentiating the inner products
$-g(t,\kappa(s_a,s_b))$ in direction $K$
can be done in two ways. Lie differentiation
uses $[K,t]=0$ and equivariance of the spinor
current under isometries. Covariant
differentiation uses
$\nabla_t\kappa=\nabla_\kappa t=T\kappa$
and skewness of the current derivative.
Together they give
\[
                    A_y+A_y^t=-2 P U_{Ty}P|_W .
\]
Now $[K,X_*]$ evaluated at $o$ equals
$Zy$. Its spatial pairings obtained by
summing the transformed squares are
\[
     g(x,[K,X_*])=\frac1N\tr(PU_x P (A_y+A_y^t))
                          =-2(x,H T y).
\]
Here matrices on $W$ are extended by zero.
Both $Z$ and $T$ are skew, which proves
commutation. The direct bracket proof
avoids an earlier route via the Hessian of
the determinant of the spinor Gram matrix,
which alone only tests the restriction to
the range of $T$.

If the spinorial Lie derivative along $t$
is zero on $W$, then $t$ preserves $F$ as
well. Indeed every two-form bilinear is
invariant by equivariance. By its differential
identity $d\omega=\pm\iota_K F$, Lie
differentiation gives
$\iota_K\mathcal L_t F=0$ since $[t,K]=0$.
Currents span at every point. Consequently
$Z$ preserves the flux, the space $W$ in
the spin representation and the timelike
choice, and commutes with the entire
current isotropy. The last assertion
follows also since $X_*$ is invariant
under this isotropy and $t$ invariant
under all the currents. It is sufficient
to use the isotropy enlarged by $Z$,
without presuming that $t$ was itself
a linear combination of the currents.

Choose oriented spatial two-planes in
which the rates of $T$ are $c_j\ge0$,
and denote the rates of $-Z$ by $z_j$.
By \eqn{TC6}--\eqn{TC7} one has
\[
             2(2-32/N)c_j\le z_j\le 2 c_j.                    \tag{50}\label{eq:TC8}
\]
For example at $N=22$ the lower constant
is $12/11$. A nonzero electric field
$E_t=\iota_t F$ requires a zero weight
in $\Lambda^3 V$ for these $z_j$.
For nonzero $z_j$ on all five planes
this means some $z_i+z_j=z_k$ on three
distinct planes. Indeed each axis has
weight $\pm z_i$, and the two axes from
a single plane have total zero.
This conclusion concerns the rates of
$Z$. Replacing them by the rates of $T$
in this exact resonance would be unjustified.

\sub{The role of the spinor complement}

Still assume there is no isotropy-fixed
spatial vector. Use $\mathcal C_U(A)
=\sum_i U_i A U_i$ for ten orthonormal
vectors. On the grade $k$ matrices for
the generators $U_i$ it acts by
$(-1)^k(10-2k)$. The symmetric grades of
the 32 by 32 real matrix algebra are
$0,1,4,5,8,9$. This follows by reversal
of products and trace orthogonality
of all $2^{10}$ words. The invariant
projection $Q$ has neither grade one
nor grade nine since both are spatial
vector representations. Put $c=32-N$
and $Q_8$ for its grade-eight part.
Using the unnormalised squared norm
$|L|_{\rm HS}^2=\tr(L^t L)$ gives
\[
  \sum_i |Q U_i Q|_{\rm HS}^2
   =\tr(Q\mathcal C_U(Q))
   =2c+\frac{c^2}{4}-2|Q_5|_{\rm HS}^2-8|Q_8|_{\rm HS}^2 .
                                                              \tag{51}\label{eq:TC9}
\]
This constrains the sum of the factors
in \eqn{TC8}. For instance at $c=10$ the left
side is at most 45.

The skew matrix $D=\beta_t-\rho(T)$ has
grades $2,6,7$ for these generators,
respectively $-\rho(T)$, the magnetic
term and the electric term. In fact
$U_i U_j=\Gamma_i\Gamma_j$, while a
spatial triple for $\Gamma$ is dual to
a seven-blade for $U$. If $D\ne0$, normalise
$D$ and all its parts by its Frobenius norm.
Let $a,b,e$ be their squared norms in
this order. By \eqn{TC5},
$a+b+e=1$ and $a=3b+3e/2$, so
\[
       \sum_i\tr(D^t U_i D U_i)=6a-2b+4e=4+3e .              \tag{52}\label{eq:TC10}
\]
When $D$ kills $W$, $D=Q D Q$ by skewness.
In this case each term on the left can
use $Q U_i Q$ in place of $U_i$.
Equations \eqn{TC9} and \eqn{TC10} are constraints
on the same ten matrices. Directly comparing
the normalised averages would require
information on the singular values of $D$,
which have not been assumed equal.

\par\needspace{10\baselineskip}
\section{A causal current from the structure of the algebra}\label{sec:target}
The aim is to find a causal current whose spinorial Lie derivative vanishes on every solution. We first treat splittings, ideals and parity. The remaining even dimensions require a representation argument.

\claim{CC1}{Scope and assertion}

Use the smooth, bosonic, local, source-free
classical eleven-dimensional equations of
\stepref{TC1}, with the full real space $W$ of Killing
spinor germs at a point $o$. Write $N=\dim W>16$.
Let $\mathfrak g$ be the real span of their
vector currents as fields and $\mathfrak h$ the
kernel of evaluation on $\mathfrak g$. The
adjoint action on $W$ is by spinorial Lie
derivatives. We use the vector-current
superalgebra, in particular
\[
 \begin{gathered}
 [s,s']=\kappa(s,s'),\qquad [[s,s],s]=0,\\
 [X,[s,s']]=[[X,s],s']+[s,[X,s']],\qquad
       [M_X,M_Y]=M_{[X,Y]},\quad M_Xs=[X,s].
 \end{gathered}                                                  \tag{53}\label{eq:CC1}
\]
Here $X,Y\in\mathfrak g$, $s,s'\in W$.
One may use either common flux sign consistently.
The differential inputs to these properties are
the Killing equation, flux invariance and the
odd Jacobi identity on actual solutions, using
\stepref{HI1} for the flux and \stepref{HI2} for the odd identity. See also
\href{https://arxiv.org/pdf/hep-th/0409170\#page=5}{%
Figueroa-O'Farrill, Meessen and Philip, section 4}
for the Killing superalgebra and its odd Jacobi
identity.
All dimensions below are real unless specified.
The claim concerns a neighbourhood, with no
assumption of global completeness.

We prove two assertions.
\begin{enumerate}
\item If $N$ is odd, there is a nonzero
central current $P\in\mathfrak g$, everywhere
future causal, with $M_P=0$ on the whole $W$.
The same assertion holds for every $N>16$ if
$\mathfrak g$ is nonreductive, or if $W$ splits
nontrivially into mutually current-orthogonal
subspaces as fields.
\item If this conclusion fails, $\mathfrak g$
is reductive. If its noncompact semisimple
part is nonzero, there is just one noncompact
simple ideal, and no nonzero trivial summand
for its action on $W$. If $\mathfrak g$ is of
compact type and the conclusion fails, it
has a central timelike element acting on $W$
as a nonzero multiple of a complex structure.
\end{enumerate}
In particular, if the only fixed vectors
of $\mathfrak h$ are on one timelike line,
the unit time of that line in the first
case preserves the flux and acts trivially
on the solution space. No such alignment with a chosen
time is implied when there are other fixed
directions. The null possibility is essential
in the absence of this fixed-line hypothesis.
We will not infer parallelism from centrality
alone.

\claim{CC2}{Where a splitting has to be visible}

Choose a future unit time $t$ at $o$. Use the
positive spin metric given by $-g(t,[s,s'])$
there, and spacelike symmetric Clifford generators
$U_x=\Gamma(t)\Gamma(x)$, $x\in t^\perp$.
We need the real causal square property, the
semidefinite null pairing with kernel
$K_p=\ker\Gamma(p)$ of dimension sixteen,
and the spanning proof of \stepref{NW2}. In particular
the cone of sums of squares evaluated at
$o$ is the entire future cone. Every real
future null ray is reached by the square of
a nonzero spinor, by intersecting $W$ with
$K_p$. Conversely a nonzero spinor with
current on a null ray belongs to its $K_p$.
Any element of $\mathfrak g$ commuting with
a transitive subalgebra is determined as a
field by its value at $o$.

Suppose $W=A\oplus B$ with
$[A,B]=0$ as fields, both summands nonzero.
There is an ordering such that the squares
of $A$ reach every real null ray at $o$,
\[
                a=\dim A\ge10,\qquad b=\dim B\le7 .
                                                                  \tag{54}\label{eq:CC2}
\]

For generic $p$ let $r$ be the dimension of
the projection of a given summand to $S/K_p$,
$S$ the real Majorana module, and $k$ the
dimension of its kernel. These are constant
off a proper analytic set by minors. Opposite
summands are orthogonal in the definite
quotient pairing, so the sum of the $r$'s is
at most sixteen. The sum of the $k$'s is
positive. If $k>0$, projectivising the kernel
bundle over the open set gives dimension
$9+k-1$, at most $r+k-1$ since its projection
into the projective summand has a smooth left
inverse on the image by the normalised current.
Thus $r\ge9$ and exactly one summand, called
$A$, has $k>0$. Its incidence persists at every
ray by closedness, proving \eqn{CC2}. Its currents
already act transitively. By odd Jacobi the
squares of each summand annihilate the other
summand, hence the two sets of squares commute.

At one point put $\Gamma(V)B$ for the linear
span of all Clifford images, with $V=T_oM$.
An important constraint is
\[
                  \dim\Gamma(V)B\le32-a\le15+b                 \tag{55}\label{eq:CC3}
\]
by orthogonality to $A$ for the nondegenerate
Majorana pairing. This is a real estimate.
The splitting assertion follows directly from \rstep{CC24}{CC25}, including the final argument for fields.

\claim{CC24}{Two-form test at every null ray}

The following direct splitting test uses
only real pointwise Clifford algebra. Consider
two nonzero subspaces $A,B$ of the eleven-dimensional
Majorana spin module with
\[
           \kappa(A,B)=0,\qquad \dim A+\dim B>16.
\]
Then after interchanging them if needed, $A$
meets every null kernel $K_p$, and all nonzero
squares on $B$ point along one causal ray.

In fact at any real future null vector $p$
the pairing $-g(p,\kappa(-,-))$ is definite
on the sixteen-dimensional quotient by $K_p$.
The images of the two spaces are orthogonal
there, so at least one of them loses rank.
The rank-drop loci on the sphere of rays are
real analytic by minors of Clifford multiplication.
Two proper such loci cannot cover a connected
sphere. Thus one, say $A$, meets all $K_p$.

For $b\in B$ put $v_b=\kappa(b,b)$ and
$\Omega_b(v,w)=C(b,\Gamma(v\wedge w)b)$,
with the skew Majorana pairing $C$ of \stepref{CC1}.
The claim at a fixed $p$ is that on the
Euclidean screen $p^\perp/\R p$ there exists
a \emph{single unit vector} $n(p)$ such that
\[
         \Omega_b(p,s)=-g(p,v_b)\,(n(p),s)
              \qquad(s\in p^\perp,\ b\in B).                 \tag{56}\label{eq:CC29}
\]
Here and below the pairing on the screen uses
the class of $s$. Indeed choose a null frame
with $(p,q)=1$, $\Gamma(p)=\sqrt2 E_{12}$,
$\Gamma(q)=\sqrt2 E_{21}$, $C=E_{12}-E_{21}$,
and transverse $\diag(\gamma_s,-\gamma_s)$.
Choose a unit upper spinor $a$ from $A\cap K_p$.
The lower component $d$ of each $b$ is
orthogonal to every $\gamma_s a$ by the mixed
vector current. By the nine-dimensional
Clifford identity in \stepref{NW5}, those images fill
$\R a\oplus S_-(n_a)$, with $n_a$ the unit
Hopf vector of $a$. Thus $\gamma(n_a)d=d$ and
$(d,\gamma_s d)=|d|^2(n_a,s)$, by
anticommutation for $s\perp n_a$. Multiplying
the two sides by $\sqrt2$ gives \eqn{CC29}, also
if $d=0$. A common reversal of the two-form
sign reverses all $n(p)$ and makes no difference.

\claim{CC25}{Opposite rays force the currents to agree in direction}

Suppose two such currents point in distinct
directions. Their sum is timelike. Rescale the
two spinors by a common factor so the sum is
a unit future time $t$. Write
$v_1=c t+y$, $y\perp t$, $y\ne0$, and use
$\Omega=\Omega_1+\Omega_2$. For $p=t+x$,
$x$ any spatial unit vector, identify the
screen with the spatial $x^\perp$ and let
$P_x$ denote orthogonal projection there.
In this splitting the screen vector dual to
$\Omega(p,-)$ has the form
\[
                P_x X+Kx,\qquad K^t=-K .
\]
Here $X$ is dual to $\Omega(t,-)$ on the
spatial ten-dimensional space and $(Kx,s)=\Omega(x,s)$
for spatial inputs. Use analogous subscripts
for the first two-form. Equation \eqn{CC29} gives
\[
 \begin{split}
             |P_x X+Kx|&=1,\\
             P_x X_1+K_1x&=(c-(y,x))(P_x X+Kx).
 \end{split}                                                   \tag{57}\label{eq:CC30}
\]
Taking the even part under $x\mapsto-x$
in the second equation gives
\[
                P_x(X_1-cX)=-(y,x)Kx .
\]
Choosing two independent $x\perp y$ gives
$X_1=cX$. Now $Kx=0$ off one equator, hence
$K=0$. The first equation fails on any unit
$x$ parallel to $X$ or immediately if $X=0$.
This contradiction proves \stepref{CC24}. Moreover
the two-forms on the single ray agree when
their currents agree, since a difference
with zero screen vectors has $P_x X=Kx=0$
for all $x$ by parity. No smooth choice
of $n(p)$ was needed.

If $A\oplus B=W$ and the mixed current vanishes
\emph{as a field}, then by the odd Jacobi
identity each sector's squares annihilate the
other sector and the two sets of squares
commute. Those of $A$ attain all null rays at
the reference point, so act transitively.
The proportional squares of $B$ are therefore
proportional as fields, by transporting along
$A$'s currents. A nonzero generator kills
every vector of $B$ by the three-odd identity,
kills $A$ as above and is central by equivariance.
This proves the splitting assertion of \stepref{CC1},
including the property of $B$ needed for \stepref{CC8}.
The conclusion about fields requires this
extra hypothesis. The pointwise test alone
does not turn a zero value into a zero field.

\claim{CC5}{The nilpotent ideal supplies a central causal element}

This step does not need a prior boundedness
assumption on the isotropy. Let
$\mathfrak n$ be the nilradical of the
finite-dimensional real $\mathfrak g$.
Fix a future unit time at $o$ and write
$\lambda(Y)=-g(t,Y_o)$. Thus
$\lambda([s,s])$ is positive definite.
For any $X\in\mathfrak g$,
\[
        e^{u\ad X}[s,s]=[e^{uM_X}s,e^{uM_X}s]                 \tag{58}\label{eq:CC5}
\]
for all real $u$ by finite-dimensional
equivariance. In particular the left side
evaluates to a causal vector, without
extending the spacetime flow to these
parameters.

If $(\ad X)^2=0$ then this vector is
affine and causal for both signs of $u$.
Its time pairing is constant, since it is
nonnegative. The right side proves $M_X$
skew in the chosen positive spin metric.
Then $\ad X$ on $\mathfrak g$ is semisimple
as it is induced from a skew operator on
$\operatorname{Sym}^2 W$. Thus $\ad X=0$.
In particular every abelian ideal is central.

If $\mathfrak n$ had nilpotency class $r\ge3$,
the $(r-1)$st lower central term, starting
with $\mathfrak n$ itself, would be an
abelian ideal in $\mathfrak g$ since
$2r-2>r$. Centrality contradicts the last
nonzero bracket. Thus $\mathfrak n$ is
at most two-step and $[\mathfrak n,\mathfrak n]$
is central. If $\mathfrak n$ is central the
radical is also central, since its commutator
with the full algebra lies in $\mathfrak n$
by Lie's theorem and the radical is then
nilpotent. This gives a reductive algebra.

For a nonreductive algebra take a noncentral
$X\in\mathfrak n$. Then $(\ad X)^3=0$ and
$(\ad X)^2\ne0$. Since the squares span,
choose $s$ with
\[
                   P=[X,[X,[s,s]]]\ne0 .
\]
It belongs to the centre, so cannot vanish
at $o$ by transitivity. By \eqn{CC5} its value
is future causal as the leading coefficient
up to a positive factor. Its action $M_P$ is
skew by centrality and \eqn{CC5}, and
$\tr M_P^2=0$ since $M_P$ is a commutator
commuting with its two entries. Thus $M_P=0$.
This argument applies also if all the squares
used in forming the polynomial are timelike
but its quadratic coefficient is null.

\claim{CC6}{The parity obstruction for a noncompact simple factor}

Suppose now $\mathfrak g$ is reductive with a
noncompact real simple ideal $\mathfrak s$.
The following use of the elementary structure
theory of semisimple Lie algebras avoids any
list of real forms of Lie superalgebras.
We claim
\[
 W=W_s\oplus W_0,\quad W_s=\mathfrak s W,\quad
 W_0=W^{\mathfrak s},\quad [W_s,W_0]=0,\quad
             0<\dim W_s\ \text{is even}.                      \tag{59}\label{eq:CC6}
\]
Complete reducibility gives the decomposition
and the action is nontrivial, since otherwise
the ideal commutes with all squares. We include
the argument for the less direct assertion
about dimension.

Choose a Cartan decomposition
$\mathfrak s=\mathfrak k+\mathfrak p$.
Average $\lambda$ over the compact adjoint
subgroup with algebra $\mathfrak k$, acting
trivially on the complementary ideals.
The average $\lambda_*$ remains strictly
positive on every nonzero square by \eqn{CC5},
using products of exponentials in the connected
compact subgroup. Its restriction to
$\mathfrak s$ is nonzero. In fact the action
of some $H\in\mathfrak p$ on $W$ has a real
nonzero eigenvalue $b$ and real eigenvector
$v$. This follows from the compact real form
$\mathfrak k+i\mathfrak p$ of the complexified
algebra, by making its representation unitary.
Every $H$ in $\mathfrak p$ then acts by a
Hermitian operator, and the action on
$\mathfrak s$ is faithful as a representation
of a nontrivial simple factor. The square
$[v,v]$ is nonzero of $\ad H$ weight $2b$,
so lies in $\mathfrak s$.

By the Killing pairing, $\lambda_*|_{\mathfrak s}$
corresponds to a nonzero element commuting
with $\mathfrak k$. There is no fixed vector
in $\mathfrak p$ under $\mathfrak k$.
Indeed $\mathfrak p$ is irreducible over the
reals, since an invariant orthogonal splitting
has commuting summands by invariance and
nondegeneracy of the Killing form on
$\mathfrak k$, yielding commuting ideals
by adjoining the brackets of each summand.
Here $\mathfrak p+[\mathfrak p,\mathfrak p]$
is already a nonzero ideal, hence all of
$\mathfrak s$. The trivial irreducible
case contradicts simplicity. This proves
there is a nonzero central $Z\in\mathfrak k$,
whose action on $\mathfrak p$ is invertible
by the same irreducibility. In particular
$\mathfrak s$ cannot be of complex type viewed
as real, since in that case its maximal compact
algebra is a compact real form with zero centre.
A maximal torus algebra $\mathfrak a$ in
$\mathfrak k$ is a compact Cartan of
$\mathfrak s$, since $Z\in\mathfrak a$ and
the centraliser in $\mathfrak p$ is zero.

Use the complex root system for this Cartan.
No root is a weight of $W_\C$. First take
a noncompact root $\alpha$, meaning that
its root space lies in $\mathfrak p_\C$.
Its rank-one real algebra is split
$\mathfrak{sl}_2(\R)$, with a real hyperbolic
element conjugate over $\C$ to the coroot.
To see the sign, real conjugation sends
a root vector $E$ to a vector on the opposite
root line, with positive Killing pairing for
$\mathfrak p_\C$. Normalise
$[E,\overline E]=H_\alpha$ by rescaling
$E$, since the squared length of the root
on the real span of the coroots is positive.
Then $H=E+\overline E$ is real and conjugate
to $H_\alpha$ in the complex rank-one group.
If $\alpha$ were a weight, this $H$ would
have a real weight-two eigenvector in $W$.
Its square would have weight four on
$\mathfrak g$, impossible since all Cartan
integers of a reduced crystallographic root
system have absolute value at most three.
For any given root its Weyl orbit spans the
root space of weights over the reals, by
irreducibility. Some member is nonzero on
$Z$, hence noncompact, since $Z$ is central
in $\mathfrak k$. Weyl invariance of the
weights now proves the assertion for all
roots.

On $W_s$ there can be no weight zero either.
All the root operators would kill such a
vector, as would the Cartan, contradicting
the absence of trivial summands. The real
action of the compact Cartan thus splits
into real two-dimensional rotations, giving
the parity in \eqn{CC6}. Finally, fixing an input
in $W_0$, its bracket with $W_s$ intertwines
the $\mathfrak s$-actions. The target consists
of trivial modules and one adjoint module.
Neither can occur, proving \eqn{CC6}.

If $W=W_s$, a second noncompact simple
ideal is impossible. For example its
action commutes with $H\in\mathfrak p$
as used above, and preserves each of
its nonzero real eigenspaces. On every
such space it preserves the positive form
$\lambda([v,v])$, because those squares
belong to $\mathfrak s$. Thus its action
there vanishes, since a noncompact simple
Lie algebra cannot inject into a compact
one. These eigenspaces already span $W_s$
as $H$ varies. Indeed their sum is the sum
of the images of $\mathfrak p$, hence is
$\mathfrak s W$ by the commutator formula.
The resulting trivial action on $W$ is
impossible. This proves both assertions
needed for the noncompact case.

\claim{CC7}{Compact type and conclusion}

Suppose the reductive algebra is of compact
type. Take the sum of squares of a basis
of $W$, then average this element of
$\mathfrak g$ by the compact connected
adjoint group of the semisimple part.
Every conjugate evaluates to a future
timelike vector by \eqn{CC5}, since the squares
of any basis cannot all be parallel null
by the rank sixteen bound. Thus the average
is a central timelike current. Normalise
it to unit time $t$ by transitivity.
Its action is skew by \eqn{CC5}. Distinct
eigenspaces of $-M_t^2$ have mixed bracket
zero as fields by \eqn{CC1}, since $t$ is central.
Hence a splitting gives the first assertion
of \stepref{CC1} by \rstep{CC24}{CC25}. Otherwise $M_t$ is zero
or a scalar times a complex structure, the
latter possible only in even dimension.
Together with \rstep{CC5}{CC6} this proves \stepref{CC1}.

All references to compactness here concern
finite-dimensional adjoint or isotropy
matrices. In particular averaging did not
use a global compact spacetime or a global
spin structure on it.

\claim{CC8}{Strengthening the conclusion under bounded current isotropy}

Suppose the current isotropy fixes a timelike
vector. This holds if its connected linear
group is relatively compact, by averaging.
In each case giving the central causal
conclusion of \stepref{CC1} we obtain the following
stronger alternative:
\[
 \boxed{\begin{array}{l}
 \text{A central timelike current acts
 trivially on all spinors, or}\\
 \text{there is a nonzero parallel null
 direction.}
 \end{array}}                                                  \tag{60}\label{eq:CC6a}
\]
In the second case the Einstein equation gives
pure null flux along that direction or zero,
as in \stepref{NW2}. We do not assert that every central
null current acting trivially is parallel.

Assume the first possibility fails and use
the central null $p$ supplied by \stepref{CC1}. Choose
the invariant future unit time $t$ and
normalise $g(p,t)=-1/\sqrt2$. This time is
Killing by \stepref{TC2}. Since $p$ is an actual
current, it commutes with $t$. Their pairing
is constant by transitivity. Thus
\[
           T_p t=T_t p=0,\qquad T_v X=\nabla_X v.
\]
Indeed the two terms are equal by torsion
freeness and their sum is zero by the Killing
equations. Take $q=p-\sqrt2 t$ with $(p,q)=1$.
Then $T_p$ is just a transverse rotation $R$
on the nine-dimensional space $\{p,q\}^\perp$ and $T_t$
also has only transverse components. The
column spin metrics of \stepref{TC1} are Euclidean
and mutually orthogonal in this frame.
Denote the pure upper intersection of $W$ by
$U$, its lower projection by $V_0$, with
$u=\dim U$, $v=\dim V_0=N-u$. Put
\[
  r=S(R),\quad P_\psi=\gamma(\psi)/12,\qquad
  A_1=r-P_\psi,\quad A_2=r+3P_\psi
\]
where $\psi$ is the transverse triple of
$\iota_pF$. Since $M_p=0$, \stepref{TC1} through
\eqn{TC2}, valid without its higher count bound,
gives
\[
 \begin{gathered}
 A_1 U=0,\qquad A_2 V_0=0,\qquad
          \operatorname{rank}A_1+\operatorname{rank}A_2
                     \le32-N\le15,\\
      \|A_2\|_{\rm Frob}^2=2\|r\|_{\rm Frob}^2
                         =4\|R\|_{\rm Frob}^2 .               \tag{61}\label{eq:CC7}
 \end{gathered}
\]
If $R\ne0$ then $\operatorname{rank}A_1\ge8$.
Indeed the first inequality of \eqn{TC4} requires
nine tenths of the rotation norm and the
largest six squared frequencies carry at most
$(4+2\sqrt2)/8$. Equivalently the
Gram matrix of three distinct sign rows modulo
opposites in four coordinates has diagonal
four and at most two nonzero off-diagonal
pairs of magnitude two. Thus $u\le8$,
$v\ge9$.

In the splitting case the residual summand
$B$ of \rstep{CC24}{CC25} consists of pure upper spinors
and $[B,W]$ lies on $p$. For a unit $a\in B$
the nine vectors $\gamma_i a$ are orthogonal
to $V_0$ by the transverse current. This
requires $v\le7$, a contradiction. Hence
$R=0$ and the second conclusion follows.
In the compact case of \stepref{CC7} without a splitting,
its central element was timelike, so it
remains to treat the nilradical construction.

\claim{CC9}{A null spinor submodule in the nilpotent case}

Use $\mathfrak m=[\mathfrak g,\mathfrak n]$.
All $M_X$ for $X\in\mathfrak m$ are nilpotent.
For clarity, restrict to the complexified
solvable radical, triangularise on $W_\C$
and take its finitely many diagonal weights
with multiplicities. Automorphisms induced
by exponentials from the full algebra
preserve this multiset by equivalence of
representations. The weights are intrinsic,
for instance by factorisation of the
characteristic polynomial with the radical
argument variable. Each is then constant
under the connected action and kills
$[\mathfrak g,\mathfrak n]$. Thus the
matrices in question are strictly triangular.
There is at least one noncentral $X\in\mathfrak m$.
Otherwise every element in the nilradical
has square-zero adjoint, contrary to \stepref{CC5}.

The positive norm in \eqn{CC5} is a polynomial
of degree at most two for such $X$, so
$M_X^2=0$ by its leading coefficient. For
each $s$ the square $[M_Xs,M_Xs]$ equals
$[X,[X,[s,s]]]/2$, a central current acting
trivially by the trace argument of \stepref{CC5}.
All nonzero ones are on the very same null
ray $p$. Otherwise their sum gives the excluded
timelike current. Consequently the nonzero
space
\[
              L=\mathfrak m W\ \subset U
\]
is a $\mathfrak g$-submodule consisting of
upper spinors. Here $\mathfrak m W$ means
the linear span of all images. Upper
membership passes to sums; invariance follows
because $\mathfrak m$ is an ideal.

Suppose $R\ne0$ and take a unit $a\in L$.
For a transverse $x$ lift it by any current
combination $K$ and put $A=\nabla K$ at $o$.
Then $Ap=Rx$ because $[K,p]=0$. The lower
left block of $\rho(A)$ is
$-\gamma(Rx)/\sqrt2$, by commuting with
$\Gamma(p)$. The same block of $\beta_x$
is $-(\gamma_x P_\psi+3P_\psi\gamma_x)/\sqrt2$
by direct substitution in \stepref{TC1}. Because
$M_K a\in L$, and $P_\psi a=r a$, this gives,
for the isometric matrix $E=E(a)$ with
columns $E_i=\gamma_i a$,
\[
 \begin{split}
   (\gamma_x P_\psi+3P_\psi\gamma_x)a
                         &=\gamma(Rx)a,\\
                  A_2 E &=2 E R,\qquad A_2=2 E R E^t .
 \end{split}                                                   \tag{62}\label{eq:CC8}
\]
The factor two follows by using
$[r,\gamma_x]=\gamma(Rx)$ to replace
$\gamma_x P_\psi a$. The last equality uses
\emph{all} the norm in \eqn{CC7} on the nine
orthonormal columns.

This forces $r a=0$. In fact
$\langle A_2,r\rangle=\|r\|^2=2\|R\|^2$
in full Frobenius norms by trace orthogonality
of grades. Yet
\[
 \begin{split}
 E^t r E &=R+(\langle\gamma_i a,\gamma_j r a\rangle)_{ij},\\
 \sum_{ij}R_{ij}\langle\gamma_i a,\gamma_j r a\rangle
                &=4\langle a,r^2 a\rangle=-4|r a|^2 .
 \end{split}
\]
Here $r=\sum R_{ij}\gamma_i\gamma_j/4$.
Use \eqn{CC8} to compare. It follows that $R$
kills the Hopf vector $n_a$, since $r$ fixes
$a$ infinitesimally. The occupied nine-dimensional space
$E(\R^9)=\R a\oplus S_-(n_a)$ is invariant
under $r$, which acts there as $R$. Thus
$A_2=2r$ there and zero on its perpendicular.
In particular
\[
       \ker A_1=\ker r,\qquad
          \operatorname{rank}r+\operatorname{rank}R\le15.      \tag{63}\label{eq:CC9}
\]
One nonzero vector rate gives spin rank
sixteen. Three nonzero rates give at most
four zero signs and four give at most six,
so both violate \eqn{CC9}. With two nonzero
rates they must coincide in absolute value,
giving spin rank eight and vector rank four.

Write $D$ for the active vector four-space,
$D^\perp$ its five-dimensional complement
in the screen. The spin sixteen splits by
the four-volume of $D$ into $S_0=\ker r$
and $S_1=\operatorname{im}r$, both of dimension
eight. Active vector gammas interchange the
two, passive ones preserve them. For every
unit $a\in L$ we have
\[
        \operatorname{im} A_2=\gamma(D)a\subset S_1,\qquad
                       A_2=(1-\gamma(n_a))r .
\]
The second identity follows from the
negative eight description and $ra=0$.
Hence all $n_a$ are the same, since a
nonzero vector gamma is invertible.
The positive eigenspace for that axis
inside $S_0$ has dimension four by
anticommutation with a perpendicular
passive gamma. Thus $\dim L\le4$.

\claim{CC10}{The dimension bound for a nonparallel central null field}

Take $X\in\mathfrak m$ with $M_X\ne0$.
The positive spin identity at $o$ for an
invariant time gives, writing $y=T_t X_o$,
\[
              M_X+M_X^t=-2\Pi_W U_y|_W ,
                          \qquad U_y=J\Gamma(y).              \tag{64}\label{eq:CC10}
\]
As in \stepref{TC3} this uses only the invariance
of $t$ under currents. The value of $X$
may have a time component. The vector
$y$ is transverse since $T_t p=T_t t=0$.
Thus $U_y$ interchanges the columns with
blocks $\pm\gamma_y$ in the frame of \stepref{TC1}.
Since $M_X$ maps into $L\subset U$, its
restriction to $U$ is skew by \eqn{CC10},
hence zero by nilpotence. Applying \eqn{CC10}
against any member of $U\ominus L$ gives
\[
                      \gamma_y(U\ominus L)\subset V_0^\perp .
                                                                  \tag{65}\label{eq:CC11}
\]
The passive component $y_0$ of $y$ is
nonzero. Otherwise for \emph{every} unit
$a\in L$ the vector $\gamma_y a$ is in
$\operatorname{im} A_2$, perpendicular to
$V_0$. Applying \eqn{CC10} against $a$ and using
$M_Xa=0$ then gives $M_X^t a=0$, contrary to
$0\ne M_X$ with image in $L$.

As $U\subset S_0$, the projection of
\eqn{CC11} onto $S_0$ is injective on its left
side, by invertibility of $\gamma(y_0)$.
On its right side at least four dimensions
are lost in projection since $V_0^\perp$
contains $\operatorname{im} A_2\subset S_1$.
This gives
\[
          u-\dim L\le16-v-4,\qquad
                       N\le12+\dim L\le16 .
\]
This contradiction proves \stepref{CC8}. It is essential
here to have a submodule of pure spinors or
the stronger splitting assertion. The
existence of a central null vector in a
solution with a central timelike vector
does not provide the nilpotent image used
in the proof.

\par\needspace{10\baselineskip}
\section{The reductive case at eighteen spinors}\label{sec:eighteen}
In the first even dimension above sixteen a noncompact simple ideal could still act on the entire spinor space. We reduce the possible actions to a short list and use the dimensions of their current images.

\claim{CC11}{Two remaining simple representations}

Take $N=18$, with bounded current isotropy,
and suppose $\mathfrak g$ is reductive with
a noncompact simple ideal $\mathfrak s$.
We claim \eqn{CC6a} holds here as well. By
\stepref{CC6} and \stepref{CC8} one need only treat $W=W_s$
and no nontrivial mutually current-orthogonal
splitting. Write
$\mathfrak g=\mathfrak s\oplus\mathfrak c$.
The action of $\mathfrak h$ on values is
faithful by the first jet property of Killing
fields. It is contained in a spatial
$\mathfrak{so}(10)$. Moreover $\mathfrak h$
is compactly embedded in $\mathfrak g$,
since its action on $W$ preserves the unit
time metric, hence the induced action on
the quotient $\mathfrak g$ of
$\operatorname{Sym}^2 W$ is of compact type.
Choose the maximal compact algebra
$\mathfrak k$ of $\mathfrak s$ in \stepref{CC6} so
it contains the projection of $\mathfrak h$,
using conjugacy and containment of compact
subgroups in the adjoint group. We have
\[
              \dim\mathfrak s\le56,\qquad
              \dim\mathfrak p\le11,\qquad
              \dim\mathfrak h=\dim\mathfrak g-11 .
                                                                  \tag{66}\label{eq:CC12}
\]

Use the compact Cartan of \stepref{CC6}. Every weight
$\mu$ of $W_\C$ satisfies
$|\mu(H_\alpha)|\le1$ for every root
$\alpha$. Indeed for noncompact roots the
same real hyperbolic test in \stepref{CC6} excludes
absolute weights two or larger, and every
root is Weyl conjugate to a noncompact one.
Thus all irreducible constituents are
nontrivial minuscule representations.
Only one pair of dual types can occur,
allowing one self-dual type. To see this,
partition weights by their cosets modulo
the root lattice, grouping opposite cosets.
Complex conjugation negates compact Cartan
weights. Different such groups have bracket
zero, since all target weights are in the
root lattice. The grouped subspaces give a
real splitting, which is excluded. The
nonzero minuscule dominant weights are
distinct modulo the root lattice, with
negation interchanging duals.
Consequently their complex dimension divides
eighteen and for distinct duals twice that
dimension divides eighteen.

Here is the small list using ordinary root
theory. By \eqn{CC12} the possible complex types
are $A_1$ through $A_6$, $B_2$ through $B_5$,
$C_2$ through $C_5$, $D_4,D_5,G_2,F_4$.
The minuscule nodes are the unit coefficients
of the highest coroot, equivalently the
fundamental weights pairing at most one
with every positive coroot. For $A_{m-1}$
one obtains the exterior dimensions
$\binom m j$. In $B,C,D$ the dimensions are
respectively $2^l$, $2l$, and
$2l,2^{l-1},2^{l-1}$ at rank $l$, from the
signed coordinate and half-sign orbits.
There are no such nodes in $G_2,F_4$.
Besides the standard $A_1,A_2$ representations
and their duals this leaves just the
$A_3$ middle exterior square and $C_3$
standard, both of dimension six.

For $A_3$ the representation is the orthogonal
six of $\mathfrak{so}(6,\C)$ via the wedge
pairing. The projection of the symmetric
odd bracket onto this factor therefore uses
an alternating form on the three-dimensional
multiplicity space. In fact the only
equivariant bilinear map from two sixes to
the adjoint is the wedge up to scale.
The radical of this multiplicity form gives
a nonzero submodule annihilating all $W_\C$
in the projected bracket. The entire kernel
of that pairing is conjugation invariant,
so contains a nonzero real submodule.
Such a submodule is impossible by the real
nonzero hyperbolic eigenvector argument
of \stepref{CC6} applied to it.

For $C_3$, normalise the central $Z\in\mathfrak k$
to have eigenvalues $\pm i$ on $\mathfrak p$.
Indeed $-(\ad Z)^2$ is positive scalar there
by irreducibility and the invariant positive
inner product. The three torus coordinates
of $Z$ are thus zero or of absolute value
$1/2$ by the roots $\pm2e_i$.
The roots $e_i\pm e_j$ forbid mixing these
two possibilities, so all are nonzero.
After sign changes the compact roots are
just the differences, giving
$\dim\mathfrak k=9$ and $\dim\mathfrak p=12$,
contrary to \eqn{CC12}. The same normalisation
in $A_2$ gives two equal torus coordinates
and one different, since all differences
are zero or of absolute value one.
Thus $\mathfrak s$ is the real
$\mathfrak{su}(1,2)$ with compact
$\mathfrak s(\mathfrak u(1)+\mathfrak u(2))$.
Indeed in the compact real form the Cartan
involution is conjugation by the diagonal
signs on the two blocks, and multiplying its
negative space by $i$ recovers this real form.
In $A_1$ we have $\mathfrak{sl}_2(\R)$.

\claim{CC12}{A nine-dimensional multiplicity and the sphere}

In the split $A_1$ case,
$W=\R^2\otimes D$ for $D$ real of dimension
nine. Equivariance and spanning give
\[
 [x\otimes u,y\otimes v]=
  (u,v)T_{xy}+\omega(x,y)A_{uv},
 \quad T_{xy}z=\omega(x,z)y+\omega(y,z)x ,
                                                                  \tag{67}\label{eq:CC13}
\]
where $\omega$ is the area form, $A$ is
alternating with values spanning $\mathfrak c$,
and the symmetric form on $D$ is definite
by nonvanishing of every nonzero real
square. Choose the sign of $\omega$ so it
is positive. The algebra $\mathfrak c$ acts
through skew matrices on $D$ by equivariance.
The Jacobi identity on two copies of
$x\otimes u$ and one $y\otimes v$ gives
\[
                M_{A_{uv}}u=(u,v)u-|u|^2 v
\]
in multiplicity notation. Thus the image
algebra acts transitively on $S^8$.
Its connected group is closed in $SO(9)$,
since the closure preserves the Lie algebra,
and a trace-orthogonal additional summand
would commute with the irreducible action.
A commuting skew matrix in odd dimension
has a kernel, hence vanishes. By the
classification of effective compact connected
transitive sphere actions (Montgomery--Samelson
and Borel), this image is all $\mathfrak{so}(9)$.
Since $A$ has source of dimension 36,
$\mathfrak c=\mathfrak{so}(9)$.

Now $\mathfrak h\subset\mathfrak{so}(2)
+\mathfrak{so}(9)$ has dimension $28$.
Its intersection with $\mathfrak{so}(9)$
has dimension at least $27$. It contains
a standard $\mathfrak{so}(8)$ fixing a line.
Here are details. The intersection cannot
act transitively on $S^8$ by the same
classification applied to its closure.
Indeed the algebra is an ideal in the
algebra of the closure, so cannot be proper
if the latter is simple and full.
At a nontrivial orbit of maximal dimension
$d\le7$, the stabiliser preserves the tangent
and normal spaces of the orbit inside the
eight-space. Hence
\[
           27\le d+\tbinom d2+\tbinom{8-d}2 .
\]
Only $d=7$ is possible and the stabiliser
is all $\mathfrak{so}(7)$, since codimension
one in a compact simple algebra is impossible
by the invariant orthogonal complement.
The two residual coordinates decompose the
remaining ambient skew matrices into two
copies of the standard seven and one scalar.
Thus the subalgebra contains exactly one
copy of the seven. It consists of rotations
between the seven-space and a single line in
its two-dimensional complement. These with
$\mathfrak{so}(7)$ give $\mathfrak{so}(8)$,
as required.

On the tangent module $\mathfrak g/\mathfrak h$
this $\mathfrak{so}(8)$ acts by the standard
eight and three trivial coordinates. Its
spin action on $S$ has no fixed vectors, since
an elementary two-plane spin matrix in that
eight is invertible. Yet $W$ has two real
fixed vectors by the line in $D$. This
contradiction excludes $A_1$.

\claim{CC13}{Roundness of the positive section}

Use now $\mathfrak s=\mathfrak{su}(1,2)$.
Its two conjugate minuscule modules have
multiplicity three each. Write $W$ as the
underlying real space of $\C^3\otimes\C^3$,
with $\mathfrak s$ on the first factor,
preserving $\eta=\operatorname{diag}(-1,1,1)$.
For every real functional on $\mathfrak g$
the quadratic form induced on $W$ by the odd
square is Hermitian, of shape
\[
                  H\otimes I+\eta\otimes K,                   \tag{68}\label{eq:CC14}
\]
where $H$ runs through the Hermitian forms
dual to $\mathfrak s$, up to multiples of
$\eta$, and $K$ depends on the functional on
$\mathfrak c$. Indeed same-type brackets vanish
by the root cosets. Opposite types pair by
the trace and the traceless projection since
$3\otimes3^*=1+8$ in dimension notation.
Reality yields Hermitian forms. The
multiplicity form in the traceless term is
definite. Choose a nonzero real hyperbolic
eigenvalue of the standard first factor and
use its eigendirection, null for $\eta$, with
all possible multiplicity vectors. Every
nonzero square there is in $\mathfrak s$ and
has strictly positive evaluation under the
time functional. Thus one basis change and
choice of overall normalisation give the
identity in \eqn{CC14}.

Use the eleven-dimensional annihilator
$P=\mathfrak h^\circ\subset\mathfrak g^*$.
Its positive semidefinite section on $W$ is
exactly a future Lorentz cone by \stepref{CC2}, and
its positive definite part is the interior.
This uses both the causal square property
and attainment of every null ray.
In particular the quadratic form of the
cone has signature $(1,10)$ with time
positive. Since $\mathfrak h$ projects to the
compact block algebra, $P$ is a direct sum
of a real seven-space of parameters $\theta$
and the full off-diagonal four-space
$\xi\in\C^2$:
\[
          H=\begin{pmatrix}h&\xi^*\\ \xi&D\end{pmatrix},
      \qquad h=h(\theta),\quad D=D(\theta),\quad K=K(\theta).
\]
A linear choice of traceless representative
is understood. For a fixed $\theta$ with
strictly positive form at $\xi=0$, the
allowed $\xi$ form the intersection
\[
            \xi^* (D+b_j I)^{-1}\xi\le h-b_j,\qquad
                       b_j\in\operatorname{spec}K .            \tag{69}\label{eq:CC15}
\]
This follows by diagonalising $K$ and taking
Schur complements. Such $\theta$ form a
nonempty open set, since averaging the two
opposite off-diagonal entries retains
strict positivity. The sections are centrally
symmetric, so there is no cross term between
$\xi$ and $\theta$ in the Lorentz quadratic.
Indeed each bounded section has a unique
centre, and the resulting linear equation
holds on an open set of $\theta$.

All the ellipsoids given by the \emph{intersection}
in \eqn{CC15} must therefore have the same shape
up to scale. For each $\theta$ one of the
displayed inequalities alone cuts out that
ellipsoid. Otherwise its boundary would be
covered by finitely many proper quadratic
sections, each of empty interior there.
Equality on an open subset gives equality of
quadratic forms by radial homogeneity.
It follows that $D(\theta)+b_j I$ for some
$j$ belongs to a fixed real line of Hermitian
matrices, for every such $\theta$. Thus
the traceless part of $D$ has linear rank
at most one. Restricting the full annihilator
$P$ to the compact $\mathfrak{su}(2)$ block
gives exactly this traceless part up to a
linear isomorphism by the trace pairing.
Hence $\dim(\mathfrak h\cap\mathfrak{su}(2))\ge2$.
It must equal three, by absence of a
codimension-one subalgebra. Therefore
$D=a I$ throughout.

\claim{CC14}{An operator norm obstruction in complex dimension three}

Set
\[
     v=(h+a)/2,\qquad Y=(h-a)I/2-K.
\]
Now the squared radius in the ordinary
$\xi$ norm is
\[
                v^2-\|Y\|_{\op}^2 .
\]
It equals a fixed quadratic form $q(\theta)$
of signature $(1,6)$ on the open set, by
the Lorentz section. The scale of $q$ is
chosen so the cone form is $q(\theta)-|\xi|^2$.
Let $R=v^2-q$. The restriction to $\ker v$
is positive definite, since $v$ is strictly
positive throughout the future interior
and cannot vanish at a nonzero future
boundary point of the seven-space section.
Indeed at such a point positivity at $\xi=0$
with $v=0$ would force $h-b_j=a+b_j=0$
for every $j$, making the whole form zero.
But the evaluated brackets span. Thus $v$
is nonzero with negative definite Lorentz
kernel, and $\operatorname{rank}R\ge6$.

The characteristic polynomial of $Y$ is
divisible by $z^2-R$ in real polynomials of
$(z,\theta)$. In fact on the open set it
has a root with square $R$. A remainder
$A(\theta)z+B(\theta)$ would have
$B^2=A^2R$ identically, impossible unless
both coefficients vanish by unique
factorisation and the rank of $R$.
Consequently $R$ is nonnegative everywhere
by reality of the eigenvalues of $Y$.
The two roots $\pm\sqrt R$ are present
wherever $R>0$, and at least one is simple
since the matrix is three by three.

Take such a parameter and a unit eigenvector
$e$ for a simple one of the two roots.
The real linear map $\sigma\mapsto Y(\sigma)e$
has rank at most five, since its component
on $e$ is real. Since $\operatorname{rank}R
\ge6$ there is a $\sigma$ in this kernel
with $R(\sigma)>0$. Along a small displacement
in direction $\sigma$ the simple eigenvalue
is constant with the same eigenvector. It
must continue to be the corresponding signed
square root by separation of this simple root.
This contradicts the positive quadratic
coefficient. Thus $A_2$ in the Lie type
notation is impossible as well.

It follows that with bounded current isotropy
at $N=18$ the conclusion \eqn{CC6a} can fail only
for a reductive current algebra of compact
type with the rotating central time of \stepref{CC7}.
This is a local statement about the even
algebra of actual currents, and does not use
a global Riemannian classification.

\par\needspace{10\baselineskip}
\section{From a central element to a central time}\label{sec:rotating}
There are two remaining obstructions at low counts. A central element may rotate the spinors, and a noncompact simple factor may act without fixed spinors. We treat the rotation first.

\claim{HA16}{One complex constituent for either real type}

Assume the local hypotheses of \stepref{HA1} and
bounded current isotropy. In this section
take $17\le N\le22$.
The assertion to be proved is that, unless
the conclusion of \stepref{CC8} already holds, a
reductive current algebra cannot have
\emph{any} element of its centre acting
nontrivially on $W$. This includes cases
where a central vector has unknown causal
type. 

Use \rstep{CC24}{CC25} and \rstep{CC5}{CC10}. They dispose of
a nontrivial orthogonal splitting as fields,
a nonreductive algebra or odd $N$. We can
therefore assume no such splitting occurs.
Every central action $M_Z$ is skew by bracket
equivariance with respect to the positive spin
metric of a unit time. Distinct eigenspaces
of $-M_Z^2$ have zero mixed bracket as fields
by moving $M_Z$ across the bracket twice.
For a nonzero action we obtain one positive
frequency $\delta$, with complex eigenspaces
$V,\bar V$ for $i\delta,-i\delta$. The bracket
on each separately vanishes by centrality.
We have
\[
      W_\C=V\oplus\bar V,\qquad
                      m=\dim_\C V\in\{9,10,11\}.
\]
Use the compact Cartan of \stepref{CC6} for the one
possible noncompact simple ideal, and ordinary
compact Cartans for the compact ideals.
The centre acts by commuting skew matrices.
Thus the representation is completely reducible
over $\C$, and on the real Cartan including
the centre all weights are purely imaginary.
Consequently $\bar V$ and $V^*$ have identical
weight multisets and are equivalent by
highest-weight theory. This uses no invariant
positive metric for the full noncompact action.

The equivariant map $T(v,\phi)=[v,\phi]$
from $V\otimes V^*$ onto $\mathfrak g_\C$
satisfies
\[
  T(v,\phi)w=-T(w,\phi)v,\qquad
  T(v,\phi)\psi=-T(v,\psi)\phi .                              \tag{70}\label{eq:HR1}
\]
Actions here are by the actual currents.
For an irreducible decomposition
$V=\bigoplus V_i$ the first identity makes
$T(V_i,V^*)$ act trivially on every other
$V_l$, since both sides are in disjoint
summands for $l\ne i$. Each $\bar V_j$
is equivalent to $V_j^*$, so the second
identity gives the corresponding assertion
on $V_l$ for $T(V,\bar V_j)$ and $l\ne j$.
For repeated equivalent constituents one
can and does choose the identification
$\bar V\cong V^*$ summand by summand.
Thus $T(V_i,\bar V_j)$ is central for
$i\ne j$, by vanishing action and generation.
The span of $T(V_i,\bar V_i)$ has an element
acting by $i\delta$ on $V_i$ and by zero
on the other summands, by projecting a
lift of $Z$ under $T$ to this block.
Commuting with such an element shows
$T(V_i,\bar V_j)=0$ even in the centre.
A reducible $V$ now gives the excluded
real splitting.

It follows that the centre has dimension
one by Schur's lemma and surjectivity of $T$.
No simple factor can act trivially since it
would centralise the generating brackets.
Write the action on $V$ as
\[
                 T(v,\phi)=A(v,\phi)+c\,\phi(v)\id ,
                                                                  \tag{71}\label{eq:HR2}
\]
where $A$ takes values in the semisimple
image and $c\ne0$.

\claim{HA17}{The sole possible rotating tensor product}

Each simple factor has a nontrivial irreducible
representation in the outer tensor product
$V$. As $9\le m\le11$ there are at most two
factors, and at least one. First suppose
there are two, $V=X\otimes Y$. For
$\phi=f\otimes g$, equivariance gives
\[
 A(x\otimes y,\phi)=g(y)A_X(x,f)\otimes1
                         +f(x)1\otimes A_Y(y,g)
\]
by Schur's lemma on the other factor.
Fix $f(x)=1$ and $x'\in\ker f$ nonzero.
Apply \eqn{HR1} with $w=x'\otimes z$, then
a functional on $X$ taking value one on
$x'$. This gives, for constants $a,b$,
\[
                    A_Y(y,g)z=a\,g(y)z+b\,g(z)y.
\]
Indeed the contributions other than $A_Y$
come from $A_X(x,f)x'$ and $cx'$ on
one side and $A_X(x',f)x$ on the other.
Tracelessness and surjectivity force $b\ne0$
and the full $\mathfrak{sl}(Y)$ image.
Similarly the other factor gives
$\mathfrak{sl}(X)$. Write the coefficients
of the two traceless rank-one maps as
$\alpha,\beta$. With $f(x)=g(y)=1$,
annihilation of $x\otimes y$ and of
$\ker f\otimes\ker g$ by $T(x\otimes y,\phi)$
gives
\[
     \alpha+\beta=0,\qquad
       c=\alpha/\dim X+\beta/\dim Y .
\]
Equal dimensions are impossible. This
leaves only the product of dimensions
two and five.

For a single simple factor the dimension
is between ten and fifty-five since
$11\le\dim\mathfrak g\le56$ by transitivity
and bounded isotropy. A symmetric invariant
nondegenerate bilinear form is impossible
by pairing $T(v,\phi)v=0$ with a nonisotropic
$v$ with $\phi(v)=1$. If the form is
alternating, denote it by $\omega$.
For fixed $\phi$, $R(v,w,z)=\omega(A(v,\phi)w,z)$
is symmetric in the last two variables.
Equation \eqn{HR1} gives
\[
 R(v,w,z)+R(w,v,z)
      =-c\big(\phi(v)\omega(w,z)+\phi(w)\omega(v,z)\big).
\]
Solving the three cyclic equations gives
\[
 R(v,w,z)=-c\big(\phi(w)\omega(v,z)+\phi(z)\omega(v,w)\big).
\]
Varying $v,\phi$ spans all symmetric forms,
so the image is $\mathfrak{sp}(V)$.
Here $m=10$, hence $\dim\mathfrak g=56$.
The isotropy would be all spatial
$\mathfrak{so}(10)$, leaving no nonzero
invariant four-form. Zero flux gives flatness
and $N=32$, impossible.

It remains to exclude a non-self-dual simple
representation. In the stated dimension range
of the algebra only $A_3,\ldots,A_6$ and
$D_5$ can have one by the ordinary root list.
For $B,C,D_4,G_2,F_4$ the Weyl group
contains $-1$, by signed permutations or the
hexagon for $G_2$ and the coordinate reflections
for $F_4$. In $D_5$ a non-self-dual highest
weight has no zero coordinate, giving at least
sixteen distinct even sign changes. In type
$A_{l-1}$, $4\le l\le7$, at most eleven
permutations allow multiplicities $(l-1,1)$,
or $(2,2)$ for $l=4$, or $(3,2)$ for $l=5$.
The four-coordinate balanced case is self-dual.
The first type gives symmetric powers of the
standard or dual by highest weights, leaving
only $\Sym^2\C^4$ or its dual. The last type
gives $\Lambda^2\C^5$ or its dual, as a higher
multiple of this highest weight has the ten
extremal weights and at least another five
from lowering once at the jump. These
computations use the ordinary highest-weight
dimension and root-string rules.

In the symmetric square take $v=e_1^2$,
and in the exterior square $v=e_1\wedge e_2$.
Use the corresponding dual functional $\phi$.
The element $T(v,\phi)$ is diagonal by
weight zero. Also $T(w,\phi)=0$ when $w$
has disjoint indices of the same monomial
type, since the difference is neither a root
nor zero. Thus $T(v,\phi)$ annihilates both
$v$ and every such $w$ by \eqn{HR1}.
In the first case take all squares on the
other three indices. In the second take
all pairs on the last three. If the diagonal
of the traceless factor is $(d_j)$ these tests
give $2d_j=-c$ for all four in the first case,
or $d_1+d_2=-c$ and $2d_3=2d_4=2d_5=-c$
in the second. Both contradict zero trace.
Using dual coordinates covers the dual cases.

\claim{HA18}{Two independent isotropy rotations in the product case}

We have $N=20$, $\dim\mathfrak g=28$,
$\dim\mathfrak h=17$, and the complex
semisimple algebra is
$\mathfrak{sl}_2+\mathfrak{sl}_5$ on
the standard tensor product after choices
of axes. The isotropy acts compactly on
spinors and on $\mathfrak g$, by the fixed
time and bracket quotient. Its projection
to the five-dimensional factor is conjugate
into $\mathfrak{su}(5)$ by averaging. Indeed
the compact adjoint closure lifts through
the finite central covering from $SL(5,\C)$
to its adjoint group. The projection has
dimension at least fourteen, since the joint
projection to the two simple factors is
injective. A central current with value zero
is zero by transitivity.

This projected algebra acts reducibly on the
five-space. Otherwise its centre is zero by
tracelessness and irreducibility, and it is
simple because five is prime. At dimensions
fourteen to twenty-four the complex types
other than the full $\mathfrak{sl}_5$ are
$G_2,A_3,B_3,C_3$. The first has every nonzero
weight orbit of size at least six, as do
the latter two by signed permutations.
In $A_3$ an orbit of size at most five
requires a symmetric power of the standard
or dual, of dimension four or at least ten.
This proves reducibility. Thus a $4+1$ split
is necessary, since all further splittings
and the $3+2$ split have compact traceless
dimension at most twelve. The intersection
of the projection with $\mathfrak{su}(4)$
has dimension at least thirteen, so is all
of it. Indeed a subalgebra of codimension
at most two in this compact simple algebra
acts on its orthogonal complement by skew
matrices. The kernel of this action is an
ideal in the full algebra, so cannot be
nonzero and proper.

The $\mathfrak{su}(4)$ lifts as a simple ideal
in $\mathfrak h$ by compactness, with zero
image in the other simple factor and in the
centre. Its two-dimensional compact complement
in $\mathfrak h$ is abelian. The projections
of this complement are into the centraliser
line on the five-space and a Cartan line of
the compact two-dimensional space action. Their joint
projection is injective, hence onto.
In particular the angular parameters $a,b$
are \emph{independent} on the five and two
spaces, with weights
\[
          (a,a,a,a,-4a),\qquad (b,-b)
\]
after division by $i$. There may be a further
component in the centre of $\mathfrak g$,
irrelevant to its adjoint action.

Consequently on the real tangent
$\mathfrak g/\mathfrak h$ there is a moving
eight with unitary four-space action and
angle $5a$, a moving two with angle $2b$
and one fixed line. Indeed these are the
off-block adjoint entries and the one
remaining trivial dimension. The centre of
$\mathfrak g$ therefore gives the fixed time.
Normalise a generator to be a unit future
time $t$. The isotropy acts on the spatial
ten-dimensional space as $\mathfrak u(4)+\mathfrak{so}(2)$.

\claim{HA19}{The rotating time fails the Einstein equation}

Let $\omega_j$ be the plane area forms in
these unitary and two-dimensional space coordinates,
$\Omega=\sum_{j=1}^4\omega_j$. Invariance
forces
\[
 \iota_t F=0,\qquad
 F\in\mathrm{span}_\R\{\Omega^2,\Omega\wedge\omega_5\},
 \qquad T=\nabla t\ \text{has rates equal on the first four}.
\]
Indeed the full plane torus and active
permutations suffice. Constant norm and
the Killing equation make $T$ spatial.

Use the signs of \stepref{GD2}, choosing plane
orientations adapted to the complex
structures. In the spin representation
under $\mathfrak{su}(4)$ each of the
two fifth-bit choices gives the exterior
degrees zero through four on a complex
four-space. This follows from the creation
and contraction model, or the half-sign
weights. Write $k$ for the number of minus
signs on the active four. The degree-two
six has no constituent on $W_\C$ since
$V$ restricts to two fours and two singlets
and $\bar V$ to their duals. Dimension forces
$W_\C$ to be exactly the space with $k\ne2$.
Furthermore all $k=1$ belong to one of
$V,\bar V$ since the four and its dual are
inequivalent. This includes both fifth signs.

Put $p=4-2k$ and $z=s_5\in\{1,-1\}$.
The spin rotation and magnetic parts
$C_T=\rho(T)$, $B=-J\Gamma(F)/12$ have
eigenvalues $i$ times, respectively,
\[
 \alpha p+\beta z,\qquad
           (-1)^k z\left(u\frac{p^2-4}2+v z p\right) .
\]
Here the four real coefficients absorb
the fixed factors and orientation signs,
as follows by Clifford multiplication in
the five planes. The action $M_t=B-C_T$
on the whole $k=1$ part has a single
eigenvalue, so $\beta=0$. All eigenvalues
on $W_\C$ have the same nonzero modulus,
hence testing $k=0,1$ gives
\[
       |4(\alpha-v)+6u|
       =|4(\alpha-v)-6u|=2|\alpha+v|\ne0 .                     \tag{72}\label{eq:HA18}
\]
On the other hand \eqn{TC5} gives the full
spin norm relation
\[
                   4\alpha^2=3(6u^2+4v^2),                    \tag{73}\label{eq:HA19}
\]
by orthogonality of the sign characters
over all 32 signs. In \eqn{HA18} either
$\alpha=v$, impossible by \eqn{HA19} and
the nonzero modulus, or $u=0$. In the latter
case $\alpha=3v$ or $3\alpha=v$, both
incompatible with $\alpha^2=3v^2$.
This excludes the last rotating centre.

The argument uses actual isotropy dimensions
and the spacetime Einstein equation. The
frequency equalities alone allow nonzero
formal data. In particular $u=0,\alpha=3v$
works algebraically before \eqn{HA19}. No
hypothesis on the classification of complex
current-null subspaces in the spin module
is required for \rstep{HA16}{HA19}.

\sub{An alternative argument from positivity}

There is a second contradiction at exactly the same product
representation. This one supplies a test
independent of the numerical coefficient in
\eqn{HA19}. The isotropy and odd-module arguments
through \stepref{HA18} are shared.

Work over $\C$. Let $Z$ act on $V$ as the
identity, and put $H=\diag(1,1,1,1,-4)$ on
$Y$, $L=\diag(1,-1)$ on $X$. We can lift
$H,L$ separately to $\mathfrak h_\C$ by
adding multiples of $Z$. As in \stepref{HA18},
$H$ gives tangent weights $5$ on the standard
four and $-5$ on its dual. In the spin
representation the standard four then
has weight $-5$, from vacuum weight $-10$
and one creation of weight $5$. Thus $H-6Z$
is the lift because on $V=X\otimes Y$
the standard four has $H$-weight $1$.
Similarly the two weights of $L$ on the
spin copies of the standard four must be
$1,-1$ from vector weights $2,-2$. Its
central correction is zero. Here the tangent
action at a zero is the bracket with the
field, so both tangent and spin weights use
the same infinitesimal sign.

Put $\ell(K)=-g(t,K_o)$ and extend complex
linearly. It vanishes on $\mathfrak h_\C$
and is isotropy invariant. Thus $\ell$
annihilates $\mathfrak{sl}_2$ by the test
on $L$ and its root weights. On
$\mathfrak{sl}_5$ only the $H$-direction
survives, with $\ell(H)=6\ell(Z)$.
Since $\tr H^2=20$, the value on a traceless
matrix $S$ is $6\ell(Z)\tr(HS)/20$.
Take $v=x\otimes y$ with $y$ in the standard
four. Then \eqn{HR2} and the two coefficients
of \stepref{HA17} give, for any $\phi=f\otimes g$,
\[
     \ell(T(v,\phi))=
       \alpha f(x)g(y)\ell(Z)
                    (1/2-1/5-6/20)=0 .
\]
This holds also for $\phi$ corresponding to
the conjugate of $v$. But a nonzero $v$
has nonzero real $v+\bar v$ and its square
must have strictly positive $\ell$. This
second contradiction would still apply
if the norm relation were weakened.

\claim{HA20}{Residual simple factors}

Continue under the bounded hypothesis with
$17\le N\le22$. Here is the exact use of the
causal results. The conclusions of \stepref{CC8} follow
for a splitting from \rstep{CC24}{CC25}, for a
nonreductive algebra from \stepref{CC5}
and \rstep{CC9}{CC10}, and at odd counts by \rstep{CC6}{CC7} and
these same cases. In applying \stepref{CC8} for a splitting,
the entire polarised image on the residual
space is on the one ray by \stepref{CC25}. No claim on
its prior dimension is needed. The norm
bound used at \stepref{CC8} is the six-frequency
Gram estimate, valid independently of count.
For compact type with no splitting, \stepref{CC7} and
\rstep{HA16}{HA19} imply that the central timelike
current has zero action. For $N=18$ with
noncompact simple factor, \rstep{CC11}{CC14} give
the conclusion of \stepref{CC8}. It remains to treat
the reductive noncompact cases at $20,22$.

A single
noncompact simple ideal $\mathfrak s$ acts
without trivial summands on $W$ by \stepref{CC6}.
Write $\mathfrak g=\mathfrak s+\mathfrak c$
for the commuting decomposition. We can assume
the centre acts trivially by \rstep{HA16}{HA19}, since
a splitting has already been treated.
As at \stepref{CC11} the projection of $\mathfrak h$
to $\mathfrak s$ is contained in a maximal
compact $\mathfrak k$. Thus
$\dim\mathfrak p=\dim\mathfrak s-\dim\mathfrak k
\le11$ for the Cartan decomposition and
$\dim\mathfrak s\le56$. The noncompact
coroot test and root cosets in \stepref{CC11} hold
unchanged, giving nontrivial minuscule
constituents of a single type and its dual.
Apply divisibility by the dimension and for
distinct duals twice the dimension to the
list in \stepref{CC11}, now with the actual $N$.
At $22$ only the standard $A_1$ occurs.
At $20$ the possibilities are
\[
 \begin{array}{c|c}
   A_1,\ C_2,\ C_5,\ D_5 &\text{standard}\\
   A_4 & \text{standard or exterior square, with duals}\\
   A_5 & \text{middle exterior cube}.
 \end{array}
\]
The spin of $B_2$ is the standard of $C_2$.
Normalise the compact central element of
$\mathfrak k$ as at \stepref{CC11} so roots take the
values $0,\pm i$ on it. Count the nonzero
ones to obtain $\dim\mathfrak p$. For $C_5$,
all five coordinates have absolute value
$1/2$ after division by $i$, giving thirty.
In $D_5$ the roots $e_i\pm e_j$ force
one coordinate of absolute value one and
the rest zero, or all five of absolute value
$1/2$. These give sixteen or twenty. Thus
neither type occurs.

For the $A_4$ exterior square and $A_5$ cube
the multiplicities are one, so $\mathfrak c$
acts trivially by commutation, Schur's lemma
and zero central action. Take vectors $v,w$
of opposite highest and lowest weights with
the dual constituent used when distinct.
The $\mathfrak s_\C$ part of $[v,w]$ is
nonzero. Otherwise no opposite pair could
give a nonzero projection by the single Weyl
orbit up to exchange and the one-dimensional
weight spaces. This precludes spanning the
Cartan. That projection is diagonal with
constant entries within occupied and within
unoccupied exterior indices. Indeed Weyl
representatives of these permutations rescale
$v,w$ inversely by the dual or volume pairing.
Thus it acts nontrivially on $v$ by the trace
condition. Since $[v,v]=0$ by weight, this
contradicts odd Jacobi.

For the $A_4$ standard and dual, use
$X\otimes U$ and $X^*\otimes V$ with
$\dim X=5$, $\dim U=\dim V=2$. Same-side
brackets vanish by root cosets. Between
$x\otimes u,\phi\otimes f$ the projections to
the two algebras are
\[
        Q(u,f)(x\phi-\phi(x)\id/5),\qquad
                             \phi(x)C(u,f)
\]
by the trace and traceless decomposition.
Take $\phi(x)=1$ and $0\ne y\in\ker\phi$.
Jacobi with $y\otimes v$ gives
\[
        C(u,f)v= Q(u,f)v/5-Q(v,f)u
\]
in multiplicity notation. Some $Q(u,f)\ne0$
by spanning, which gives trace $-3Q(u,f)/5$.
The action of $\mathfrak c$ is traceless on
$U$ by reductivity and zero central action.
This is a contradiction.

\claim{HA21}{Symplectic multiplicity spaces}

In $A_1,C_2$ the simple real algebra is
$\mathfrak{sp}(X,\omega)$ with real standard
space $X$ of dimension two or four. In the
second case the compact torus coordinates
above can be taken to be $1/2,1/2$, so only
the difference roots are compact. In the
compact form on $\C^2+\C^2$ with antilinear
$j(x,y)=(-\bar y,\bar x)$, the involution is
conjugation by $L=\diag(i\id,-i\id)$ as
seen on these roots. Thus the real structure
on the standard space is $Lj$ with square
one and the required real symplectic form.
The two-dimensional case is the same with
one pair. Descent of the multiplicity space,
or taking real intertwining maps out of $X$,
now gives $W=X\otimes D$ over the reals.
We have \eqn{CC13},
\[
 [x\otimes u,y\otimes v]=(u,v)T_{xy}+\omega(x,y)A_{uv},
 \qquad T_{xy}z=\omega(x,z)y+\omega(y,z)x ,
                                                                  \tag{74}\label{eq:HA20}
\]
since $\Sym^2 X$ is the adjoint and the
invariant pairing is unique. The form
on $D$ is definite since every nonzero
real square is nonzero. Choose the sign
to make it positive. The alternating map
$A$ is onto $\mathfrak c$, which acts
by skew matrices on $D$.

When $\dim X=4$ we have $\dim D=5$. Use
$\omega(y,z)=1$ and $x\ne0$ orthogonal
to $y,z$ for $\omega$. Odd Jacobi for
$x\otimes u,y\otimes v,z\otimes w$ gives
$M_{A_{vw}}u=(u,w)v-(u,v)w$ on the
multiplicity space. Therefore
$\mathfrak c=\mathfrak{so}(5)$ by the source
dimension of $A$. In this case
$\dim\mathfrak h=9$ and
$\dim(\mathfrak h\cap\mathfrak c)\ge5$,
since $\dim\mathfrak k=4$.

When $\dim X=2$, $n=\dim D=10,11$
respectively. Odd Jacobi with repeated
input gives
\[
             M_{A_{uv}}u=(u,v)u-|u|^2v                       \tag{75}\label{eq:HA21}
\]
as in \stepref{CC12}. Hence the image group is
transitive on the unit sphere. Use the
Montgomery--Samelson and Borel classification
of effective connected compact transitive
actions, for instance the list in the
\href{https://arxiv.org/pdf/1906.08790\#page=19}{%
proof of Theorem 3.1, page 19} of \cite{MR}.
Its application is to the closure, whose
algebra contains the image as an ideal
by continuity of the adjoint action.
In dimension eleven of $D$ only the full
rotation group occurs. In ten there are also
the unitary and special unitary options.
In either of these the real representation
is the underlying standard complex five,
up to conjugation. Indeed for $\mathfrak{su}(5)$
the only nontrivial complex irreducibles of
dimension at most ten are the standard and
exterior square and duals by the same weight
count as \stepref{HA17}. The latter cannot fit along
with its conjugate.

In these unitary options the image contains
$\mathfrak{su}(5)$ by the ideal property
and transitivity. With complex structure $I$
and $F_{uv}w=(v,w)u-(u,w)v$, equivariance
gives
\[
             M_{A_{uv}}=a(F_{uv}+F_{Iu,Iv})+b(Iu,v)I .
\]
Indeed the exterior square over the reals
splits into the trace line, the adjoint
and the realification of the complex
exterior square, and the displayed maps
span both possible contributions.
In \eqn{HA21} take unit $u$ and first
$v\perp u,Iu$, then $v=Iu$. This gives
$a=b=1$. For $v=Iu$ the Frobenius product
of this action with $I$ is then $10-4=6$,
impossible since the derived algebra has
zero such component and central action
is zero.

Thus simplicity and the source dimension of
$A$ give $\mathfrak c=\mathfrak{so}(n)$.
For $n=11$ the resulting dimension of
$\mathfrak g$ is $58>56$. For $n=10$
we have $\dim\mathfrak h=37$ and
$\dim(\mathfrak h\cap\mathfrak c)\ge36$.

\claim{HA22}{Orbit dimension and a fixed spinor}

For the two remaining cases $n=5,10$ put
$\mathfrak i=\mathfrak h\cap\mathfrak{so}(n)$.
This is proper, of dimension at least
$5,36$ respectively. Its connected group
cannot have transitive closure by the same
classification. Full closure is excluded by
the ideal property and simplicity, and in
the ten case the proper transitive options
have dimension at most 25. At a nontrivial
orbit of dimension $a\le n-2$ in the unit
sphere the stabiliser preserves the tangent
and normal spaces inside the sphere, so
\[
           \dim\mathfrak i
              \le a+\tbinom a2+\tbinom{n-1-a}2 .
\]
Only $a=n-2$ remains. The stabiliser is
then all of $\mathfrak{so}(n-2)$, since
for $n=5$ there is no two-dimensional
subalgebra of $\mathfrak{so}(3)$. The
orthogonal complement to the stabiliser in
$\mathfrak{so}(n)$ consists of two copies
of the standard $n-2$ and one scalar.
The remaining $n-2$ dimensions of
$\mathfrak i$ give one standard copy on
a fixed linear combination of the two
residual axes by the real scalar commutant.
Thus $\mathfrak i$ is a standard
$\mathfrak{so}(n-1)$ fixing a line of $D$.

Its action on $\mathfrak g/\mathfrak h$
has a standard $n-1$ from
$\mathfrak c/\mathfrak i$ and otherwise
only trivial dimensions since $\mathfrak s$
commutes with it. A simple two-plane rotation
on this standard space lifts to an invertible
spin matrix. Yet the isotropy action on
$W=X\otimes D$ has fixed vectors from the
line. This contradicts the spin lift of the
actual Killing fields at a zero.
It proves for bounded isotropy
\[
 17\le N\le22\quad\Longrightarrow\quad
 \begin{cases}
  \text{a central unit timelike current with }M_t=0,\\
  \text{or a nonzero parallel null vector locally}.
 \end{cases}                                                   \tag{76}\label{eq:HA22}
\]
The formulation permits overlap. It is
important that the first case gives an
actual current. A generic Killing field in
the centraliser of the currents has no such
spin-action guarantee.

\par\needspace{10\baselineskip}
\section{Bounded isotropy above twenty-two spinors}\label{sec:rank}
The following argument starts again from an invariant time. At these dimensions the zero variation of the vector current forces the entire infinitesimal spinor action to vanish.

\claim{HA23}{Vanishing of the infinitesimal action above twenty-two}

The target here is the full spin module.
For $N\ge23$ let $D:W\to S$ be a
\emph{real-linear} map satisfying
\[
              \kappa(Ds,s)=0\qquad(s\in W).                   \tag{77}\label{eq:HA23}
\]
Then $D=0$. In particular apply this to
$(\beta_t-\rho(T_t))|_W$ for any invariant
unit time, by \eqn{HA3} and infinitesimal
equivariance. There is no prior assumption
that this operator preserves $W$.

One can choose opposite null axes so both
column projections of $W$ are onto. Indeed
failure of a projection means the symplectic
annihilator of $W$ has a pure spinor of
the corresponding ray. Its unit sphere,
if nonempty, has dimension at most eight.
The normalised spatial currents give a
smooth map from there to the closed ball
of dimension ten. Its image and its opposite
cannot cover the nine-sphere, for instance
by projecting a cap onto a nine-plane and
using measure zero. In such a frame write
a spinor as $(a,b)$. The two null pairings
of \eqn{HA23}, polarised first against a member
with one zero column, force
\[
  D(a,b)=(A a,B b),\qquad A^t=-A,\quad B^t=-B .
\]
Indeed when $a=0$ the upper output is
orthogonal to every upper input and hence
zero, and similarly below. Put
$U=\{a:(a,0)\in W\}$ of dimension
$N-16\ge7$. The transverse pairing gives
\[
 B\gamma_x a=\gamma_x A a\qquad(x\in E,\ a\in U).             \tag{78}\label{eq:HA24}
\]
On the nine-dimensional space $\gamma(E)a$ the norm
ratio of $B$ is $|Aa|/|a|$. Any two such
nine-dimensional spaces in the sixteen meet, so either
$AU=0$ or this ratio is a common $d>0$.
For any transverse spin bivector $L$,
skewness of $B$ between $\gamma_i a,\gamma_j b$
gives $(LAa,b)+(La,Ab)=0$ on $U$.
Hence $LAa\perp U$ whenever $La=0$.

Suppose $d>0$. For unit $a\in U$ split
$Aa=z_++z_-$ into the eights of the Hopf
axis $u=n_a$, so $z_+\perp a$. Spin
rotations perpendicular to $u$ act by
skew pairs $(H,\tau H)$ on these eights.
The correspondence is an isometry of
the two full skew spaces and transfers a
simple plane to an invertible matrix.
Indeed both half-spin maps from
$\mathfrak{so}(8)$ are isomorphisms
with the same trace norm, as in \stepref{HA4}.
In the common four-plane Cartan the
four frequency coordinates transform
by the half-sign matrices, with one row
chosen from each opposite pair of the
respective parity. Two opposite-parity
rows have dot product $\pm2$, so a
single nonzero frequency on one side
gives four of equal nonzero magnitude on
the other by inversion. Conjugacy gives
the assertion for every simple plane.

For $Ha=0$ and nonzero $z_+$ the spans
of $Hz_+$ fill the six perpendicular to
$a,z_+$. If $z_-\ne0$, even imposing
$Hz_+=0$ leaves $\tau H z_-$ spanning the
seven perpendicular to $z_-$. Otherwise
a simple plane through $z_-$ would transfer
to a matrix orthogonal to all rotations
killing $a,z_+$. These matrices have rank
at most four since they are sums of blades
through those two directions, impossible.
Both components nonzero would therefore
require thirteen dimensions in $U^\perp$.
The chirality is constant on the unit sphere
of $U$ by continuity and $d>0$.

If always positive, the positive projection
of $U$ lies in the plane of $a,Aa$. Then
$U$ meets the negative side in at least five
dimensions. Taking a unit member there
reverses the axis and gives the same bound
of two, a contradiction. If always negative,
the negative projection lies on the line of
$Aa$. The positive intersection has dimension
at least six and gives different such lines
by injectivity. Hence $U$ lies entirely in the
positive eight and $AU$ in the negative one.
Taking $x=u$ in \eqn{HA24} gives $Ba=-Aa$.
For perpendicular $x$ the vectors $\gamma_x a$
fill the whole negative eight at fixed unit
$a$. Thus $B$ maps that eight into the
positive by $Y$, with $Y^t a=Aa$ on $U$
by skewness. Equation \eqn{HA24} makes
$Y\gamma_x$ agree with its transpose on $U$
for each perpendicular $x$. The skew
difference has rank at most one, hence is zero.
Identify the eights by one such unit gamma.
Then $Y$ is symmetric and anticommutes with
the other seven resulting skew generators.
Their product is a nonzero scalar, being up
to sign the transverse eight-volume on the
positive eight. Anticommutation is impossible.

Thus $AU=0$ and $B$ kills every $\gamma(E)a$
for $a\in U$. Two distinct Hopf directions
suffice to span the full sixteen by the two
disjoint negative eights. For constant Hopf
direction the span contains $U$ and the
opposite eight, so $B$ again vanishes by
skewness. Interchanging the columns gives
$A=0$. This proves the assertion.

\claim{HA24}{A four-frequency bound with sharp equality}

Use a unit timelike Killing field $t$.
In the application it is invariant under
the currents and its Killing property follows
from \stepref{HA1}. For the count-free estimate assume
the Killing property explicitly, so that
$T_t$ is spatial skew and the curvature
identity for its norm in \eqn{TC5} applies.
Write $D=\beta_t-\rho(T_t)$ now
on the full real 32. This is skew in
the positive time metric. At any count,
\[
       \operatorname{rank}D\le8
     \quad\Longrightarrow\quad
       F=0\ \text{or $F$ is simple and purely magnetic}.      \tag{79}\label{eq:HA25}
\]
Here the Einstein norm is essential.
We include the optimisation
since the borderline rank is used also at
lower counts.

On the sixteen five-sign rows $s_i$ of one
parity let $G$ be the adjacency matrix for
distance four. Two distinct rows have at most
two common neighbours by flipping signs.
For probabilities $p,q$ on the rows,
\[
                  4p^tGq-|p|^2-|q|^2\le3                     \tag{80}\label{eq:HA26}
\]
with equality exactly at the two uniform
sides of a complete two by two. Such
rectangles exist by taking two rows at
distance two and their common neighbours.
To prove the maximum claim take a maximiser
of smallest total support. On the two
supports all alternating two by two differences
must vanish. Indeed vary the two corresponding
row masses oppositely and the column masses
likewise with either relative sign. At the
interior of the face the first variation
vanishes. A nonzero alternating difference
gives a quadratic coefficient
$4(|\Delta|-1)\ge0$ with one choice of
sign, so either violates maximality or permits
shrinking support. A binary matrix with zero
alternating differences is constant by rows
or by columns. Transferring mass from a zero
row to a one row gains four per unit before
squared norm costs, which are at most two
per unit infinitesimally. Likewise for columns.
Thus the submatrix is complete. For sizes
$r_1,r_2$ the maximum there is
$4-1/r_1-1/r_2$, attained only for uniform
probabilities. The common-neighbour bound
leaves only the indicated rectangle at
value at least three.

If some other maximiser exists choose one
of minimum support among the exceptions.
The same variation gives a segment with
both endpoints uniform rectangles by
minimality. The two changing masses in each
probability must transfer $1/2$ between two
vertices and leave one vertex fixed at $1/2$.
Thus the two rectangles share a row and a
column. Both crossed corners between the
differing rows and columns must be absent
by the common-neighbour bound. This makes
the alternating difference two, impossible.

For $\sum h_i=0$, $\sum |h_i|\le2$ put
$r=|h|^2$ and use $h=m(p-q)$ with disjoint
supports and $0<m\le1$ if nonzero. The Gram
matrix of the rows is $\one\one^t+4I-4G$
where $\one$ here is the column of ones.
Hence
\[
           \left|\sum h_i s_i\right|^2
       \le4r+8m^2p^tGq\le6r+6 .                              \tag{81}\label{eq:HA27}
\]
Equality needs $m=1$ and the two by two
rectangle with coefficients $\pm1/2$.

For nonzero $D$ normalise all its terms by
one scale so $\tr(D^tD)/2=1$.
Write $a,b,e$ for the squared half-trace
norms of rotation, magnetic and electric
parts. Orthogonality of spatial Clifford
grades and \eqn{TC5} give
\[
       a+b+e=1,\quad a=3b+3e/2,\qquad a=3(1+a+b)/8 .
\]
Use a plane basis diagonalising $T_t$.
Let $h_i$ be the real diagonal entries of
$iD$ on the sign lines with $J=i$, a
fixed parity. On the opposite lines the
entries are negated. Orthogonality to $J$
gives $\sum h_i=0$. There are at most four
positive skew frequencies, with squared
sum one, so $\sum |h_i|\le2$ by contracting
trace norm to the diagonal and using
Cauchy--Schwarz. Also $r\le a+b$ since
the electric part anticommutes with $J$.
The rotation is the orthogonal projection
up to sign onto spin bivectors. Since it
is diagonal and the sign columns are
orthogonal of squared length sixteen,
\[
 a=\left|\sum h_i s_i\right|^2/16
               \le3(1+r)/8\le3(1+a+b)/8 .
\]
Equality is necessary. Thus $r=1$, $e=0$,
and the entire matrix is diagonal.
Relabel and flip plane signs so the two
positive vertices are all plus and the
row with the last two signs negative.
The negative ones are their two common
neighbours. On both parities by reality,
\[
               h(s)=(s_1+s_2+s_3+s_1s_2s_3)/8 .
\]
The last monomial is precisely the magnetic
contribution of the volume of the last
two planes up to scale, by \stepref{GD2}. Clifford
injectivity on spatial four-forms proves
\eqn{HA25}. For $D=0$ it follows immediately
by orthogonality.

In particular at $N\ge23$ in the bounded
case \stepref{HA23} makes the skew rank at most
nine, hence eight. By \eqn{HA25} and \stepref{HA1} we
would have maximality. Applying \stepref{HA23} on
the full spin space gives $D=0$, hence
flatness. In fact the current algebra of
a flat patch consists only of parallel
translations, consistent with this branch.

\par\needspace{10\baselineskip}
\section{Extra invariant directions and the two spinor projections}\label{sec:pair}
Assume now that a central timelike current acts trivially on the solutions. If it is the sole invariant direction, one can proceed directly to Section~\ref{sec:moving}. Otherwise an invariant spatial direction provides two opposite null rays. The projection onto either spinor column may be proper.

\claim{CC16}{A pair of projections and a reflected Clifford equation}

Take a future unit timelike current $t$
central in the current algebra with $M_t=0$.
Only this paragraph's assumption and $N>16$
are needed. Let $y$ be any unit spatial
direction fixed by the current isotropy.
There is a unique local field with that value
invariant under the currents, and it is Killing
by \stepref{TC2}. Thus $t,y$ commute and are orthonormal
throughout. Write
\[
             p=(t+y)/\sqrt2,\quad p'=(t-y)/\sqrt2 .
\]
Their derivatives are pure rotations $R,R'$
on the common nine-screen. This follows as
in \stepref{CC8} from constant lengths and commutation.
We do \emph{not} assume that $y$ preserves
the flux or has trivial spin action.

Use the null frame of \stepref{TC1} with $q=-p'$ and
the spin column metric induced by $t$.
In the two cases take transverse gammas
$\gamma_i$ and $-\gamma_i$, interchanging
columns by $J=\Gamma(t)$ when needed.
In the first frame, $J$ has upper-right
identity and lower-left negative identity.
With the unprimed data of \stepref{TC1}, and primed data
in the other frame, put
\[
       A=r-P,\quad B=r+3P,\quad
       A'=r'-P',\quad B'=r'+3P' .
\]
In upper and lower order the full matrix
$-D_p$ is triangular with diagonal $A,B$
and $-D_{p'}$ is oppositely triangular
with diagonal $B',A'$. Here
$D_v=\beta_v-\rho(\nabla v)$, which agrees
on $W$ with the value of the spin Lie derivative
along $v$. From $D_t W=0$ we have for every
$(a,b)\in W$
\[
                    D_p(a,b)=(B'a,-B b).                     \tag{82}\label{eq:CC17}
\]
Denote the pure upper and lower intersections
by $U,U'$ and the upper and lower projections by
$X,V$. In particular $U\ne0$ and $U'\ne0$.
Let $\Pi$ be the projection onto $V$ in
the lower sixteen.

Take a unit $a\in U$ and put $E_i=\gamma_i a$.
Then
\[
 \begin{split}
 (B\gamma_i-\gamma_i A)a&=2(1-\Pi)E R e_i,\\
       (\gamma_i P+3P\gamma_i)a&=(1-2\Pi)E R e_i .
 \end{split}                                                   \tag{83}\label{eq:CC18}
\]
To see this, commutation of $p$ with each
current gives zero polarised change of the
current on differentiating the spinors along
$p$ by spin Lie derivative. The screen component
of the mixed current between $(a,0)$ and
$(c,b)$ is $-\langle \gamma_i a,b\rangle$.
Also $D_p(a,0)=(-Aa,0)$. Thus
$(B\gamma_i-\gamma_i A)a$ has zero projection
onto $V$. Next use the same lower block
as in \stepref{CC9} on a current lift of $e_i$. This
gives
\[
       (\gamma_i P+3P\gamma_i)a- E R e_i\in V
\]
by preservation of $W$ under the lift. The
two signs of the vector contribution here
and in $B\gamma_i-\gamma_i A$ differ, by
$[r,\gamma_i]=\gamma(R e_i)$. Combining the
two projections proves \eqn{CC18}.

The actual current $K_a=[(a,0),(a,0)]/\sqrt2$
has value $p$. Its derivative annihilates
$t,y$ by commutation and the fact that both
their derivatives annihilate $p$. On the screen
its derivative and its difference from $R$ are
\[
       R_a=(I-2E^t\Pi E) R,\qquad
                     Z_a=R_a-R=-2 E^t\Pi E R .               \tag{84}\label{eq:CC19}
\]
Indeed the lower block of $\beta_i(a,0)$
is $-(\gamma_iP+3P\gamma_i)a/\sqrt2$.
Differentiating the square gives \eqn{CC19}.
In particular $E^t\Pi E$ commutes with $R$
by skewness. The same formulas apply to
unit lower inputs, with the primed data.
The field $K_a-p$ has zero value and is
Killing. It need not be in the current
isotropy since $p$ need not be a current.

\claim{CC17}{Regularity at both opposite rays forces flatness}

Suppose first $V$ is the whole sixteen.
Then \eqn{CC18} gives $B\gamma_i a=\gamma_i A a$.
Contract by the nine gammas using the factors
$5,-3$ on bivectors and triples. This gives
$(5r-9P)a=9(r-P)a$, so $ra=0$. Taking
$i$ along the Hopf vector $n_a$ yields
$(3+\gamma(n_a))P a=0$, so $Pa=0$.
Consequently
\[
          A U=B'U=0,\quad B E=0,\quad Z_a=-2R .               \tag{85}\label{eq:CC20}
\]
In the last assertion one can in fact allow
a codimension-one $V$. In this case
$E^t(1-\Pi)E$ commutes with $R$ and has rank
at most one. Thus it vanishes on the support
of $R$, giving $(1-\Pi)ER=0$ and hence
all of \eqn{CC20}. The same holds for $U',X$
with interchanged roles.

Now let both $V,X$ be the whole sixteen.
Take any element of the actual current
isotropy, using its screen derivative $H$
and spin matrix $h=S(H)$. The infinitesimal
action on both columns is the same up to
the common sign. Choose any current lift
$K$ of $p$, with screen derivative $R+Z$.
It kills $t,y$ by its derivative, as in
\eqn{CC19}. Put $z=S(Z)$. By \eqn{CC17}
\[
               M_K(a,b)=((B'-z)a,(-B-z)b) .                  \tag{86}\label{eq:CC21}
\]
The upper and lower action matrices must
induce intertwined actions on $X/U$ and
$V/U'$ via the graph of $W$. The same
intertwiner works for $h$. Thus the traces
of their products with $h$ agree on these
quotients. On the discarded $U,U'$ the
matrices both reduce to $-z$ by \eqn{CC20},
and those trace contributions must be
accounted for.

To avoid assuming that $z$ is itself in the
isotropy, one can use a second trace instead.
Take $K=K_a$ in \eqn{CC21}, so $z=-2r$ and the
upper action vanishes on $U$ by \eqn{CC20}.
The lower action on $U'$ is $2r$, since
$B U'=0$. Hence the difference between
the squared Frobenius norms on the full
upper and lower spaces is nonpositive by
intertwining on the quotients. The matrices
are skew, so their squared norms are the
negative traces of their squares and the
intertwiner need not be unitary. Yet the
difference is
\[
 \begin{split}
    \|B'+2r\|^2-\|2r-B\|^2
       &=2\|r'\|^2+4\langle r,r'\rangle
                             +2\|r\|^2\\
       &=2\|r+r'\|^2 .
 \end{split}                                                   \tag{87}\label{eq:CC22}
\]
Here \eqn{TC2} gives $\|B\|^2=2\|r\|^2$ and
likewise for $B'$. Bivectors and triples
are trace orthogonal even after the screen
gamma sign change. Thus $\nabla t=0$.
The timelike Einstein equation forces $F=0$,
and the parallel currents span, giving a
locally flat metric.

The same contradiction in nonzero flux
holds if $X,V$ both have codimension at
most one. Indeed the upper action still
kills $U$, and each action on the perpendicular
to its projection is skew on at most one
dimension, hence zero. Therefore, in a
nonflat solution at least one projection
has codimension at least two. This is a restriction at each
invariant opposite pair. A generic pair of
null rays in the ambient tangent space need
not be invariant.

\claim{CC18}{The two complementary rotation formulae}

Remain at any invariant pair of \stepref{CC16}, without
the projection hypothesis of \stepref{CC17}. We derive the
full skew operator on the column, including
its action on directions \emph{outside} the
solution projection. For every unit $a\in U$ put
\[
        L=I-\Pi,\quad G=E^t L E,\quad
        Z=-2(I-G)R,\quad z=S(Z).
\]
All norms are full Frobenius norms.
The following identity is on the entire
lower sixteen:
\[
       \boxed{\quad B+z=-2\Pi E R E^t\Pi
                                +2L E R E^t L .\quad}          \tag{88}\label{eq:CC23}
\]
In particular the ranks on $V,V^\perp$ are
$\operatorname{rank}((I-G)R)$ and
$\operatorname{rank}(G R)$, respectively.
The latter rank is at most $\dim U-(N-16)$.
The two compressed rotations on the right
are weighted by complementary fractions
of each vector frequency.

To prove \eqn{CC23}, $B+z$ preserves $V$ by
\eqn{CC21} for $K_a$ and hence also $V^\perp$.
The odd Jacobi identity gives $Aa=-za$.
Using $[z,\gamma_i]=\gamma(Z e_i)$ in \eqn{CC18}
therefore gives
\[
       (B+z)E=2L E R+E Z.
\]
Restrict in turn by $\Pi,L$. The first
summand of \eqn{CC23} agrees with $B+z$ on
$\operatorname{im}\Pi E$, and the second
on $\operatorname{im}L E$. Their squared
norms add to
\[
       4\|(I-G)R\|^2+4\|G R\|^2
             =2\|R\|^2+2\|R+Z\|^2=\|B+z\|^2 .
\]
For the last equality, $B+z=3P+S(R+Z)$, so the cross term vanishes by Clifford degree. For the first equality, on an eigenspace of $G$ with eigenvalue $s$ the two weights add as $4((1-s)^2+s^2)=2+2(2s-1)^2$. Use $[R,G]=0$, $\|S(R)\|^2=2\|R\|^2$ and
$\|3P\|^2=\|r\|^2$ with the bivector and
triple spaces orthogonal. Thus all remaining
columns vanish. The rank assertions follow
by polar decomposition of $L E,\Pi E$,
also when $G$ has zero or unit eigenvalues.
The dimension formula uses $N=\dim U+\dim V$.

Here is a constraint when the pure square is
independent of its unit generator. Suppose
that all $K_a$ for $a\in U$ of norm one are
the same field. Then $G R$ is independent
of $a$ by \eqn{CC19}. For fixed
$x\in\operatorname{im}R$ the linear map
\[
               a\in U\longmapsto L\gamma(x)a
\]
takes values in a space of strictly smaller
dimension. Some unit $a$ is in its kernel.
But its squared norm on unit inputs is the
constant $(x,Gx)$, so it vanishes identically.
Thus $G R=0$ and \eqn{CC20} holds even in this
case. Conversely $G R=0$ throughout gives
the same fields by \eqn{CC19} and uniqueness
of Killing fields from their first jets.
In particular, if $X$ is of codimension at
most one and the pure upper squares are
constant on the unit sphere of $U$, then
the metric is flat. For this last assertion
in \eqn{CC22}, discard the nonnegative norm
on $V^\perp$ from the lower side, or use
\eqn{CC23}, which makes that discarded norm
zero here.

These results do not promote the first
derivative of an arbitrary invariant field
to a flux-preserving isometry. They use
only actual current lifts to act on the
solutions, even for fields whose value
equals the chosen invariant vector.

\claim{HA25}{The variation algebra of a null ray}

Assume we have the central unit time current
$t$ of \eqn{HA22}, acting trivially on all of $W$.
Let $\mathcal C$ denote all local vector fields
invariant under the currents, identified with
their values fixed by current isotropy.
They are Killing by \stepref{HA1} and linearity from
the open set of timelike vectors. Their mutual
products are constant, and they form a metric
Lie algebra with central $t$. Indeed the brackets
are again invariant, and each field acts
skewly on this constant metric. Write
$d=\dim\mathcal C$ and $\mathcal V=\mathcal C^\perp$
at the point. In this section $d\ge2$. For each
unit spatial $y\in\mathcal C$ take the pair
$p=(t+y)/\sqrt2,\ p'=(t-y)/\sqrt2$ as in \stepref{CC16}.
In particular $T_v=\nabla v$ at the point
preserves the two spaces and is
$T_v w=[w,v]/2$ on $\mathcal C$ by skewness,
constant products and torsion freeness.

Use \stepref{CC16}, \stepref{CC18}, including the derivation
of \eqn{CC20} whenever $(1-\Pi)E_a R=0$ for
each unit $a\in U$ in \stepref{CC17}. In the null
frame at $p$ take $U$ to be the real upper
intersection with $W$, $V$ the lower
projection, $\Pi$ orthogonal projection
to $V$, and $L=1-\Pi$ also denoting
$V^\perp$ itself. With $u=\dim U$,
\[
  k=\dim L=u-(N-16)<u,\qquad E_a x=\gamma(x)a,
       \qquad G_a=E_a^t L E_a .
\]
Here $x$ lies in the nine-screen and $R=T_p$
acts only there. Use $r=S(R)$, $P=\gamma(\psi)/12$,
where $\psi$ is the screen triple in
$\iota_p F$, and $A=r-P,\ B=r+3P$. On unit
$a\in U$ the square with value $p$ has
derivative $R+Z_a$, where
\[
\begin{split}
 Z_a&=-2(1-G_a)R,\quad [G_a,R]=0,\qquad z_a=S(Z_a),\\
 B+z_a&=\{2L-1,E_a R E_a^t\}.
\end{split}                                                     \tag{89}\label{eq:HA28}
\]
The anticommutator is exactly \eqn{CC23}.
Extend $Z_a$ quadratically to general $a$,
using $|a|^2$ in place of $1$, and denote
its polarisation by $Z(a,b)$.

Call a ray constant if its $Z_a$ is the same
for every unit $a$, varying otherwise. Put
\[
 \mathfrak j=\mathrm{span}\{Z_a-Z_b: a,b\in U,\ |a|=|b|=1\}.
\]
All its elements are derivatives of actual
current isotropy, preserving $U,V,L,R,B$ in
the appropriate representations. They act
equivariantly on $Z_a$ by \eqn{HA28}. Hence
$\mathfrak j$ is a compact Lie algebra
contained in the skew centraliser of $R$
on its support. In particular it acts
faithfully on a complex space of dimension
at most four with structure $R(-R^2)^{-1/2}$.
Here equivariance for derivatives uses both
the usual spin and vector matrices, or both
their negatives for the field bracket.

The fields $[U,U]$ preserve $U$ under their
spin actions by \eqn{CC21}. These actions
are skew on $U$ by the same equation.
For the polarisation of the normalised
squares write $M(a,b)$ for that action.
Thus
\[
 M(a,b)=\big((a,b)B'-S(Z(a,b))\big)|_U,\quad
 M(a,b)c+M(b,c)a+M(c,a)b=0 .                                  \tag{90}\label{eq:HA29}
\]
Here $B'$ is from the opposite ray.
Also $[U,U]$ is an algebra by equivariance.
Its evaluation is a line and every field
in it has derivative killing $p$, so its
derived algebra has zero evaluation.
Its evaluation kernel is precisely the
differences with derivatives in $\mathfrak j$
since first jets determine Killing fields.

\claim{HA26}{Excluding doublets and full moving support}

Suppose $\mathfrak j$ is nonabelian and
take any root $\mathfrak{su}(2)$. On the
complex support of $R$ the nontrivial part
is one doublet, two doublets, a four or a
three, by ordinary rank-one representation
theory. In the middle two cases, the central
negative of $SU(2)$ acts by minus identity
on the active real eight and trivially on one
axis. Its spin action is up to sign the
eight-volume. Thus $U,L$ split into the two
half-spin eights. On a unit $a\in U$ in
one half the right side of \eqn{HA28} is supported
on the other, since active gamma matrices
exchange them. Comparing two such units gives
$Z_a=Z_b$ by faithfulness of the spin action
of $\mathfrak{so}(8)$ on the first half.
For inputs in opposite halves $Z(a,b)=0$
since the active compression of the polarised
$G$ is zero and $G$ commutes with $R$.
This leaves $\dim\mathfrak j\le1$, impossible.

For one doublet write $D$ for the active
real four of this $\mathfrak{su}(2)$ and
$P_0$ for its passive five-space. Both are
$R$-invariant. The spin sixteen is
$S_0+S_1$ with $S_0$ a trivial eight and
$S_1=\mathbb H^2$ with left quaternionic
action by unit quaternions. Indeed the two
equal-magnitude vector rates give eight
zero signs and the other weights are doublets.
The two spaces are the halves for the
four-volume. Passive gammas preserve them
and active gammas exchange them.
Both $L,U$ split accordingly.

Take unit $a\in U\cap S_1$ and its
quaternionic line $A_0=\mathbb H a$.
Then
\[
                  E_a(P_0)=\R a+(S_1\ominus A_0).             \tag{91}\label{eq:HA30}
\]
Passive gammas are symmetric and commute
with the three skew multiplications, so
their images of $a$ are perpendicular to the
three imaginary multiples. Use dimension
five for equality.
We claim the compression of $B+z_a$ to
$A_0$ is zero. If $L$ preserves $A_0$,
\eqn{HA30} gives $\dim E_a^t(A_0)=1$, so the
claim follows by skewness in \eqn{HA28}.
Otherwise $L|_{S_1}$ is a projection of
quaternionic rank one. Choose the unit $f$
in the direction of the component of $La$
orthogonal to $A_0$. In quaternionic
coordinates $a,f$ its matrix is
\[
  \begin{pmatrix}
    s&\sqrt{s(1-s)}\\ \sqrt{s(1-s)}&1-s
  \end{pmatrix},\qquad 0<s<1 ,
\]
by $L^2=L$ and quaternionic self-adjointness.
Its compression to \eqn{HA30} has simple
eigenvalues zero and one in $\R a+\R f$,
and eigenvalue $1-s$ of multiplicity three.
As $G_a$ has no cross block between $D,P_0$,
commutation with $G_a$ makes the skew
$R|_{P_0}$ kill the preimages of the two
simple lines. Thus $E_a R E_a^t$ kills
$A_0$, again giving the claim by \eqn{HA28}.

For any unit quaternion $q$ this holds also
at $qa$, with the same $A_0$. The variation
$Z_{qa}-Z_a$ lies entirely in the indicated
$\mathfrak{su}(2)$. Indeed the passive part
and the commuting summand of
$\mathfrak{so}(4)$ do not change on its
orbit, and the cross block is zero.
Its spin action compresses to zero on $A_0$,
where this simple algebra acts faithfully.
Thus the variation vanishes, and by
equivariance $Z_a$ has zero component on
this simple algebra. For $a\in S_0$ this
already follows by invariance. Mixed terms
give zero such component by the central
negative acting oppositely on $S_0,S_1$
and trivially on the adjoint.
Hence $\mathfrak j$ is orthogonal to its
own root algebra for the trace metric,
a contradiction.

\claim{HA27}{The three-dimensional representation and the vanishing action}

In the nonabelian case all root algebras
must now act on the faithful complex
support by a three and possible trivial
summands. Every weight pairs evenly with
every coroot. Since the roots occur among
the differences of these weights by the
adjoint embedding in endomorphisms, every
simple factor has rank one. Indeed each edge
in a reduced finite Cartan diagram has
entry $-1$ in at least one direction.
Only one such factor fits since the
centraliser in the unitary algebra of a
three with at most one trivial summand
is abelian.

Write $\mathfrak s=\mathfrak{so}(3)$ for
this factor, $X=\R^3$ for its vector space.
The screen has $D=X+I X$ with two copies
and a trivial three-space. On $D$,
$R$ is a nonzero multiple of the orthogonal
complex structure $I$, by commutation with
$\mathfrak s$ and the scalar commutant on $X$.
The spin sixteen is
\[
             A_0+(X\otimes B_0),\qquad
                     \dim A_0=\dim B_0=4 ,
\]
with trivial multiplicity spaces. Indeed a
vector torus generator has two equal nonzero
rates, giving spin weights $1,0,-1$ of
multiplicities $4,8,4$. Use subspaces
$A_1,B_1$ for $U$ and $A_2,B_2$ for $L$,
so for example $U=A_1+(X\otimes B_1)$.

Averaging $Z_a$ on its simple orbit leaves
an invariant term plus a difference in
$\mathfrak j$. Thus $Z$ has no cross
blocks between $D$ and its complement, and
its only possible nontrivial type is the
vector in $\mathfrak s$. For $a=x\otimes q$
with $x,q$ unit the quadratic in $x$ has no
vector part, since $\Sym^2 X$ is scalar plus
a five. Hence $Z_a|_D$ is a multiple of $I$,
and $G_a|_D=c(q)\id$.
If $c(q)$ is always zero or one, then for
each pure tensor either $L E_a|_D=0$ or
$\Pi E_a|_D=0$. The polar form of $G_a$
against any input $b$ restricts to zero
or $(a,b)\id$ on $D$ respectively, using
$E_a^t E_a=|a|^2\id$. Terms on $A_1$ alone
are invariant too. Thus $\mathfrak s$
would receive zero projection from all
differences, impossible.

Take $0<c(q)<1$. Both projections of
$E_a|_D$ are injective. The two images
$\gamma(x)a,\gamma(Ix)a$ lie in $A_0$,
and for a unit $y\perp x$ the images
$\gamma(y)a,\gamma(Iy)a$ lie in
$(y\times x)\otimes B_0$. This follows
from equivariance and the scalar and
vector parts of $X\otimes X$. Thus each
of $A_2,B_2$ has dimension at least two,
and so does each orthogonal complement
in its four. Both dimensions are two,
$k=8$ and $u\ge9$. Hence $\dim B_1\ge2$.

By equivariance and the range just proved,
\[
\begin{split}
 M(x\otimes q,y\otimes q')
   &=(x,y)D(q,q')+\alpha(q,q')J_{x\times y},\\
 M(s,x\otimes q)&=\lambda(s,q)J_x\qquad(s\in A_1).
\end{split}
\]
Here $D(q,q')$ is a commuting-with-$\mathfrak s$
skew operator on $U$, $\alpha$ alternating,
and $J_x$ acts by $x\times(-)$ on $X$.
On $x\otimes q,y\otimes q',y\otimes q'$
for perpendicular unit $x,y$, \eqn{HA29} gives
on $B_1$
\[
                  D(q',q')q=2\alpha(q,q')q'.
\]
This skew operator of rank at most one
vanishes, hence $\alpha=0$. With inputs
$s,x\otimes q,y\otimes q'$ instead,
$\lambda(s,q)q'=\lambda(s,q')q$ forces
$\lambda=0$. Since the $\mathfrak s$-action
on $U$ is faithful and \eqn{HA29} uses an
invariant $B'$, this again precludes any
projection to $\mathfrak s$.

Thus $\mathfrak j$ is abelian. The full
algebra $[U,U]$ has an invariant positive
form by the skew action on $U$ and the
equivariant quotient of $\Sym^2 U$. Its
codimension-one ideal corresponding to
$\mathfrak j$ is abelian and its orthogonal
complement is a central line. Hence $[U,U]$
is abelian. For the commuting skew actions
on $U$ take complex weights. Brackets are
zero except at opposite weights by equivariance.
A bracket of weights $\lambda,-\lambda$
kills every other weight by Jacobi.
For $\lambda\ne0$ use Jacobi with a repeated
nonzero input of weight $\lambda$ and the
other of weight $-\lambda$. The self bracket
vanishes by weight, so this particular bracket
has zero weight evaluation at $\lambda$,
and hence at $-\lambda$ too. Weight zero
is immediate. It follows that
\[
                     [[U,U],U]=0,\qquad S(\mathfrak j)U=0 .    \tag{92}\label{eq:HA31}
\]
This proof uses no compact superalgebra list.

\claim{HA28}{The two equal rates of a varying ray}

Suppose $H=Z_a-Z_b\ne0$ on a varying ray
and put $h=S(H)$. By \eqn{HA31} $E_a,E_b$
intertwine $H,h$. The two $Z$'s commute
with $H$ by equivariance. Take complex
traces in \eqn{CC23} on a common weight $i\lambda$.
For the two column subspaces the traces are
\[
 \tr_{V_\lambda}(B+z_a)
            =\tr_{\mathrm{screen}_\lambda} Z_a,\qquad
 \tr_{L_\lambda}(B+z_a)
            =\tr_{\mathrm{screen}_\lambda} (Z_a+2R)
\]
by cyclicity, with an empty weight counted
as zero. Subtract at $b$ and divide by
$i\lambda\ne0$. Each of $V,L$ has exactly
the nonzero weight multiplicities of the
screen. Thus the spin sixteen has twice those
multiplicities. The largest frequency is
half the sum of the positive rates and also
their maximum. Four nonzero planes would
already require sixteen nonzero signs but
this sum condition gives zero signs too.
Three give $(c,e,c+e)$ and only four zero
signs, whereas $k\ge6$ and $u>k$ spinors
would be fixed. Hence exactly two equal
rates occur and
\[
          5\le k+1\le u\le8,\qquad
          \dim(V\cap S_1)=\dim(L\cap S_1)=4 .                \tag{93}\label{eq:HA32}
\]
Here $D$ is the vector support of $H$ of
dimension four, $S_0=\ker h$, $S_1=\operatorname{im}h$
are the half eights for its four-volume, and
$U\subset S_0$. The algebra $\mathfrak j$
is a line. After simultaneous diagonalisation
the differences from a fixed $Z_{a_0}$ lie
in the finite union of lines of equal
double rates. Their homogeneous quadratic
extension must lie in one of these lines
since a product of nonzero polynomials
cannot vanish identically.

All $G_a$ commute with $H,R$ and $R$ splits
as $R_D+R_0$ on $D$ and its passive complement.
On the passive space $G_a R_0=0$ since it
is independent of the unit $a$ and
$a\mapsto L\gamma(x)a$ for a fixed
$x\in\operatorname{im}R_0$ has nonzero kernel
by $k<u$. On $D$, $R_D$ is invertible by
the nonzero variation. Choose common planes
for $H,R_D$ and one $G_{a_0}$ there.
They are common planes for all $G_a$ since
$(G_a-G_{a_0})R$ is on the line of $H$.
On each plane the eigenvalue
$|L\gamma(x)a|^2$ for fixed unit $x$
is affine in the common variation parameter.
It takes both zero and one, since
$\gamma(x)U\subset S_1$ has dimension $u>4$
and both projections there have rank four.
Thus the two slopes agree up to sign.
Consequently $R_D$ has two equal absolute
rates. In the equal-slope case $R_D$ is
proportional to $H$, with spin action only
on $S_1$. In the opposite case the eigenvalues
are complementary, and the spin action of
$R_D$ is only on $S_0$. These alternatives
also follow by orienting the two planes
to make both $H$ rates equal and positive.

Write $r_0=S(R_0)$ and $c$ for the action
of $S(R_D)$ on $S_0$. On that eight
$z_a=-c-2r_0$, by \eqn{HA28} and the equal
or complementary eigenvalues. Thus odd
Jacobi and $3A+B=4r$ give
\[
            Aa=(c+2r_0)a,\qquad Ba=(c-2r_0)a\quad(a\in U).
\]
All these matrices preserve the splitting
by commutation with $h$. On $S_0$ the
operator $D_0=B-c+2r_0$ has rank at most
$8-u$. By \eqn{CC18} for a passive vector $x$,
\[
             D_0\gamma(x)a=2\{\gamma(x),r_0\}a .
\]
Here $c$ commutes with the passive gammas
and $LE_aR_0=0$. For $R_0\ne0$ choose a
passive unit direction outside the rotating
plane if there is only one, or in one of
the planes if there are two. The right
operator is a multiple of a nonzero simple
triple, invertible, contradicting $8-u<u$.
Thus $R_0=0$.

Opposite slopes are impossible. There
$\gamma(x)ca=-\gamma(Rx)a$ on active $x$
by the spin commutator. So \eqn{CC18} gives
\[
                   (2L-1)B\gamma(x)a=\gamma(Rx)a .
\]
The right side is a nonzero multiple of
$h\gamma(x)a$ on one plane and its negative
on the other since $ha=0$. Taking a unit
$x$ on each gives two $u$-spaces in $S_1$
with nontrivial intersection, contradicting
invertibility of $h$ there. This proves
$R$ is proportional to $H$ and $AU=rU=0$.

\claim{HA29}{A single screen triple at every invariant ray}

For both a varying and a constant ray,
if $R\ne0$ there is an isotropy-fixed unit
vector $n$ on the nine-screen, with $Rn=0$,
such that
\[
           3P=\gamma(n)r,\qquad B=(1+\gamma(n))r .            \tag{94}\label{eq:HA33}
\]
Equivalently $\psi$ is twice the wedge of
the corresponding rotation two-form with
$n$, up to the common sign convention.
Also for every ray there exists an actual
current field $Y_p$ with value $p$ and
derivative $-T_p$ at the chosen point.
If $R=0$, the triple is zero by \eqn{TC2},
and any of the normalised squares already
gives that lift.

For a constant ray $G_a R=0$ by the
kernel argument of \stepref{CC18}. Thus the normalised
square has derivative $-R$, and \eqn{CC20}
gives $rU=0$, $B\gamma(x)U=0$. A nonzero
$B$ therefore has image in the positive
eight of the Hopf axis of \emph{every}
nonzero $a\in U$, by skewness and the
description of $E_a$. Two different axes
have positive spaces of zero intersection.
Hence that axis $n$ is common, fixed by
isotropy and killed by $R$ by equivariance.
The bivector part of $B$ is $r$. Spin
bivectors perpendicular to $n$ act as
all skew matrices on the positive eight,
with half their full trace pairings there.
Since $B$ is supported there, its value is
$2r$ on that eight. This proves \eqn{HA33} as
in the decomposition above. In particular
$U\subset\ker(\gamma(n)-1)$ in this case.

For the varying case a further consequence
of \stepref{HA28} replaces the need for a separate
rank classification of opposite null
screens. Now $R$ is an actual isotropy
derivative, and so is $Z_a$ since
$G_a$ is scalar on $D$ by equal slopes.
Subtracting the appropriate isotropy field
from the normalised square gives the
prescribed $Y_p$. From \eqn{CC18} and
$AU=rU=0$,
\[
                    B\gamma(x)a=2Lr\gamma(x)a .
\]
These gamma images span the full sixteen.
For a nonzero vector in $S_1$ orthogonal to
the active images, the four active gammas
would give four orthogonal vectors in
$S_0\ominus U$. The passive argument for
$S_0$ gives five such vectors there.
Both are impossible by \eqn{HA32}.
Hence $B=2Lr$, $3P=(2L-1)r$.

In particular the triple $P$ kills $S_0$
and is supported on $S_1$. Right multiplication
by the active four-volume therefore sends
it to itself up to sign. A triple with
$j=0,1,2,3$ active indices would give grade
$7-2j$, represented in the irreducible nine
model by grade $2,4,3,1$ respectively via
the volume. The distinct grades through
four are independent by the Clifford trace.
Thus only two active indices occur. The
active bivectors multiplying the five
passive gammas must all have the same
four-volume sign as $r$. They commute
with $r$ since $R$ is actual isotropy
and the passive gammas commute with $r$.
In this three-dimensional simple summand
of $\mathfrak{so}(4)$ the centraliser of
the nonzero rotation is its own line.
Consequently $3P=\gamma(n)r$ with $n$
passive. By \eqn{TC2} $|n|=1$. Uniqueness by
invertibility of nonzero vector gammas
makes $n$ fixed by the current isotropy.
This proves \eqn{HA33} for the varying case
as well. In the varying case the Hopf vector may still depend on the element of $U$.

One can in fact take $Y_p$ to be a single
normalised square also in the varying case,
as follows. On $S_1$ the map
$2L-1$ agrees with $\gamma(n)$ by the
formula for $3P$ and invertibility of $r$
there. Each sign of $\gamma(n)$ has
dimension four on $S_0$, by anticommutation
with a perpendicular passive unit gamma.
Since $u\ge5$, $U$ meets both signs. For
a unit positive member, $\gamma(x)a$ for
$x\in D$ lies in the negative sign in
$S_1$, so $L E_a R=0$. Its normalised
square has derivative $-T_p$. The negative
member gives instead derivative $T_p$,
realising the invariant field $p$ itself
by a current. This last assertion has only
been proved here on a varying ray.

\par\needspace{10\baselineskip}
\section{The timelike kernel and the three-dimensional case}\label{sec:invariant}
We use the current lifts obtained from the null rays. Their first derivatives carry information that a fixed tangent vector alone does not supply.

\claim{HA30}{Brackets and the contraction in the fixed space}

By \stepref{HA29} and spanning of $\mathcal C$ by
its null vectors we have actual current
fields $Y_v$ linear in $v\in\mathcal C$
with value $v$ and derivative $-T_v$.
We can use both kinds of ray at once.
The bracket identity is
\[
       [Y_v,Y_w]=-Y_{[v,w]},\qquad
                  [2T_v,2T_w]=-2T_{[v,w]} .                   \tag{95}\label{eq:HA34}
\]
Indeed the bracket value is the negative
of the invariant-field bracket value,
whereas its derivative is unchanged since
\eqn{HA5} is quadratic in the two derivatives
and otherwise depends only on the values.
First jets give the first identity.
The action of $Y_v$ by bracket on currents
descends to the quotient by isotropy and
is $2T_v$ there since $[v,K]=0$ for every
current $K$. This proves the second.
When $d=2$ neither ray can have a nonzero
$R$, since the screen would contain a
nonzero isotropy-fixed vector by \eqn{HA33}.
Thus $T_t=0$ and the flux vanishes by
Einstein. More generally we may suppose
$T_t\ne0$ and $d\ge3$.

On $\mathcal V$ write $L(v)=T_v|_{\mathcal V}$
as a rotation two-form, using $L$ now
for this linear map. For any linear
functional $\alpha$ on these two-forms take
$z\in\mathcal C$ dual to $\alpha L$,
and define the skew $H$ on $\mathcal C$ by
\[
   (Hv,w)=\alpha\big(F(v,w,-,-)|_{\mathcal V}\big).
\]
For each real null $p\in\mathcal C$,
\eqn{HA33} gives
\[
  |Hp|^2=4(z,p)^2,\qquad T_p Hp=0 .
\]
Indeed when $T_p\ne0$ the screen projection
of $Hp$ is, up to sign, $2(z,p)n$, with
$n\in\mathcal C$ fixed by isotropy and
killed by $T_p$. This holds also when that
projection vanishes, since $Hp$ is orthogonal
to $p$. The norm is Lorentzian here.
Polarisation on the cone gives
\[
                 -H^2=\mu\id+4 z\otimes z^\flat .             \tag{96}\label{eq:HA35}
\]
For $z\ne0$, commutation with $H$ gives
$Hz\otimes z^\flat+z\otimes (Hz)^\flat=0$,
so $Hz=0$ even for null $z$, and
$\mu=-4(z,z)$. In dimension $d\ge4$,
spacelike $z$ would force $H$ on
$z^\perp\cap\mathcal C$ to reverse the
metric up to positive scale in Lorentzian
dimension at least three. This is impossible
by signature. Thus all such $z$ lie in a
single causal line, since they form a
linear space. The line is nonzero since
$T_t$ kills $\mathcal C$ and $T_t\ne0$.

\claim{HA31}{Consequences of a single causal line}

Suppose
\[
                L(v)=(u,v)I
\]
for $u\in\mathcal C$ nonzero causal,
$I$ a fixed nonzero rotation on
$\mathcal V$. This was just proved for
$d\ge4$. We show how it also suffices
in dimension three. By \eqn{HA34} $u$ is
orthogonal to every bracket of $\mathcal C$,
hence central by metric invariance.
If null, $T_u=0$, giving an invariant
parallel null field by transitivity.

Otherwise take $u$ unit future and absorb
its scale in $I$. Then $Hu=0$ for
$\alpha(I)\ne0$, hence always by linearity.
For a nonzero pairing, \eqn{HA35} on
$\mathfrak b=u^\perp\cap\mathcal C$
gives after rescaling $H$ an orthogonal
complex structure $J_0$ there. In particular
$d$ is odd. With $p=u+x$ for a unit vector
$x\in\mathfrak b$, $T_p Hp=0$ gives
$[x,J_0 x]=0$. Indeed $u$ is central
and $2T_p w=[w,p]$ on the invariant space.
Polarising and pairing against any third
vector with the invariant metric gives
\[
             [x,J_0 y]=[J_0 x,y]=-J_0[x,y] .
\]
Each adjoint operator on $\mathfrak b$
anticommutes with $J_0$, so adjoint
commutators both commute and anticommute
with it, hence vanish. The derived algebra
is now central and thus orthogonal to itself.
The metric there is positive, so $\mathfrak b$
and $\mathcal C$ are abelian.

Only degrees zero and two in $\mathcal C$
are now possible in $F$. Indeed $T_p$ acts
only on $\mathcal V$, so the screen triple
in \eqn{HA33} has only one leg in $\mathcal C$.
To test another degree $j$ with $1\le j<d$,
contract the other $4-j$ legs with arbitrary
vectors in $\mathcal V$ and denote by $f$
the form so obtained on $\mathcal C$.
For $j\ne2$, $f(u\pm x,y_2,\ldots,y_j)=0$
for all unit spatial $x$ and spatial
$y_i\perp x$. Taking both signs and
an orthonormal basis gives all components
of $f$ zero. The inequality $j<d$ allows
an extra spatial axis for the temporal
components. The only possible remaining
top degree is three at $d=3$. It would
require an invariant vector in $\mathcal V$,
excluded by definition. The degree-two
component kills $u$ since $Hu=0$ for all
$\alpha$. Hence $\iota_uF=0$.

The zero-action conclusion is important here.
Every $x\in\mathfrak b$ is parallel since
$T_x=0$. By first jets $x=Y_x$, so these
directions are actual current symmetries.
Locally they give a Euclidean product
factor, by their commuting parallel frame,
closed duals and integrable orthogonal
distribution. The flux is independent
of those coordinates and has even degree
there. Reflect all of them through the
point. This local isometry preserves time orientation and orientation
since $d-1$ is even. It preserves $F$ and
fixes $u$, which commutes with the parallel
fields and is horizontal. Its local spin
lift preserves the full space of solutions.
Writing $t=\lambda u+x$ with $x\in\mathfrak b$,
we may reflect $D_t|_W=0$ to obtain
$D_{\lambda u-x}|_W=0$. Thus
\[
                      \iota_u F=0,\qquad D_u|_W=0 .            \tag{97}\label{eq:HA36}
\]
No flux invariance of the original arbitrary
spatial directions was assumed.

\claim{HA32}{Three invariant directions}

Take $d=3$. The algebra $\mathcal C$
is abelian since $t^\perp$ in it is a
positive metric Lie algebra of dimension
two. Hence the rotations $R_v=T_v|_{\mathcal V}$
of the remaining eight commute by \eqn{HA34}.
If $R_p=0$ for any nonzero real null $p$
we have a parallel null field, so assume
otherwise throughout. It suffices to prove
the proportionality of all $R_v$. Then
the linear scalar multiplier has no null
zero and its Lorentz dual is timelike, so
\stepref{HA31} applies.

Here is a direct argument that treats all
combinations of constant and varying rays at
once. Use \eqn{HA33} and the actual current lifts
of \stepref{HA30}.
Use real traceless two by two Clifford
matrices $\sigma_v$ for $\mathcal C$ and
symmetric $\gamma_x$ for $\mathcal V$ on
a real sixteen. Take $\Gamma(v)=\sigma_v J$,
$\Gamma(x)=\gamma_x$, where now $J$ is the
eight-volume up to sign and tensor identities
are suppressed. This gives \eqn{HA1} by choice
of the volume sign. Write $r_v=S(R_v)$
on the sixteen. With dual bases on
$\mathcal C$ and $\eta=\pm1$ fixed,
\[
\begin{split}
 \Gamma(F)&=G+4\eta\sum_i\sigma^i r_i ,\\
 D_v&=-(1+\eta J)r_v+\sigma_v M,\qquad
 M=-JG/12+(2\eta/3)J\sum_i\sigma^i r_i .
\end{split} \tag{98}\label{eq:HA37}
\]
Here $G$ comes from a four-form on
$\mathcal V$. Degree one in $\mathcal C$
vanishes by \eqn{HA33}, and degree three has
an invariant vector as in \stepref{HA31}.
For degree two take the oriented Lorentz
dual in $\mathcal C$. Contraction with
$p=t+y$ and the oriented unit perpendicular
to $y$ in the spatial plane is evaluation
of that dual at $p$ up to a fixed sign,
since the three-volume contraction gives
$\pm p^\flat$. By \eqn{HA33} the result is
$\pm 2R_p$ as a two-form, with a common
sign by connectedness and $R_p\ne0$.
This determines the entire dual by linearity.
The Clifford action of a rotation form is
$-2$ times its spin lift, and the Lorentz
two-form gamma is its dual vector gamma
in the two by two representation up to
sign, giving the coefficient $4\eta$.
Substitution into \eqn{HA1}, using
$\sigma^i\sigma_v=2(e^i,v)-\sigma_v\sigma^i$,
gives the second line of \eqn{HA37}.

Let $S_\pm$ be the eights of $\eta J$ and
$\pi_\pm$ their projections. Since
$D_t|_W=0$, we have $M|_W=-2\sigma_t r_t\pi_+|_W$.
The actual lifts $Y_v$ act on $W$ by the
restrictions of
\[
       (D_v+2r_v)\big|_W=
            (2r_v\pi_- -2\sigma_v\sigma_t r_t\pi_+)\big|_W .
\]
For two perpendicular spatial units $y,z$
their commutator is zero on $W$ by \eqn{HA34}.
The right side gives $8\sigma_y\sigma_z r_t^2\pi_+$
in the commutator. The two matrices being
commuted preserve $W$ because they agree
there with actions of actual currents.
It follows by skewness of $r_t$ that
\[
         r_t\pi_+ W=0,\qquad MW=0,\qquad
               D_v|_W=-2r_v\pi_+|_W .                          \tag{99}\label{eq:HA38}
\]

We keep the tensor basis of \eqn{HA37} in both columns. In particular we use the original Majorana pairing without conjugating the second column by $J$. We allow either projection of the subspace below to have a proper image.

Write
\[
    Z=W\cap(\R^2\otimes S_-),\qquad
    h=\dim Z,\qquad
    \dim\pi_+ W=N-h .
\]
The common central time of the argument so
far is $t$. Since $T_t\ne0$ and acts only
on $\mathcal V$, the faithful skew action
$r_t|_{S_+}$ has rank at least two.
Thus $h\ge N-12\ge5$ by \eqn{HA38}.
The genuine lifts $Y_v$ act on $Z$ by
$2r_v$ on both columns and preserve it.
We do not assume that $D_v$ preserves $W$.

\sub{If all $D_v$ vanish on $W$}
Let $b_\pm$ be the dimensions of the common
kernels of the $r_v$ on $S_\pm$. If the
vector rotations span at least two dimensions,
then $b_++b_-\le4$. Indeed in a simultaneous
four-plane basis, two independent equations
on the four signs determine two signs from
the other two. Each row occurs once across
the two complexified halves, and complexified
kernel dimensions equal real dimensions.
Now $\dim\pi_+ W\le2b_+$ by \eqn{HA38}.
For a generic future null $p$ in $\mathcal C$,
$\dim\ker(r_p|_{S_-})=b_-$, since a nonzero
linear frequency cannot vanish on an open
arc of the normalised null circle. Project
$Z$ along the spin line $\ker\sigma_p$
onto a complementary column. The kernel
consists of elements of $\ker\sigma_p\otimes
S_-$. Multiplying $Mw=0$ there on the left
by $\sigma_p$ gives $r_p w=0$ by
$\{\sigma_p,\sigma^i\}=2p^i$. Thus
$h\le8+b_-$. This would give
$N\le8+2b_++b_-\le16$. Consequently
the rotations are proportional as required.

\claim{HA33}{An obstruction even for a partial graph}

Suppose some $D_v|_W$ has a nonzero value
$\alpha=(a,b)$, in $\R^2\otimes S_+$ by
\eqn{HA38}. Every such image pairs to zero
under the vector current with all of $Z$
by \eqn{HA3}, since $D_v Z=0$. The Majorana
pairing is the real alternating pairing on the
two-dimensional space times the $J$-pairing on the sixteen
up to scale, by the Clifford adjoints.
For $(c,d)\in Z$ the $\mathcal V$ equation is
\[
          (\gamma_x a,d)=(\gamma_x b,c)
                               \qquad(x\in\mathcal V).        \tag{100}\label{eq:HA39a}
\]
For a fixed nonzero $\alpha$ the eight
functionals on $S_-^2$ are independent since
$x\mapsto\gamma_x a$ is a scaled isometry
onto $S_-$ when $a\ne0$, and likewise for $b$.
Thus $h\le8$. Conversely a fixed nonzero
$(c,d)$ gives eight independent constraints on
every image. In particular
\[
        \dim\pi_+ W\ge9,\qquad
        \operatorname{rank}(D_w|_W)\le8\quad(w\in\mathcal C).
\]
It follows that
\[
       \operatorname{rank}(r_w|_{S_-})\le2
                            \quad\Longrightarrow\quad R_w=0 .
                                                               \tag{101}\label{eq:HA39b}
\]
Indeed rank two on this half makes $r_w$
invertible on the other by half-spin triality
as in \stepref{HA23}, contradicting \eqn{HA38} and these
bounds. Rank zero suffices by faithfulness.

Change the real two-column basis by
$\operatorname{SL}(2,\R)$, preserving its
alternating form. By congruence of the Gram
matrix we can take either $b=0$, $a\ne0$,
or $a,b$ orthonormal after a common rescaling.
Only the frame changes. The zero-action
hypothesis remains on the original $t$.
The traceless matrices with quadratic form
$-\det$ represent the Lorentz three-space.
Write $t',y,z$ for the axes
in this frame with
\[
 \sigma_{t'}=\begin{pmatrix}0&1\\-1&0\end{pmatrix},
 \quad\sigma_y=\begin{pmatrix}0&1\\1&0\end{pmatrix},
 \quad\sigma_z=\begin{pmatrix}1&0\\0&-1\end{pmatrix}.
\]
The equations $M W=0$, \eqn{HA39a} and the lift
action on $Z$ are independent of this choice.
For legibility all $r$ below act on $S_-$.

If $b=0$, then $Z=X\oplus0$ in these
columns by \eqn{HA39a}. The lower row of
$M Z=0$ gives $(r_y+r_{t'})X=0$.
Since $\dim X=h\ge5$, the rank is at
most three and thus at most two by skewness.
Equation \eqn{HA39b} gives the excluded null exit.

For orthonormal $a,b$, set $H_a x=\gamma_x a$
and likewise for $b$. These are orthogonal
isomorphisms, with $H_a^t H_b$ skew by
$(\gamma_x a,\gamma_x b)=0$. Hence
$T=H_a H_b^t$ is orthogonal and skew, and
\[
       Z=\{(c,Tc):c\in X\},\qquad
                   X\subset S_-,\quad\dim X=h\ge5 .           \tag{102}\label{eq:HA39c}
\]
By the actual lift actions, $r_w X\subset X$
and $r_w T c=T r_w c$ on $X$.
There is no assumption that $TX=X$.
The four-form gives a symmetric
$H=G|_{S_-}/(8\eta)$. The two rows of \eqn{HA37}
on $Z$ give
\[
 Hc=r_zc+(r_y-r_{t'})Tc,\qquad
 HTc=(r_y+r_{t'})c-r_zTc .
\]
On compression to $X$ the second term in
the first row is symmetric, since
$(r_y-r_{t'})T$ and its transpose agree on
$X$. Hence $r_zX=0$ by skewness and
invariance. Now $HT$ and $T^t H$ are
transposes. On $X$ the first acts as
$r_y+r_{t'}$ and the second as $r_y-r_{t'}$,
using $T^t T=I$. Thus $r_y X=0$ too.
For clarity, the transpose comparison is on $X$ only. For $c,d\in X$,
\[
  ((r_y+r_{t'})c,d)=(HTc,d)=(c,T^tHd)=(c,(r_y-r_{t'})d).
\]
Skewness cancels the $r_{t'}$ terms, and $r_yX\subset X$ turns the resulting zero compression into vanishing. Both rotations vanish by \eqn{HA39b}. This gives
proportionality. In fact \eqn{HA38} for the
original $t$ now excludes the supposed image.

This proves the reduction for every $d\ge2$.
For only one invariant time the hypothesis of
this section fails and a separate mixed-field
test is indispensable.

\par\needspace{10\baselineskip}
\section{The stationary metric and its flat directions}\label{sec:moving}
We may now use the timelike field obtained in the preceding reduction, or the central time when it is the only invariant direction. We separate the flat directions before estimating the scalar curvature of the base.

\claim{HA34}{A central isotropy rotation and the rank-four case}

We use two possible inputs from the preceding
reductions. The sole fixed axis may be the
central time $u=t$ acting trivially, with
no assumption on $\iota_uF$. Or the fixed
space is $\R u\oplus P$ with $u$ as in
\eqn{HA36}, $\dim P=d-1\ge2$ even, and $P$
consists of parallel central currents.
Here $u$ is also an actual central current
since $t=\lambda u+x$ with $x\in P$.
Let $V$ be the spatial ten-dimensional space and
$T=\nabla u$. We work in nonzero flux.

Use the trace argument \eqn{TC6}--\eqn{TC7} for
$u$. It still gives a central element of
the current isotropy with rotation $Z=-2HT$
of the same support as $T$, where $H$ is
the positive symmetric form of \eqn{TC6}.
Indeed the actual trace current $X_*$
has value $u+x_0$ with $x_0\in P$, by
isotropy invariance. Subtract $u+x_0$
as actual central currents. Its derivative
is $T$, since $x_0$ is parallel. This gives
exactly the same calculation of $Z$ on
the whole ten. In particular the nonzero
rates of $-Z$ have positive ratios to
the corresponding rates of $T$ in common
planes. No vanishing action of the spatial
central currents is needed here.

Use $C=\rho(T)$, $D=D_u=B+E-C$ with
$B=-\Gamma(u)\Gamma(F_{\rm mag})/12$
and $E=\Gamma(\iota_uF)/6$. These are
skew in the positive time metric.
Normalise the sum of their three squared
norms to one and denote their contributions
by $b,e,a$ in that order. Then
\[
       a=3b+3e/2,\qquad e/2=1-4a/3,\qquad
                   3/5\le a\le3/4 .
\]
The rank of $D$ is at most fourteen since
it kills $W$ and is skew. Since
$\langle D,C\rangle=-a$, left projection
of $C$ to the image of $D$ must capture
at least the fraction $a$ of its squared
norm. Hence a single vector rotation plane
is impossible, as it gives equal singular
values on all 32.

Suppose now there are just two active vector
planes. To obtain the needed result it suffices
to treat this case when $P=0$. Use the active
four-space $A$ and its passive six $K$.
Write $S_h,S_l$ for the two real sixteens
with absolute spin frequencies
$c_1+c_2,|c_1-c_2|$, where $c_i>0$ are the
two vector half-rates. They are the signs
of the active four-volume. The central
rotation $Z$ gives the same splitting by
absolute frequency. Thus its invariant
operators $D,B,E,C$ preserve the splitting.
The two restrictions of $C$ extended by
zero are still bivectors by multiplication
by the active volume. With subscripts for
the two restrictions we have
\[
         \langle D_j,C_j\rangle=-a_j,\qquad
       \|D_j\|^2\ge \frac{16}{\operatorname{rank}D_j}a_j
                                          \quad(j=h,l) .       \tag{103}\label{eq:HA40}
\]
If $D_j=0$ this means $a_j=0$. The estimate
is Cauchy--Schwarz after left projection,
using equal singular values within each half.

We give the rank-four electric exclusion
in detail. The high-half
electric action uses only the pure passive
triple. Indeed $Z$-invariance precludes odd
active degree. On $S_h$ the zero-weight
active bivectors act through the line of
the oriented sum of the two active area
forms. This follows from the self-dual and
anti-self-dual halves, since the $Z$-action
on $S_h$ is nonzero. Contraction against
this sum would give an invariant vector in
$K$ since the sum is the form of the polar
complex structure of $-Z$ there on the
active space. There is no such vector when
$P=0$. The pure passive triple has equal
norm on both halves and is trace-orthogonal
on each to the remaining triples. Indeed
multiplication by the active volume changes
its spatial grade to seven. Also $E$ is
orthogonal to $B-C$ on each half since it
anticommutes with $\Gamma(u)$ and the
others commute. Thus
\[
                            \|E_l\|^2\ge e/2 .
\]

If $\operatorname{rank}D_l\ge6$ the captured
rotation fraction is at most $1/2$. The
maximum uses eight high and six low singular
values, and each half has sixteen equal
singular values. This contradicts $a\ge3/5$.
For low rank four, \eqn{HA40} gives
$1\ge8a_h/5+4a_l$, hence $a\le5/8$,
$a_l\le1/60$ and $\|D_h\|^2\ge14/15$.
Yet $\|D_l\|^2\ge e/2\ge1/6$, impossible.
For low rank two the complex-linear part
of $D_l$ in the time structure has rank
at most four, being half the difference
of $D_l$ and $\Gamma(u)D_l\Gamma(u)$.
It still pairs with $C_l$ by $-a_l$, whence
\[
           1\ge 4a_h/3+4a_l+e/2=1+8a_l/3 .
\]
Equality forces $a_l=0$ and the complex-linear
part of $D_l$ to vanish. But an anticommuting
skew matrix has rank divisible by four, since
on each nonzero singular block it normalises
to a complex structure anticommuting with
the time structure.

Consequently $D_l=0$, $e=0$, $a_l=0$.
In particular the two active rates are equal.
Now $a=3/4$ and $\operatorname{rank}D_h\ge12$.

\claim{HA35}{Two planes would force passive fixed directions}

Still assuming $P=0$ we exclude also this
magnetic possibility. The spatial four-form
gamma is supported on $S_h$ since $B_l=0$.
Multiplication by the active four-volume
changes its grade to $8-2j$ for a summand
with $j$ active slots. The spatial Clifford
algebra acts faithfully, so only $j=2$
occurs. Each active bivector has the
chirality supported on $S_h$ and commutes
with $Z$. Its active component is therefore
on the same line as $T$ by the three-dimensional
simple factor argument at \stepref{HA29}. Thus
$F$ is the wedge of the rotation form with
a passive two-form, up to normalisation.

Diagonalise the passive form on three planes.
On $S_h$ the ratio of the magnetic eigenvalue
to the nonzero spin rotation eigenvalue is a
linear combination of the three pair signs
on these passive planes by \stepref{GD2}. Indeed the
two active signs agree and cancel out of
this ratio. There are four passive sign
classes modulo simultaneous reversal. The
four ratios have sum zero and squared sum
$4/3$ by orthogonality and $b=a/3$.
At least one equals one since $D$ kills
more than sixteen spinors. The other three
must all be $-1/3$ by Cauchy--Schwarz.
Thus $C+3B$ is supported on the one occupied
high class, of real dimension four.

Put $W_l=W\cap S_l$. It has dimension at
least $N-4\ge13$, and
$W_l\cap\Gamma(u)W_l$ has dimension at
least ten. Its currents span the time and
the six passive directions. Indeed active
spatial gammas change half, and the pairing
against a nonzero passive vector is
nondegenerate on $S_l$, with a null
combination with time giving a semidefinite
pairing of rank eight by the Clifford
involutions there. Neither can vanish on
a subspace of dimension ten. Complexify
this time-stable intersection. Its
same-time-chirality brackets then span
the passive space, since the remaining
brackets have only time values, by the
time complex structure. For same chirality
the spatial angular derivative of the
bracket vanishes. Indeed
$\Gamma(u)\Gamma(z)\beta_y$ commutes with
$\Gamma(u)$ for spatial $y,z$ and magnetic
flux, so the bilinear spin metric pairs it
to zero on two inputs of the same chirality.

Thus each passive $x$ has an actual real
current lift of zero derivative. The
time derivative vanishes since $Tx=0$
and $u$ commutes with currents. Its spin
action on $W$ is
\[
               \beta_x|_W=
       -\tfrac12\Gamma(u)(C+3B)\Gamma(x)|_W .
\]
To see this, use $\beta_x=-\Gamma(u)
(\Gamma(x)B+3B\Gamma(x))/2$, $B|_W=C|_W$
and $[C,\Gamma(x)]=0$. This action is zero.
The passive gamma preserves $S_l$, and
on the occupied high class it changes one
passive sign at a time, reaching only the
other three classes. Therefore all these
lifts commute with the currents by bracket
equivariance. Their values would be fixed
by isotropy, contradicting $P=0$.

\claim{HA36}{No residual zero weight}

On $V\ominus P$ the moving torus of
the current isotropy now has no common
fixed vector. More precisely a maximal
torus algebra contains $Z$ and admits a
member invertible on $V\ominus P$.
Indeed the kernel of $T$ there has even
dimension at most four. This follows from
\rstep{HA34}{HA35} when $P=0$ and for nonzero $P$
from $\dim P\ge2$ and the exclusion of
one active plane. On this kernel the
compact isotropy fixes no vector by
definition. In dimension two it acts by
all plane rotations. In four consider the
two simple factors of $\mathfrak{so}(4)$.
A single acting factor already has an
invertible element. If the semisimple
image is the graph of an isomorphism of
the two factors, it fixes a line by the
quaternionic model and has zero centraliser,
which would force a fixed vector.
The other nonzero semisimple cases contain
a full factor, since each simple
$\mathfrak{so}(3)$ has no proper nonabelian
subalgebra. An abelian action with no fixed
vectors has a generic element nonzero
on all planes. In every allowed case an
element obtained this way can be lifted
to isotropy and added to $Z$ with a small
coefficient, since $Z$ is central.
Conjugacy of maximal torus algebras gives
the assertion.

\claim{HA37}{The reductive case is of compact type}

Use the conclusion of \rstep{HA34}{HA36}, with $17\le N\le22$
and $F\ne0$. Write $u$ for the central unit future
current with $M_u=0$, $T=\nabla u$ and $V=u^\perp$.
The full centre of $\mathfrak g$ is $\R u+P$,
since its values are fixed by isotropy and evaluation
on the centre is injective. For every $p\in P$
and current $X$ we have $\nabla_p X=0$ by
parallelism and commutation. Thus $g(p,X)$ is
constant by skewness, and
\[
        \pi_P[\mathfrak g,\mathfrak g]=0,\qquad
       \mathfrak g=\ker\pi_P\oplus P,\qquad
               \pi_P X=\operatorname{proj}_P X_o.             \tag{104}\label{eq:HA41}
\]
This direct sum is for the even Lie algebra.
The entire odd bracket is retained. We do
not assume that $M_p$ vanishes.

Suppose first that $\mathfrak g$ is reductive.
Let $\mathfrak a$ be a maximal
torus algebra of $\mathfrak h$. Its centraliser
in $\mathfrak g$ is precisely
$\mathfrak a+\R u+P$. Indeed a commuting field
has value fixed by $\mathfrak a$, hence in
$\R u+P$ by \stepref{HA36}. Subtracting these central
fields leaves the centraliser in the compact
isotropy. Thus $\mathfrak a+\R u+P$ is an
abelian algebra of semisimple adjoint actions
equal to its own centraliser, hence a Cartan
after complexification. Here isotropy acts by
skew matrices for a positive metric on $W$
and the adjoint action is a quotient of its
symmetric square. In particular any simple
ideal has its full compact Cartan directions
lifted into $\mathfrak h$ by adding multiples
of $u$ alone, by \eqn{HA41}.

If $\mathfrak s$ is noncompact simple, use
$W=W_s\oplus W_0$ in \eqn{CC6}. The compact Cartan
weights on $W_s$ omit zero by \stepref{CC6}. Suppose
$W_0\ne0$. The spin module at $o$ would contain
a zero weight for the lifted Cartan since
$M_u=0$. All its weights then lie in the root
lattice of $\mathfrak s$. Indeed they are
half signed sums of tangent plane weights,
and differences of such sums are integer
combinations of tangent weights. These
are roots or zero since the tangent module
is the adjoint quotient by $\mathfrak h$.
Both the tangent and spin actions use the
same infinitesimal isotropy sign.

A nonzero representation with weights in the
root lattice contains weight zero. Otherwise
take a weight $\nu$ of least norm and express
it as a sum of as few roots as possible.
No two summands have negative inner product,
since they would be opposite or their sum
would be a root by the root string through
one of them. Hence $\nu$ pairs with the
coroot of any summand $\alpha$ by at least
two, and lowering gives the shorter weight
$\nu-\alpha$. This proves $W_0=0$.

Now there cannot be a splitting as fields
as in \rstep{CC24}{CC25}. The summand with a single
central ray would be killed by the squares
of both summands, hence by all of $\mathfrak g$.
Thus \stepref{CC6} gives $N=18,20,22$. The exclusions
of \rstep{CC11}{CC14} and \rstep{HA16}{HA22} apply. For clarity
their unsplit noncompact arguments required
only reductivity, bounded isotropy, these
counts, $W=W_s$ and no splitting. In particular
\rstep{HA16}{HA19} exclude every nonzero central action
under these assumptions, irrespective of
whether the zero-action $u$ already exists.
This proves compact type.

\claim{HA38}{The translation ideal in the nonreductive case}

We include all central directions in the argument. Assume $\mathfrak g$
nonreductive. Let $\mathfrak n$ be its
nilradical and $\mathfrak b=[\mathfrak g,\mathfrak n]$.
By \stepref{CC5} and the triangularisation in \stepref{CC9},
$\mathfrak b$ is a noncentral ideal of
$\mathfrak g$ acting nilpotently on $W$.
It contains $u$ because a nonzero double
adjoint of a noncentral member of $\mathfrak n$
is central and has zero $P$ component.
Similarly $[\mathfrak b,\mathfrak b]\subset\R u$.
Every member of $\mathfrak b$ commuting with
$\mathfrak b$ has square-zero adjoint, hence is
central by \stepref{CC5} and a multiple of $u$ by \eqn{HA41}.
Evaluation is injective on $\mathfrak b$,
since a member of the isotropy here would
act both skewly and nilpotently, hence by
zero, making it central by \eqn{CC1}.

Let $E\subset V\ominus P$ be its spatial
image and $X_x\in\mathfrak b$ the unique
lift of $x\in E$ with zero time value.
Write $\ell(K)=-g(u,K_o)$. By the two
Killing equations and commutation with $u$,
\[
  \ell([K,K'])=-2(T K_o,K'_o),\qquad
            [X_x,X_y]=-2(Tx,y)u .                             \tag{105}\label{eq:HA42}
\]
The latter form on $E$ is nondegenerate by
the centre calculation. Thus $\dim E$ is
positive and even, and $T$ is injective on
$E$. We must still prove $TE\subset E$.

On $W$, the $M_X$ for $X\in\mathfrak b$
commute since $M_u=0$. Each squares to zero
by the degree-two norm argument of \stepref{CC9},
so every product of two vanishes. Put
$L=\mathfrak b W$. Then $[L,L]\subset\R u$.
Indeed $[M_Xs,M_Ys']=[X,[s,M_Ys']]$ belongs
to $\mathfrak b$ for $X,Y$ there and commutes
with $\mathfrak b$ by the vanishing products.
Decompose $W=L\oplus B$ orthogonally in the
metric of $u$. With $U_z=\Gamma(u)\Gamma(z)$
we get from \eqn{CC10} and these bracket identities
\[
 \begin{gathered}
   M_{X_x} L=0,\qquad M_{X_x}|_B=-2\Pi_L U_{Tx}|_B,\\
       \Pi_B U_{Tx}|_B=0,\qquad \Pi_L U_{Tx}|_L=0 .             \tag{106}\label{eq:HA43}
 \end{gathered}
\]
For any $x$ with $z=Tx$ unit, take $s=a+b$
on the null ray $u+z$, $a\in L$, $b\in B$.
Thus $U_zs=s$, giving $a=\Pi_L U_zb$ and
$b=\Pi_B U_z a$. Since $U_z$ is orthogonal,
the two inequalities on norms are equalities.
Normalise $|a|=|b|=1$. Then $b=U_z a$ and
\[
        [a,b]=-[X_x,[b,b]]/4\in\mathfrak b,\qquad
                          [a,b]_o=z .
\]
The value follows from $(a,b)=0$ and
$(U_y a,U_z a)=(y,z)$. Hence $TE=E$.
Only the saturation of the null rays and
the actual odd bracket justify this step.

\claim{HA39}{Skew action, compact type and a local product}

Write $\mathfrak g_0$ for the currents with
zero $E$ component of their value, in the
nonreductive case of \stepref{HA38}. For every current
$K$ write
\[
       [K,X_x]=X_{\rho(K)x}-2(TK_o,x)u
\]
using $\rho$ here for the quotient action
on $E$. Since $TE=E$, the normaliser of
the linear section $X(E)$ is precisely
$\mathfrak g_0$. Hence $\mathfrak g_0$
is a subalgebra containing $u,P,\mathfrak h$
and $\mathfrak g=\mathfrak g_0\oplus X(E)$
as vector spaces.

We need skewness for the actual metric on
$E$. At any unit $v\in V$ choose two current
squares $K_\pm$ with values $u\pm v$. Each is
causal on a neighbourhood with squared norm
zero at $o$. Thus $\nabla_{u\pm v}K_\pm=0$
there by skewness, and $\nabla_u K_\pm=\pm Tv$.
Consequently $Y_v=(K_+-K_-)/2$ satisfies
\[
      (Y_v)_o=v,\quad \nabla_vY_v=0,\quad
          g([Y_v,K]_o,v)=0\quad(K\in\mathfrak g).              \tag{107}\label{eq:HA44}
\]
Here the last equality uses skewness of
both derivatives. Scale to arbitrary $v$.
For $v=x+w$, $x\in E$, $w\in V\ominus E$,
write $Y_v=X_x+K_w+D$ with a fixed lift of
$w$ and $D$ in isotropy. Pair against $K=X_x$
in \eqn{HA44}. Isotropy acts skewly on $E$
by the equivariant spatial evaluation of
$\mathfrak b$. Thus $(\rho(K_w)x,x)=0$ for
every $x$, proving skewness. The action
also preserves the bracket of \eqn{HA42}, so
commutes with $T|_E$.

The intersection $\mathfrak n\cap\mathfrak g_0$
is exactly the centre of $\mathfrak g$.
Indeed it commutes with $\mathfrak b$ by
$[\mathfrak n,\mathfrak n]\subset\R u$
and preservation of $X(E)$, hence has
square-zero adjoint. If $\mathfrak r_0$
is the radical of $\mathfrak g_0$, then
$\mathfrak r_0+\mathfrak b$ is a solvable
ideal of $\mathfrak g$. Thus by \stepref{CC5} and \eqn{HA41},
\[
             [\mathfrak r_0,\mathfrak g_0]
                  \subset \mathfrak n\cap\mathfrak g_0
                             \cap[\mathfrak g,\mathfrak g]
                  \subset\R u .
\]
For any member of $\mathfrak r_0$ the adjoint
exponential acts affinely in its parameter
on $\mathfrak g_0$ and preserves $X(E)$.
Its time evaluation on every square is thus
affine and nonnegative on the real line.
It is constant, so spanning kills the
central commutator. This proves reductivity
of $\mathfrak g_0$.

A noncompact simple ideal $\mathfrak s$ of
$\mathfrak g_0$ must act trivially on $E$ by
skewness. It is thus an ideal of $\mathfrak g$
with a commuting complementary ideal. Apply
the proof of \eqn{CC6}, which needs only this
decomposition. The action on $L$ is skew
since $[L,L]\subset\R u$, hence trivial.
Commutation then gives
$\mathfrak b W_s=\mathfrak b\,\mathfrak s W=0$.
So the squares of $W_s$ commute with
$\mathfrak b$ and have no $E$ component
by \eqn{HA42}. The trivial sector $W_0$ must
supply every $E$ component by \eqn{CC6} and
spanning. Since $\dim E\ge2$ its squares
cannot lie on one ray. \rstep{CC24}{CC25} then give
a central ray for $W_s$, impossible by the
square of nonzero hyperbolic weight in \stepref{CC6}.
Thus $\mathfrak g_0$ is of compact type.

In the reductive case put $E=0$,
$\mathfrak g_0=\mathfrak g$, of compact
type by \stepref{HA37}. In both cases take the local
Riemannian quotient by the central unit
time. The projected fields are Killing and
the only ones lost are multiples of $u$,
since $f u$ Killing forces $df=0$. On the
quotient the fields $X(E)$ are commuting
translations. A local $\mathfrak g_0$ orbit
through the base point stays perpendicular
to those fields, whose Gram matrix there
is constant, by the orthogonal action and
invariance of the section just proved.
Translate the orbit along $E$. These
commuting isometries give local product
coordinates with a flat $E$ factor. The
parallel central fields $P$ split off
likewise. Equivalently their duals are
closed, and they commute with all projected
fields. Write $H$ for the remaining tangent
factor and its local homogeneous orbit.
We have
\[
         V=E\oplus P\oplus H,\qquad
                     \text{base locally } E\times P\times H .
                                                               \tag{108}\label{eq:HA45}
\]
The two-form of $T$ on the base has no mixed
components, by $TE=E$, $TP=0$ and invariance.
It is constant on $E$ because $\rho$ commutes
with $T|_E$ and the translation fields preserve
the two-form. The orbit arguments are local.
In particular no smooth global quotient by a
time circle is required.

\claim{HA40}{Scalar curvature of the base from the Einstein equation}

For horizontal lifts of base fields $v,w$ the
horizontal connection is the base connection
and the vertical addition is $(Tv,w)u$, by
metric compatibility. Also $\nabla_u v=Tv$
since the lifts commute with $u$.
Thus the horizontal sectional numerator
gains $3(Tv,w)^2$ over the base value.
Indeed in $g(R(v,w)w,v)$ the second derivative
in order $w,v$ contributes one such square
after subtraction, and the vertical bracket
$2(Tv,w)u$ contributes two. The timelike numerator
$g(R(v,u)u,v)$ equals $|Tv|^2$. Contracting
with the metric signs and using \eqn{HA1} gives
\[
 \begin{split}
       {\rm Scal}_H={\rm Scal}_{\rm base}
          &={\rm Scal}_{11}-\|T\|_{\rm Frob}^2\\
          &= |F|^2/6-{\rm Ric}(u,u)
           =-\tfrac12|\iota_u F|^2 .
 \end{split}                                                    \tag{109}\label{eq:HA46}
\]
In particular even a nonzero magnetic field
leaves no positive scalar curvature available.
A homogeneous metric of compact type alone
would not justify a positive lower sign.
The next step uses the actual cone of squares.

\par\needspace{10\baselineskip}
\section{The curvature of the remaining homogeneous factor}\label{sec:triangles}
The field equations impose a sign on the scalar curvature of the base. To obtain the opposite bound we use the existence of a spinor square along every null ray. Homogeneity alone would give too little information.

\claim{HA41}{A compact homogeneous factor and its root triangles}

The argument
does not require a list of homogeneous metrics
with homogeneous geodesics. Let $\mathfrak i$
be the kernel on $H$ of the transitive action
of $\mathfrak g_0$ on the last factor of \eqn{HA45}.
One can use the complementary orbit modulo $P$.
The centre of $\mathfrak g_0$ lies in
$\mathfrak i$, since it commutes with
$\mathfrak h$, has value in $\R u+P$, and
therefore projects to zero at a point while
commuting with a transitive algebra.
Take a positive adjoint-invariant form on
$\mathfrak g_0$ and the complementary ideal
$\mathfrak k$ to $\mathfrak i$. This is compact
semisimple with isotropy $\mathfrak l$ equal
to the projection of $\mathfrak h$. Indeed
a lift of an isotropy element in $\mathfrak g_0$
has value in $\R u+P$, which can be subtracted
by the central fields in $\mathfrak i$.

Write $Q$ for minus the Killing form on
$\mathfrak k$, $\mathfrak m$ for the
$Q$-orthogonal complement to $\mathfrak l$,
and identify $\mathfrak m$ with $H$ by
evaluation in the last factor. Then
\[
                 (X,Y)=Q(DX,Y)\qquad(X,Y\in\mathfrak m)
\]
for $D$ positive symmetric and commuting
with $\mathfrak l$. The isotropy contains
an element acting invertibly on $\mathfrak m$
by \stepref{HA36}, since the action preserves the
splitting of \eqn{HA45}. A maximal torus algebra
of $\mathfrak l$ containing that element is
therefore maximal in $\mathfrak k$. Any extra
commuting direction would project to a nonzero
vector in the kernel. Thus $\mathfrak m$
is a sum of real root planes. Denote their
roots as tangent, the others as isotropy
roots. On each tangent plane $D$ acts by
a scalar $\lambda_\alpha=\lambda_{-\alpha}>0$.
Two tangent roots whose difference or sum is
an isotropy root have equal coefficients, by
the nonzero root bracket and commutation of
$D$ with $\mathfrak l$.

For every $X\in\mathfrak m$ some $A\in\mathfrak l$
satisfies
\[
                            [X+A,DX]=0 .                        \tag{110}\label{eq:HA47}
\]
In \eqn{HA44} take $v$ the tangent of $X$, so
$Y_v\in\mathfrak g_0$ and its component in
$\mathfrak k$ is $X+A$. Pair with all
$K\in\mathfrak k$. The resulting equation
$Q([X+A,K],DX)=0$ proves \eqn{HA47}. This
derivation is valid also when $E=0$.

Consider three tangent roots
$\alpha,\beta,\gamma=\alpha+\beta$. For
$X$ the sum of nonzero real elements of
the first two planes, $[X,DX]$ has nonzero
$\gamma$ component if the two scales differ.
The compensator $[A,DX]$ could then use
only the roots $\beta,\alpha,2\alpha+\beta,
\alpha+2\beta$, the first two unavailable.
Thus
\[
 \lambda_\alpha=\lambda_\beta
   \quad\text{unless }2\alpha+\beta\text{ or }\alpha+2\beta
                  \text{ is an isotropy root}.                \tag{111}\label{eq:HA48}
\]
Permute members with signs so as to retain
a root sum. In simply laced factors all
scales agree by length. If the two squared
lengths are $1,2$, three equal lengths give
the same conclusion, as the compensators
would have triple that squared length.
Two long roots cannot sum to a short root
by the integral Cartan pairing. In the
remaining case choose $\alpha,\beta$
short and orthogonal, $\gamma$ long.
Both compensators have squared length five.
So $\lambda_\alpha=\lambda_\beta$. For
$\gamma,-\alpha$ the only possible
compensator is $\delta=\beta-\alpha$.
Thus unequal scales require this second
long root to be in isotropy.

In $G_2$ use short roots $\pm r_i$ with
$r_1+r_2+r_3=0$ and long roots $\pm(r_i-r_j)$.
If all short planes are tangent, compare
$r_i,-r_j$. Either their sum is an isotropy
root, or \eqn{HA48} applies with no possible
compensator. In either case the scales
agree. Compare each tangent $r_i-r_j$
with $r_j$. The only possible compensator
is $-r_k$ which is tangent, giving equality
again. If two short planes are in isotropy
all are by closure, including the long ones.
If just $r_3$ is in isotropy, $r_1,r_2$
have equal coefficients since their sum
is in isotropy. The two $r_i-r_3$, $i=1,2$,
are tangent by closure and have those same
scales by isotropy. If the last long plane
is tangent the three long planes have equal
scales by length in \eqn{HA48}. This covers
all triangles.

\claim{HA42}{The exceptional ratio from the shifted cone}

We prove in the exceptional configuration
of \stepref{HA41} that
\[
           \lambda_\gamma\le 2\lambda_\alpha,\qquad
                        \lambda_\alpha=\lambda_\beta .         \tag{112}\label{eq:HA49}
\]
Let $\mathcal P\subset\mathfrak g^*$ consist
of functionals nonnegative on every real square.
It is a convex cone invariant under all
coadjoint exponentials by \eqn{CC5}. Extend
$\eta\in H^*$ by evaluation on the $H$
component at $o$. Then
\[
          \ell+\eta\in\mathcal P
             \quad\Longleftrightarrow\quad
                       |\eta|_{H^*}\le1 .                      \tag{113}\label{eq:HA50}
\]
Sufficiency uses causality. Necessity follows
by testing the opposite spatial direction
with a square on the corresponding null ray.
All $\ell+\eta$ vanish on $X(E)$, a condition
preserved by the $\mathfrak k$ action. Their
restriction to $\mathfrak i$ stays fixed
since the two ideals commute. Use $Q$ to
represent $\ell|_{\mathfrak k}$ by $b$.
It centralises $\mathfrak l$ by invariance
under $\mathfrak h$ and so lies in the
chosen Cartan. We cannot set $b=0$ by
identifying local base isotropy with fields
vanishing upstairs.

The four signed pairs of roots
$\alpha,\beta,\gamma,\delta$ and their
coroot plane give a compact simple
subalgebra of type $B_2=C_2$. Indeed the
root list is closed under sums that are
roots by the orthogonal short coordinates
and the length bound. Use its model
\[
 \mathfrak{sp}(2)=
 \left\{\begin{pmatrix}a&v\\-\bar v&d\end{pmatrix}:
       a,d\in{\rm Im}\,\mathbb H,\ v\in\mathbb H\right\},
       \qquad Q_0(A,B)=-{\rm Re}\,\tr(AB) .
\]
Use the two diagonal $i$-axes as Cartan.
The two $j,k$ planes in the diagonal are
the long planes by commutation, first
tangent and second in isotropy. The full
off-diagonal quaternion is the sum of
the two short planes. The restriction of
$Q$ is $cQ_0$ for $c>0$ by simplicity.
Represent restricted covectors by $Q_0$.
The time functional here is $\diag(i b_1,0)$
with $b_1$ real since it centralises the
second long plane. Its remaining Cartan
component outside this subalgebra commutes
with the subalgebra by orthogonality to the
coroots. It will therefore be unchanged.

For $\eta$ represented by
$Y=\left(\begin{smallmatrix}a&v\\-\bar v&0\end{smallmatrix}\right)$,
$a$ in the $j,k$ plane, extended by zero
on the orthogonal complement in $\mathfrak k$,
\eqn{HA50} becomes
\[
          \frac{|a|^2}{c\lambda_\gamma}
                      +\frac{2|v|^2}{c\lambda_\alpha}\le1 .    \tag{114}\label{eq:HA51}
\]
The factor two is from the trace on the
off-diagonal pair. Start at $a=j h$, $v=0$,
$h=\sqrt{c\lambda_\gamma}$. The shifted
matrix is conjugate to $\diag(iR,0)$ with
$R=\sqrt{b_1^2+h^2}$ by a unit quaternion.
Its orbit includes either sign in either
diagonal position. The matrix
\[
                \begin{pmatrix}i b_1&h/2\\-h/2&0\end{pmatrix}
\]
has eigenvalues $i(b_1\pm R)/2$. Their
absolute values sum to $R$. Thus its diagonal
form is in the convex hull of that orbit,
and so is the matrix itself by
$U(2)\subset Sp(2)$. All conjugations are
products of exponentials of this compact
algebra. They act on the full functional
with the other components unchanged as
just shown. Hence the resulting $\ell+\eta$
for $a=0,\ v=h/2$ is still in $\mathcal P$.
Equation \eqn{HA51} gives \eqn{HA49}.
This is where the exact size of the null-ray
section matters.

\claim{HA43}{There is no curved factor}

Let $e_i$ be a $Q$-orthonormal basis of
$\mathfrak m$ chosen in the individual
root planes with coefficients $\lambda_i$.
Complete it with a $Q$-orthonormal basis
$e_a$ of $\mathfrak l$. Use the alternating
tensor $f_{ijk}=Q([e_i,e_j],e_k)$ also
with isotropy indices. Then
\[
 \begin{split}
 {\rm Scal}_H={}&
       \sum_{i,j,a} f_{ija}^2/\lambda_j\\
 &+\sum_{i,j,k} f_{ijk}^2
        \left(\frac1{2\lambda_j}-
                   \frac{\lambda_k}{4\lambda_i\lambda_j}\right).
 \end{split}                                                    \tag{115}\label{eq:HA52}
\]
Here is a direct check. In a local group
model use $X_i=e_i/\sqrt{\lambda_i}$ and
$c_{ij}^k=f_{ijk}\sqrt{\lambda_k/(\lambda_i\lambda_j)}$
for tangent bracket coefficients. Passing
to the opposite algebra for the vector-field
convention changes no squared expression.
The metric torsion-free connection in the
moving frame has
\[
 \Gamma_{ij}^k=(c_{ij}^k-c_{jk}^i+c_{ki}^j)/2,\qquad
 R_{ij}=[\Gamma_i,\Gamma_j]
    -\Gamma_{[X_i,X_j]_{\mathfrak m}}
    -\ad([X_i,X_j]_{\mathfrak l})|_{\mathfrak m} .
\]
Indeed the connection form on the group
has these coefficients on tangent generators
and the isotropy action on vertical ones,
by metric skewness, torsion and equivariance.
The curvature formula follows on inserting
the left Maurer--Cartan equation.
The isotropy term contracts to the first
line of \eqn{HA52}. The rest contracts to
\[
 -\sum_{i,j,k}
     \big(\Gamma_{ij}^k\Gamma_{jk}^i+c_{ij}^k\Gamma_{kj}^i\big)
   =\sum_{i,j,k}
     \left(-\tfrac14(c_{ij}^k)^2+\tfrac12 c_{ij}^k c_{jk}^i\right),
\]
since $\Gamma_{ii}^k=0$ and the other
terms relabel cyclically. This gives \eqn{HA52}.

For a nonzero tangent coefficient the three
planes give a root triangle by the Cartan
pairing. Its six permutations contribute,
writing $x,y,z$ for the three metric scales,
\[
         \frac{f_{ijk}^2}{2xyz}
           (2xy+2yz+2zx-x^2-y^2-z^2).
\]
By \rstep{HA41}{HA42} we may order them so that
$x=y$ and $z\le2x$. The numerator in
parentheses is $z(4x-z)>0$. The isotropy
sum is positive whenever $H\ne0$, since
each real root plane brackets nontrivially
into its own coroot in the Cartan. By
\eqn{HA46} it follows that
\[
                     H=0,\qquad \iota_u F=0 .                 \tag{116}\label{eq:HA53}
\]

The spatial quotient is now flat and is
spanned by the translations from $E$ and
$P$. The two-form of $T$ and the horizontal
flux are constant in their Euclidean frame,
since they are basic for $u$ and invariant
under these lifted currents. In local time
coordinates the metric is $-\theta^2+g_V$
with $\theta=-u^\flat$, $\theta(u)=1$,
$d\theta(v,w)=-2(Tv,w)$. Put $T$ in
oriented plane form. A shift of the time
coordinate removes the closed difference
between $\theta$ and the one in \eqn{GD1} on
a small ball. This gives precisely the
hypotheses of \stepref{GD6}, which allows an arbitrary
constant spatial four-form. The simultaneous
diagonalisation in \rstep{GD6}{GD9} and the discrete
argument \rstep{GD1}{GD5} are still necessary.

\sub{Why the current bound is needed}

The following example explains why the current bound is needed. In the $Sp(2)$ model use as
isotropy both Cartan axes and the second
long plane. Take the metric $xQ_0$ on
off-diagonal entries and $zQ_0$ on the
first long plane for arbitrary $x,z>0$.
This is invariant under the isotropy by
the matrix brackets. Use
$X=\left(\begin{smallmatrix}a&v\\-\bar v&0\end{smallmatrix}\right)$
as in \stepref{HA42}. Equation \eqn{HA47} holds at every
ratio. Indeed when $v\ne0$ take $A$ to have
only the lower diagonal entry
$(1-z/x)v^{-1}a v$, and when $v=0$
take $A=0$.

For this metric the scalar is
\[
                    8/z+24/x-2z/x^2 .
\]
To see the normalisation directly take
$Q_0$-unit diagonal axes and off-diagonal
entries $1,i,j,k$ divided by $\sqrt2$.
The first long bracket has magnitude two
in its Cartan direction, contributing $8/z$
from the two orderings. Each of the twelve
ordered distinct short pairs brackets to a
unit lower diagonal direction and four also
to the upper Cartan, contributing $16/x$.
The two upper long axes each permute the
four short basis vectors up to sign in
two pairs. Thus there are four unordered
tangent triples of absolute coefficient one,
giving $8/x-2z/x^2$ by \eqn{HA52}. Using $Q_0$
in place of minus the Killing form is harmless
since both are invariant. At $x=1,\ z=16$
the scalar is $-15/2$. Homogeneous geodesics
alone leave this possibility open. It fails
the convex bound by the factor eight in
the squared norm. Even $x=1,\ z=9/4$ fails
that bound while having positive scalar.

For a separate algebraic check of the shifted
orbit calculation in \stepref{HA42}, take $A_0,B_0>0$
with $A_0^2+B_0^2=1$, $b_1/R=A_0^2-B_0^2$
and $h/R=2A_0 B_0$, possible as $h>0$.
Rotate $\diag(iR,0)$ and $\diag(0,-iR)$ by
the same real rotation with first column
$(A_0,B_0)^t$. Use convex weights $A_0^2,B_0^2$
on the two outputs. Their combination has
diagonal $i b_1,0$ and off-diagonal entries
$i h/2$, giving exactly the same horizontal
test. No cancellation of a time shift by
averaging its two signs is used here.

The local calculation \texttt{half\_curvature.py}
performs the quaternion matrix brackets and
the connection contraction before cyclic
relabelling, over the rationals in an unnormalised
basis. It tests five ratios and five shifts
per ratio. \texttt{HalfBase.lean} checks the
convex combination, the six ordered curvature
terms after clearing $4xyz$, the exceptional
numerator and the signed scalar contraction.
These are checks on individual algebraic steps.
They assume the reduction to this system.

\par\needspace{10\baselineskip}
\section{The diagonal G\"odel metrics and their spinors}\label{sec:godel}
We solve the diagonal problem first. In the next section we prove that a change of spatial frame brings the more general constant magnetic field to this form.

\claim{GD1}{The diagonal list above half supersymmetry}

Consider the diagonal ansatz of
\href{https://arxiv.org/pdf/hep-th/0301206}{Harmark and Takayanagi},
equations (2.19)--(2.20), with constant
real coefficients. Their section 2.6
raises the uniqueness and upper-count
question for five nonzero rates, just
after (2.80). We obtain the following
classification without a search
bound on the real coefficients or a prior
ansatz on the spinors.

Write
\[
 \begin{split}
 g&=-\theta^2+\sum_{i=1}^5(dx_i^2+dy_i^2),\qquad
    \theta=dt+\sum_i c_i(x_i\,dy_i-y_i\,dx_i),\\
 F&=\sum_{i<j} a_{ij}\omega_i\wedge\omega_j,\qquad
                  \omega_i=dx_i\wedge dy_i .
 \end{split}                                                 \tag{117}\label{eq:GD1}
\]
Use the flux sign in \stepref{TC1}, and
$d{*}F+F\wedge F/2=0$ with the orientation
$\theta$ followed by the ten spatial
coordinates in plane order. Use the
Clifford sign below in this section.
Extend $a$ symmetrically with zero diagonal.
In addition to the flux-free flat case,
up to permutations of the five planes,
simultaneous sign flips of two axes in
different planes and an overall nonzero
real scale, the solutions with $N>16$
are as follows. Use the pair order
$12,13,14,15,23,24,25,34,35,45$.
\[
\begin{array}{c|c|c|c}
  & c & a & N\\\hline
 G_5 &(1,1,0,0,0)& (0,-2,-2,-2,-2,-2,-2,0,0,0)&20\\
 G_9 &(1,1,1,-1,0)&(4,0,0,-2,0,0,-2,4,-2,2)&20\\
 G_{11}&(2,1,1,1,1)&(-6,2,2,2,0,0,0,4,4,4)&18
\end{array}                                                     \tag{118}\label{eq:GD2}
\]
The subscript on $G$ gives the dimension of the rotating spacetime before adjoining the flat directions. The examples are
known, in their equations (2.44), (2.59)
with $s=-1$, and (2.80). We ask whether these families exhaust the possibilities. A common
scale here classifies rays of coefficients
and need not be an isometry. In particular
there is just one ray with all five rates
nonzero. No conclusion about other
G\"odel-type backgrounds, electric
flux, global identifications or T-duality
classes is assumed.

\claim{GD2}{Spin equation with no assumed coordinate dependence}

Take the orthonormal frame dual to
$\theta,dx_i,dy_i$. Denote its time vector
by $t_0$. For constant spatial frame
combinations $X,Y$ let $T$ send the
first axis in each plane to $-c_i$
times the second, extended by skewness.
The only brackets are
$[X,Y]=2(TX,Y)t_0$.
The Koszul formula gives
\[
 \nabla_XY=(TX,Y)t_0,\qquad
 \nabla_Xt_0=\nabla_{t_0}X=TX,\qquad
 \nabla_{t_0}t_0=0.
\]
Consequently the spinor equation in
the moving frame has constant matrices
\[
 \begin{gathered}
 t_0 s=D s,\quad Xs=M_Xs,\qquad
 D=B-C_0,\quad M_X=\beta_X-J\Gamma(TX)/2,\\
 B=-J\Gamma(F)/12,\qquad C_0=\rho(T).
 \end{gathered}
\]
These are ordinary derivatives of the
component functions. If $c=0$ then the
Einstein equation forces $F=0$.
Otherwise $D$ vanishes on the space $W$
of actual spinor values. Indeed $D,M_X$
preserve that space. In this frame a
left translation of the local two-step
group preserves the coframe, the flux
and the equations. Alternatively any
basis of solutions can be transported
by such translations to identify their
evaluation spaces at nearby points.
Thus $W$ is the same constant subspace
and derivatives take values in it.
The commutators on $W$ satisfy
\[
       [D,M_X]=0,\qquad
       [M_Y,M_X]=2(TX,Y)D .
\]
Since $D$ is skew, restrict the second
relation to each complex eigenspace of
$D$ and take the trace for $(TX,Y)\ne0$.
Every eigenvalue is zero. This argument
also rules out any missing time-dependent
Killing spinors in this ansatz.

Complexify the real spin module.
In each plane with axes $a,b$ in that
order choose signs $s_j$ by
$\Gamma(b)\Gamma(a)=i s_j$ on a weight
line. Put $p(s)=\prod_j s_j$, with $J$
acting by $i p(s)$, so
$J=-\Gamma_1\cdots\Gamma_{10}$.
The generators square to the specified
metric. The spin signs label 32 lines and
complex conjugation takes $s$ to $-s$.
The five plane rotations preserve \eqn{GD1},
so $W_{\mathbb C}$ is a sum of these
lines. Equivalently all the spin
matrices and equations transform
equivariantly under the independent
spatial two-plane rotations. Define
\[
   w_s=-\tfrac12 c\cdot s,\qquad
   b_s=\frac{p(s)}{12}\sum_{i<j} a_{ij}s_i s_j,
     \qquad h_s=w_s-b_s .
\]
The operators $C_0,B,D$ act respectively
by $i w_s,i b_s,-i h_s$. Every occupied
line has $h_s=0$. In the $j$-th plane
$\Gamma(X)$ flips sign $j$. The spatial
matrix acts on that line by
$M_X=m_j(s)\Gamma(X)$, where
\[
           m_j(s)=\tfrac12 p(s)
                     (-c_j s_j-b_s-3 b_{s^{(j)}}) .           \tag{119}\label{eq:GD3}
\]
This follows from the magnetic formula
$\beta_X=-J(\Gamma_X B+3 B\Gamma_X)/2$
and $\Gamma(b)s=-i s_j\Gamma(a)s$
with the sign notation for a spinor line.
Thus a nonzero transition must land in
$W$. Two reverse transitions cannot
both be nonzero, as the commutator for
the two axes in one plane is zero on $W$,
while the Clifford product is invertible.

\claim{GD3}{The missing signs and the eigenvalue minus two}

Use the sixteen classes modulo simultaneous
sign reversal, represented by $p(s)=1$.
Join classes differing by a single flip
before taking classes, hence by four signs
in these representatives. This is the folded
five-cube, also called the Clebsch graph.
It is five-regular. A vertex plus its
neighbours meets another such set in at
most two vertices. Indeed two adjacent
vertices have no common neighbour, and two
nonadjacent ones have exactly two. The
five step vectors in the binary quotient
have just one relation, the sum of all five.

At most seven vertices are absent from
$W$ since $N>16$. For an occupied $s$
and an absent neighbour $s^{(j)}$,
equation \eqn{GD3} must vanish. Since
$w_{s^{(j)}}=w_s+c_j s_j$, it gives
$b_{s^{(j)}}=-w_{s^{(j)}}/3$.
Thus except for at most one absent
vertex, every absent vertex has
$h_s=4w_s/3$. Indeed a vertex failing
to have an occupied neighbour would
need its whole closed neighbourhood
among the missing vertices, and two such
neighbourhoods have union of size at least ten.

For the last possible exception use
\[
       \sum h_s w_s=\sum w_s^2=\tfrac34\sum h_s^2,            \tag{120}\label{eq:GD4}
\]
where sums are on the sixteen classes.
The first equality follows by orthogonality
of the single sign and sign-pair columns.
The second is the Einstein norm relation
\eqn{TC5} in the magnetic case. All other
vertices contribute zero to
$\sum h_s(w_s-3h_s/4)$ individually.
It follows that for \emph{every} vertex
$h_s=0$ or $h_s=4w_s/3$. This identifies
the nonzero support $I$ of $h$ without
assuming that $W$ exhausts $\ker D$.

Let $S$ be the matrix of sixteen sign
rows. Then
\[
              \sum h_s=0,\quad S S^t h=16w,\qquad
                S S^t=\mathbf1\mathbf1^t+4I_{16}-4G ,        \tag{121}\label{eq:GD5}
\]
where $G$ is adjacency. Thus on the
induced subgraph on $I$,
\[
                       G_I h_I=-2 h_I,\qquad
                            \sum_I h_s=0 .                    \tag{122}\label{eq:GD6}
\]
All these entries are nonzero,
$1\le |I|\le7$, and the vector fixes
$w,b$ everywhere by \eqn{GD5}. In turn
$w$ and $b$ determine the rotation
and flux coefficients by the orthogonal
columns. We now solve the small graph
problem directly.

\claim{GD4}{The four possible support graphs}

Scale the positive components of $h_I$
to $x_i>0$ with sum one and the negative
ones to $-y_j$ with $\sum y_j=1$.
After reversal let their counts satisfy
$p\le q$, so $p\le3$. Each vertex
satisfies
\[
   \sum_{\text{opposite neighbours}}\!\!\! |h|
       = 2|h_{\rm vertex}|+
             \sum_{\text{same neighbours}}\!\!\! |h| .
\]
Thus every magnitude is at most $1/2$,
so $p\ge2$. Summing over the positives
shows that the $y$-weighted average number
of positive neighbours is at least two.
If $p=2$, all negatives must meet both
positives. There are at most two common
neighbours, giving the square and equal
magnitudes.

Let $p=3$. There is no edge within
the positive side. Such an edge would
make the above average strictly larger
than two and simultaneously preclude
any negative from having three positive
neighbours by absence of triangles.
Call a negative a single, double or triple
according to the number of positive
neighbours. Every vertex has at least
one opposite neighbour by the equation.

Without a triple, every negative is
a double by the average. Two doubles
share a positive, hence they cannot
be adjacent. If $t_i$ doubles omit
positive $i$, their individual weight
is $(1-x_i)/2$. Thus
$2x_i=1-t_i(1-x_i)/2$. As $0<x_i\le1/2$,
$t_i\le1$. Hence $q=3$, each positive
is omitted once, and the graph is a
six-cycle with uniform magnitudes.

A triple has no negative neighbour
since it shares a positive with each
of them. It has weight $1/2$ and is
unique since $q\ge3$. Suppose some
double of weight $y$ omits $k$. By
adding the positive equations of the
other two, $2(1-x_k)\ge1+2y$.
The equation of the double gives
$1-x_k\le 2y+(1/2-y)$. Both must be
equalities. Thus every remaining negative
besides the triple and double is a
single at $k$, adjacent to the double
and to no other negative. If only one
such single exists, its equation gives
$x_k=2(1/2-y)+y=1-y$, contrary to
$x_k=1/2-y$. If there are two, their
equations give $x_k=1/2$ since the
singles have equal weights, again
impossible. There are therefore no
doubles.

For $q=3$ the two singles are on the
same positive. Indeed they cannot be
adjacent since then the sum of their
equations would require the two
positive weights to sum to $3/2$.
When not adjacent their two positive
neighbours counted with multiplicity
have weights summing to one, so must
coincide. This gives two adjacent
degree-three vertices, each with two
leaves. The centres have magnitude
$1/2$ and the leaves $1/4$.

For $q=4$ consider the three singles.
If their neighbours are distinct,
summing the single equations forces
no internal negative edge. Each single
then has half its positive neighbour's
weight and the positive equation forces
all $x_i=1/3$. This is a three-armed tree
with every arm of length two.
If all singles meet the same positive,
that positive has magnitude $1/2$,
each single would have magnitude $1/4$,
and their sum would exceed $1/2$.
Finally take two singles at $i$ and
one of weight $y$ at $j$. Let $r$ be
the number of edges from the last
single to the two at $i$. The positive
equations give $2x_i=1-y$ and
$2x_j=1/2+y$. Summing the two equations
of the singles at $i$ gives
$2x_i=1-2y+ry$, so $r=1$.
If the adjacent single has weight $z$,
then $2y+z=x_j$ and $2z+y=x_i$,
forcing $y=0$, a contradiction.

Each graph embeds in the folded cube
in just one way up to translation and
permutation of step labels. For the
square this is immediate. The six-cycle
uses every step an even number of times
by the sole relation and even length.
An induced cycle cannot have three
successive steps of the form $aba$,
since that would give a chord. Thus
the pattern is $abcabc$, with three
distinct steps. In the two-centre tree
the two pairs of leaf labels cannot
repeat across the two centres, again
by absence of chords. In the three-arm
tree, the outer label of each arm
cannot coincide with any inner label.
Two different outer labels would make
the endpoints differ by four distinct
steps, equal to one step, another chord.
So the outer label is common to all
three. These descriptions also give
existence. Translations are the even
sign changes and permutations are the
spatial plane permutations. The four
graphs are the affine Dynkin diagrams
$\widetilde A_3,\widetilde A_5,
\widetilde D_5,\widetilde E_6$.
Here the labels just describe the
graphs. The proof does not assume an
affine Lie symmetry of the spacetime.

\claim{GD5}{Eliminating the square and checking the other three rays}

Two neighbouring occupied vertices
cannot both have $w\ne0$. Indeed \eqn{GD3}
on such a pair gives transition
coefficients of magnitudes
$2|w_{s^{(j)}}|$ and $2|w_s|$,
contrary to the same-plane commutator.
For a square the inferred rate vector
has three equal nonzero magnitudes
and two zero rates. To see this take
one positive vertex to all plus, the
two negative neighbours reached by
steps one and two and the remaining
positive at their sum. In $S^t h$ the
first two coordinates cancel and the
last three agree. Thus $w$ vanishes
nowhere. The complementary twelve
vertices cannot accommodate nine
independent vertices. In fact an
independent set in any regular graph
of positive degree has size at most
half by counting outgoing edges.
This disposes of the square even if
the actual spin space is smaller than
$\ker D$.

For \eqn{GD2} compute $w,b$ on signs by
their displayed formulas. The following
table gives the checks. Here $d$ lists
degrees on the nonzero $h$ support and
$r_i$ counts sign lines in the kernel
of $D$ whose $i$ flip is also in it,
using all 32 signs.
\[
 \begin{array}{c|c|c|c}
     &d&(r_1,\ldots,r_5)&\dim\ker D\\\hline
  G_5 &(2,2,2,2,2,2)&(8,8,16,16,16)&20\\
  G_9 &(1,1,1,1,3,3)&(12,12,12,12,12)&20\\
  G_{11}&(1,1,1,2,2,2,3)&(4,16,8,8,8)&18
 \end{array}
\]
In each row $m_j(s)\ne0$ on a kernel
line implies its target is in the
kernel, with $m_i(s^{(j)})=0$ for every
$i$. Hence every product of two spatial
matrices vanishes on the kernel. The
explicit solution
\[
        s(x,y)=\left(1+\sum_j
             (x_j M_{a_j}+y_j M_{b_j})\right)s(0)
\]
is independent of time and solves all
equations there. Conversely \stepref{GD2}'s
trace calculation forced zero time
derivative. Complexification counts the
real spinors since the full equations
are real. This proves the counts with no
inference from just an instantaneous
kernel.

The spacetime equations reduce to
\[
 \sum_{j\ne i} a_{ij}^2=4\left(c_i^2+\sum_j c_j^2\right),
 \qquad
   -2\sum_{j\ne i}a_{ij}c_j
        =a_{jk}a_{lm}+a_{jl}a_{km}+a_{jm}a_{kl},              \tag{123}\label{eq:GD7}
\]
where in the second right hand side
$j,k,l,m$ are the four indices besides $i$
in any order. The three partitions of these four indices each occur once. In $F\wedge F$ each occurs twice, and the factor $1/2$ in \eqn{HA1} removes exactly this multiplicity. The connection in \stepref{GD2} gives
${\rm Ric}_{00}=2\sum c_j^2$,
${\rm Ric}_{X X}=2c_i^2$ for either
unit plane axis, with mixed terms zero.
The four-form norm is $\sum_{i<j}a_{ij}^2$.
This gives the first equation and its
sum is consistent with the time component.
For the second,
${*}F=\theta\wedge{*}_{10}F$,
$d\theta=2\sum c_i\omega_i$ and
$F\wedge F/2$ pairs complementary
blades once each. Closure is automatic.
Substitution verifies \eqn{GD7} for the
three rows. Thus each of the three
surviving support orbits occurs.
By the forced ratios of the graph
eigenvector and \eqn{GD5}, each accounts
for just its stated ray.

\sub{Checking the graph count by enumeration}

The elementary script
\texttt{godel.py} evaluates
the formulas above, checks every
transition and both bosonic equations
and verifies the averaged-current
identity \eqn{TC7} on the diagonal. The
angular sum from the individual
spinors is $-c_i(N-2r_i)$, in agreement
with $T_i=-c_i$ and $H_{ii}=r_i/N$.
The sign change of the four-form alone
leaves the Einstein tensor unchanged
but gives zero stable spinor kernel in
all three controls. It need not preserve
the flux equation.

The second calculation there is independent
of the hand classification of the graph.
It loops over every nonempty support
of size at most seven containing vertex
zero after translation. For each support
use the five by five linear equations
$(S_I^t S_I-12I)c=0$ and
$\sum_{s\in I}s\cdot c=0$, rejecting
an identically zero entry on the support.
These are immediate from \eqn{GD4}--\eqn{GD5}.
Of 9,949 subsets, all full-support
kernels are one-dimensional. The
ten square cases fail the live adjacency
test, the other counts through zero
are $30,90,140$ in the order of \eqn{GD2}.
They are matched to the actual orbits
of those three examples and the flux
is independently reconstructed and
checked against \eqn{GD7}. The two arguments
share the same spinor reduction. Neither
is a check of its applicability to a
different, nondiagonal background.

\sub{Separate check directly from curvature}

In \texttt{real\_godel.py} the
only data imported from the sign enumeration
are the three rows \eqn{GD2}.
Use octonion left products in a real
$32$-component Clifford representation.
Compute the $55$ curvature blocks
$[D,M_X]$ and $[M_Y,M_X]-2(TX,Y)D$,
using matrices scaled by 24 throughout,
adjusting the second term accordingly.
Stack all blocks and bound the real nullity
from above by the nullity after reducing
these integral matrices modulo 65537.
No sign-line assumption and no central
trace obstruction is needed for this bound.
The upper bounds are $20,20,18$, and
all three vanish if only $F$ is reversed.
In each original row an independent
integral null basis for $D$ realises the
bound via the linear polynomial of \stepref{GD5},
as verified on the actual products with
all ten matrices. The same script checks the spatial spinor equation before restriction by retaining
the full residual term $-J\Gamma(x)D/2$,
and the individual diagonal of the
angular derivative, for each coordinate
electric and magnetic four-blade. Those
angular checks use sign projections. These
are checks of conventions and example
counts. They do not solve the general
nondiagonal problem.

\par\needspace{10\baselineskip}
\section{Reduction of an arbitrary constant magnetic four-form}\label{sec:nondiagonal}
The preceding count used a frame adapted to both tensors. We must now justify the existence of such a frame, even when the rotation has repeated or zero frequencies.

\claim{GD6}{A reduction to pure spinor planes}

Keep only the metric of \eqn{GD1}, with arbitrary
real rates. Take $F$ to be \emph{any} spatial
four-form with constant coefficients in the
displayed frame. Assume both bosonic field
equations and $N>16$. Then an orthogonal
rotation of spatial coordinates puts $T,F$
simultaneously in the form \eqn{GD1}.
Consequently \eqn{GD2} is exhaustive also in
this larger class, subject to the proof
below. This result is local. In particular
no quotient by a timelike circle is used.

Use the 32-component real spatial Clifford
module, $J=-\Gamma_1\cdots\Gamma_{10}$ as
in \stepref{GD2}. All projections will be orthogonal
for its ordinary positive spin metric.
The real space $W$ of spinor values at the
origin is constant in the moving frame
and is stable under $J$ because simultaneous
inversion of the ten coordinates preserves
the pair of fields and has lift $\pm J$.
We may assume $T\ne0$. Let
\[
 \begin{gathered}
       C=\rho(T),\qquad B=-J\Gamma(F)/12,\qquad
       D=B-C,\\
       A=4C+3D=C+3B,\qquad P=\Pi_W,\quad Q=I-P .
 \end{gathered}
\]
Here $C$ denotes a spin rotation. All
three skew operators $B,C,D$ commute
with $J$. By \stepref{GD2}, $DW=0$. Directly from
the magnetic formula there, without
diagonalising $F$, for every $v\in W$,
\[
   M_x v=-J A\Gamma(x)v/2,\qquad
   M_x W\subset W,\qquad [M_x,M_y]W=0 .                    \tag{124}\label{eq:GD8}
\]
In particular $A\Gamma(x)W\subset W$.
Define the exceptional subspace
\[
       Z=\big(\operatorname{span}_{x\in V}\Gamma(x)W\big)^\perp,
                 \qquad V=\mathbb R^{10}.
\]
By skewness, $A\,\operatorname{im}Q\subset Z$.
If $Z=0$, $A$ kills the missing spinors
and $D=-4C Q/3$. The next argument removes
the exceptional case, including the
possibility that $Z$ is inclined relative
to $\operatorname{im}Q$.

\sub{Two elementary facts on the chiral sixteen}

Use the complexification, with its positive
Hermitian metric, conjugation from the real
spin module, and complex bilinear extension
$(\, ,\,)_b$ of the real spin metric.
The two $J$-eigenspaces are interchanged
by conjugation and are paired perfectly
by $(\, ,\,)_b$. Real Clifford generators
are symmetric. Call a nonzero spinor
$z$ of one chirality pure when its
complex Clifford annihilator in $V_\mathbb C$
has dimension five.

We recall the exterior calculation in detail.
Write the complex Clifford module as
$\Lambda^*\mathbb C^5$ by diagonalising
five commuting plane rotations. Pair
the two axes in each plane into normalised
creation and annihilation operators.
Explicitly they are
$(\Gamma_a\pm i\Gamma_b)/2$ in suitable
order, with anticommutator one in a
matched pair, zero otherwise.
There is a single vacuum line killed
by all annihilators, by the joint sign
calculation of \stepref{GD2}. Products of the
creators on a unit vacuum are an
orthonormal basis, with each generator
changing one occupation. Even and odd
degrees give opposite chiralities.
Complex conjugation carries a basis
monomial to the complementary one up
to phase. Choose the initial ordering
so a specified chirality is the even
one. This is a choice of sign labels,
not a change of the spacetime orientation.

Every spinor of this chirality can be
put in the form
\[
                            z=c\,1+d\,e_{1234},\qquad c\ne0,
                                                               \tag{125}\label{eq:GD9}
\]
by compact spin rotations, allowing a phase
on the vacuum coordinate. In fact maximise
the absolute value of the vacuum coefficient.
It is not identically zero on the orbit
since rotations flipping even numbers
of signs reach every even monomial.
At a maximum every degree-two coefficient
is zero. For each pair of planes, two
real infinitesimal rotations carry the
vacuum into that pair with phases differing
by $i$, by the creation formulas. Taking
both derivatives of the squared overlap
proves the assertion. Finally unitary
rotations of the five axes send any
four-form to a multiple of $e_{1234}$
by duality. Such rotations are real
orthogonal transformations preserving
the complex structure, acting by exterior
powers up to the vacuum phase.

If $d\ne0$, the Clifford annihilator has
dimension one. The degree-one component
of $\Gamma(x)z$ forces the creation part
of $x$ to vanish, and only contraction by
the last axis can then kill the four-form.
Also $(z,\Gamma(x)z)_b$ is nonzero for
creation in that last axis, since the two
cross pairings agree by symmetry and are
nonzero. For $d=0$ the annihilator has
dimension five and all these pairings
are zero. Thus for a nonzero chiral spinor,
\[
 \begin{split}
 \dim_\mathbb C\Gamma(V_\mathbb C) z\le 7
 &\quad\Longleftrightarrow\quad z\text{ pure}\\
 &\quad\Longleftrightarrow\quad
                (z,\Gamma(x)z)_b=0\quad\text{for all }x .
 \end{split}                                                   \tag{126}\label{eq:GD10}
\]
In fact the image dimension is either
five or nine.

Second, any complex linear subspace $L$
in this chirality with all nonzero elements
pure can be put in a monomial basis by a
compact rotation. For $L\ne0$ take a unit
member to the vacuum. If $v\in L$ is
perpendicular to it, the polarised
quadrics \eqn{GD10} against the vacuum force
its four-form part to vanish, by testing
each creator. Thus $v$ is a two-form.
It must be decomposable. Indeed in the
equation $\Gamma(x)v=0$ the contraction
and exterior multiplication terms are
separate. A rank-four two-form has a
one-dimensional contraction kernel and
zero exterior multiplication kernel, as
seen on two independent coordinate pairs.
This is incompatible with purity.
A rank-two two-form is decomposable by
the elementary alternating normal form.

The corresponding two-planes of all such
$v$ meet pairwise by $v\wedge v'=0$.
They have a common line or are contained
in a common three-space. To see this take
two distinct members meeting in a line.
A third missing that line must lie in
their three-space, generated by its two
intersections there in the sense that
these intersections span the third plane.
Any plane outside the three-space could
meet both original planes only along
their common line and would miss the
third. If there are no distinct members,
take any common line. In the common-line
case a unitary basis starting with the
line makes the space of two-forms the
span of some $e_{1j}$. In the three-space
case use $\Lambda^2\mathbb C^3$ dual to
the vector space up to determinant to
choose an orthonormal basis making the
subspace coordinate. This proves the
monomial assertion and also $\dim L\le5$.

\claim{GD7}{The possible exceptional line cannot obstruct the reduction}

All of $P,Q,Z$ respect $J$. On each chirality
$\operatorname{im} Q$ has complex dimension
at most seven since $N$ is even and at
least eighteen. For $z$ in one chiral
component of $Z_\mathbb C$, every
$\Gamma(x)z$ lies in the opposite component
of $\operatorname{im} Q_\mathbb C$.
Thus every such nonzero $z$ is pure.
Two independent spinors here can be
put into the span of $1,e_{12}$ by the
second fact of \stepref{GD6}. Their combined
Clifford images would include all five
singletons and the three triples
$e_{12j}$ for $j>2$, giving at least
eight. Hence there is at most one
complex exceptional line per chirality.

Suppose one is present, and call its
unit vector $z$ in the even realisation.
Take $z=1$ in the above basis.
The conjugate exceptional line is the
top exterior degree, so the even part
of $\operatorname{im}Q$ contains all
of $\Lambda^4$. Because $A\,\operatorname{im}Q
\subset Z$ and $D=Q D Q$, we have
\[
                     C\Lambda^4\subset
                    \operatorname{im}Q+\mathbb C z
\]
on that chirality. Thus the degree-two
projection of $C\Lambda^4$ has rank at
most two. It is contraction by a bivector,
the double annihilation part of $C$.
A nonzero such contraction has rank
at least three. Choose coordinates with
nonzero $12$ coefficient. On
$e_{12ij}$, $3\le i<j\le5$, projection
onto $e_{ij}$ components is a nonzero
scalar times the identity on three
coordinates. Therefore $C$ has no such
part, and by skew Hermiticity also no
double creation part. In particular
$C z=i w z$ for $w$ real.

Use a Hermitian orthonormal eigenbasis
of $D$ on this chiral component of
$\operatorname{im}Q$. For a member
$q=\alpha z+q_\perp$ with $Dq=i d q$,
\[
           C q_\perp=-3i d q_\perp/4,\qquad
              A q=i(4w+3d)\alpha z .                         \tag{127}\label{eq:GD11}
\]
If two such members have different $d$,
their projections off $z$ are orthogonal
by the first identity, so their $\alpha$
coefficients cannot both be nonzero.
Thus all nonzero projections onto $z$
come from one value of $d$, if any.

The Einstein equation and orthogonality
of the rotation and magnetic grades give
\[
         \langle D,A\rangle_{\rm HS}
               =3\|B\|_{\rm HS}^2-\|C\|_{\rm HS}^2=0.
\]
Taking the trace on $\operatorname{im}Q$
by \eqn{GD11}, with the equal real trace
contribution from the conjugate sector,
gives $d(4w+3d)\sum|\alpha|^2=0$.
This proves $A Q=0$ unless the relevant
$d$ is zero. In the latter case $D z=0$
since all nonzero eigenspaces are
orthogonal to $z$. Also $A\Gamma(x)z=0$
for every spatial $x$. Indeed $\Gamma(x)z$
is in the opposite component of
$\operatorname{im}Q$ and perpendicular
to the conjugate line, and \eqn{GD11} in
that sector has the same coefficient
on every vector with nonzero projection.
The formula in \eqn{GD8} applies on all
of $\ker D$, by its algebraic derivation.
Thus the constant spinor $z$ solves the
complexified equations. It belongs to
$W_\mathbb C$, forcing all $\alpha=0$.
In every case we obtain
\[
           A Q=Q A=0,\qquad [C,Q]=0,\qquad
              D=-\tfrac43 C Q,\qquad A=4 C P .              \tag{128}\label{eq:GD12}
\]
The argument did not presume that all
instantaneous time kernels solve the
spatial equations.

\claim{GD8}{The rotating spinors have zero spatial Clifford compression}

Let $W_*=\operatorname{im} C|_W$, with
orthogonal projector $P_*$. Thus
$C P=C P_*$ and $W_*$ is $J$-stable.
For every spatial vector,
\[
                      P_*\Gamma(x)P_*=0.                    \tag{129}\label{eq:GD13}
\]
This is the central step. There are
two different arguments according to
the rotation frequency of the vector.

First, on $W$,
\[
           M_x=-2 J C P_*\Gamma(x),\qquad M_x W\subset W_* .
\]
Complexify. Let $x$ have $Tx=i t x$,
$t>0$, allowing all multiplicities of
the rate $t$. On $W_*$ take joint
eigenspaces of $J,C$ with eigenvalues
$i p,i\lambda$ for $p=\pm1$ and
$\lambda\ne0$. The compressed $\Gamma(x)$
sends each such space to the space with
labels $(-p,\lambda+t)$, by the
Clifford commutator. If the target is
absent its projection is zero. Denote
one such block by $B_0$. The reverse
block of the compressed $\Gamma(\bar x)$
is $B_0^*$. Both maps for $M$ are the
corresponding blocks times nonzero real
scalars, because $JC$ has nonzero scalar
eigenvalue on each of these spaces.

If a block is nonzero, take one with the
smallest source frequency $\lambda$.
There is then no nonzero lowering
map on that source. The commutativity
in \eqn{GD8} forces the lowering map after
the chosen raising map to be zero there.
This is a nonzero scalar times
$B_0^*B_0$, a contradiction. Conjugation
covers the negative frequencies.
This argument takes place on $W_*$
only. The action on $W\cap\ker C$ need
not be zero.

Second, for a real unit $x$ with $Tx=0$,
use the spatial Einstein equation. With
normalised Hilbert--Schmidt product
$\langle D_1,D_2\rangle
=\tr(D_1^tD_2)/32$ it gives
\[
 \begin{split}
 |\iota_x F|^2&=|F|^2/3,\qquad
                    \|C\|^2=3\|B\|^2=|F|^2/48,\\
 \langle B,\Gamma(x) B\Gamma(x)\rangle
     &=(2|\iota_x F|^2-|F|^2)/144 .
 \end{split}
\]
In fact $\operatorname{Ric}(x,x)=2|Tx|^2$
by the frame connection, and Clifford
conjugation reverses $J$ and flips the
four-blades containing $x$. The mixed
traces between $B$ and $C$ stay zero
since conjugation preserves the spatial
grades six and two. As $C$ commutes
with this $\Gamma(x)$, we obtain
\[
    \langle A,\Gamma(x) A\Gamma(x)\rangle
       = \|C\|^2+\frac{9}{144}
                  (2|\iota_x F|^2-|F|^2)=0 .
\]
By \eqn{GD12} this is sixteen times
$\|C P_*\Gamma(x)P_*\|^2$, using
$[C,\Gamma(x)]=0$ and $[C,P_*]=0$.
Invertibility on $W_*$ proves \eqn{GD13}
also for these directions. This use
of the full spatial Einstein equation
avoids a possible skew transport on
the zero-rate axes.

It follows that the even part $L$ of
$(W_*)_\mathbb C$ obeys the quadrics
\eqn{GD10}. Indeed the Hermitian pairing
of $\bar z\in(W_*)_\mathbb C$ with
$\Gamma(x)z$ vanishes by \eqn{GD13}.
Thus $L$ is a linear space of pure
spinors. As an additional consequence
$W=\ker D$. For if $v\in\ker D$, the
spatial $M_x v$ are in $W_*$ by the
same algebraic expression, and all
products $M_y M_x v$ vanish by \eqn{GD13}.
The linear polynomial in \stepref{GD5} solves the
equations with this value.

\claim{GD9}{Simultaneous rotation to the diagonal form}

By \stepref{GD6} take a frame where $L$ has a
monomial basis. Then $W_*$, including
the conjugate chirality, is preserved
by all five plane rotations of that
frame. Their lifts form a Cartan
subalgebra of $\mathfrak{spin}(10)$
inside the stabiliser algebra of $W_*$.
By \eqn{GD12} this compact stabiliser also
contains $C$ in its Lie algebra.
One may put $C$ in the same Cartan
subalgebra without changing $W_*$.
For a direct proof, take a rotation $H$
with distinct positive rates in the
five planes and maximise
$\langle k C k^{-1},H\rangle$ over
this compact stabiliser. At a maximum
the bracket $[k C k^{-1},H]$ is
perpendicular to the stabiliser algebra
by stationarity and lies in it by closure,
so the bracket is zero. The centraliser
in the full rotation algebra of a matrix
with these distinct rates is precisely
the five-plane Cartan, by preservation
of its ten distinct complex eigenlines.

In this frame
\[
                          B=-C/3+4C P_*/3 .
\]
In particular every plane rotation
commutes with $B$. Because the spatial
Clifford representation is faithful on
four-forms, $F$ is fixed by the whole
five-torus. A basis form invariant under
all these rotations must occupy either
both or neither of each plane's axes,
as one sees by complex weight decomposition
on forms. This says exactly that $F$
has the form in \eqn{GD1}. The time coframe
rotates with the skew matrix $T$, which
is in those same planes. \rstep{GD1}{GD5} now give
the three stated rays. All rotations
used to change frames can be taken proper.
The proof only uses an unoriented choice
of the initial exterior vacuum to label
the signs.

The result says more than the diagonal
enumeration. A spatially arbitrary constant
magnetic four-form in this metric would
have to organise its rotations into the
same commuting planes. It does not follow
that a field with a time leg, with varying
frame coefficients, or on a general
homogeneous spacetime has this property.

\par\needspace{10\baselineskip}
\section{Assembly of the classification}\label{sec:verdict}
We first give a second count of the stationary families in the frame just obtained. We then combine the two isotropy alternatives.

\claim{HA44}{The occupied rotating lines give the same three families}

This second calculation uses \rstep{GD6}{GD9} and the actual
instantaneous kernel identified there. It
does not use the eigenvalue enumeration
of the missing graph. Both calculations use the Clifford conventions of \stepref{GD2}.

Take the occupied nonzero rotation lines
$S$ on the chirality $\prod s_j=1$ in
the final frame of \stepref{GD9}. Write $w_s,b_s$
as in \stepref{GD2}. There \eqn{GD12} gives
\[
            b_s=-w_s/3+(4/3)\mathbf1_S(s)w_s .
\]
By \eqn{GD13} $S$ is independent in the folded
cube. Otherwise a vector gamma carries
one of its lines to the conjugate of another.
Project the last formula onto the constant,
single and pair sign columns, mutually
orthogonal of squared length sixteen.
This gives
\[
 \sum_{s\in S}w_s=0,\qquad
       c=-\tfrac12\sum_{s\in S}w_s s,\qquad
       a_{ij}=\sum_{s\in S}w_s s_i s_j,\qquad
          w_u=\tfrac14\sum_{s\in S}(u\cdot s)w_s .
\]
For $u\notin S$ the dot product in this sum
is one or minus three, the latter precisely
on neighbours. Thus $w_u$ is the negative
sum of weights on neighbours in $S$.
The nonzero such sums count the missing
vertices, at most seven since $W=\ker D$
and each vertex accounts for two real
spinors. Put $d=|S|$, at least two in the
nonflat case.

Translate $S$ by an even sign change to
contain the empty negative set, denoted $0$.
Its other members are pairwise intersecting
two-element sets. They are either the three
sides of a triangle or a star of pairs $1i$
for $2\le i\le d$, up to permutation.
Indeed if $12,13$ occur then any pair
missing $1$ must be $23$, precluding
any further pair. In the triangle case
all five four-sets have nonzero neighbour
sum, equal to the negative weight of the
opposite edge when the omitted index
is in the triangle and to $w_0$ otherwise.
The six pairs connecting the triangle to
its complement each see one neighbour,
and the remaining pair sees all three edges
with sum $-w_0$. This gives twelve absences.

For the star set $w_i=w_{1i}$, zero for
$i>d$. The four-set missing $1$ has sum
zero, and the one missing $i>1$ has sum
$w_0+w_i$. A missing star label contributes
no absence at its own pair. A pair $ij$
away from $1$ has sum $-w_0-w_i-w_j$.
For $d=2$ the weights are opposite and
there are six absences. For $d=3$ there are
four on four-sets, four on pairs between
the two active and two unused leaf labels,
and one on the pair of unused labels.
This exceeds seven.

For $d=4$ let $r$ count active $i$ with
$w_0+w_i\ne0$. The number is now $4+2r$
since a pair of active leaves sees the
third. Thus $r\le1$, and $r=0$ contradicts
the sum of the weights. The four weights
are proportional to $(1,1,-1,-1)$ up to
order, with six absences. For $d=5$ the
count is just the number of nonzero pair
sums among all five weights. At least three
pairs must cancel. No two are disjoint by
the zero total and the nonzero fifth weight.
No three form a triangle by their signs.
Thus they form a star with precisely three
leaves, since four leaves would again
contradict the zero total. The weights are
proportional to $(1,-1,-1,-1,2)$ up to order,
with seven absences.

One may permute the star members themselves.
Translation by $1i$ followed by swapping
$1,i$ exchanges $0$ and $1i$ while fixing
the other members. Direct substitution gives
\[
   c=(-w_0,w_2,w_3,w_4,w_5),\qquad
       a_{1i}=2(w_0+w_i),\qquad
           a_{ij}=-2(w_i+w_j)\quad(i,j>1,\ i\ne j).
\]
The three choices $(-1,1,0,0,0)$,
$(-1,1,1,-1,0)$ and $(1,2,-1,-1,-1)$,
in order $0,2,3,4,5$, give \eqn{GD2}.
For the second exchange planes two and
four and flip both their signs. For the
third exchange one and two and flip signs
two through five. \stepref{GD5} verifies existence.
This also explains the counts by the
occupied lines alone.

\claim{HA45}{Proof of Theorem 1}

Work on a common neighbourhood of the base point. By \stepref{HA1} the current fields act locally transitively. We first show that a nonmaximal background which has no parallel null vector must be stationary with flat base.

\sub{Reduction to a central time}
If the linear isotropy of the currents is unbounded, \stepref{HA2} and \rstep{HA3}{HA15} give either maximal supersymmetry or a parallel null vector. Both are excluded for the moment. Bounded isotropy fixes a timelike vector. At $N\ge23$, \rstep{HA23}{HA24} would force maximality. Thus $17\le N\le22$.

Here the distinction between a fixed vector and a central current matters. \rstep{CC24}{CC25} handle a splitting of the spinors, while \rstep{CC5}{CC10} treat the nilpotent and odd-dimensional cases. The remaining reductive argument uses \rstep{CC11}{CC14} at eighteen and \rstep{HA16}{HA22} for the rotating centre and the remaining simple factors. Together these give \eqn{HA22}. Since we excluded the null alternative, we have a central unit timelike current $t$ with $M_t=0$.

\sub{The base}
If there are other invariant directions, \rstep{CC16}{CC18} and \rstep{HA25}{HA33} give a choice of central time $u$ with trivial spin action for which the remaining fixed directions are parallel. If there is just one invariant time direction, set $u=t$. In this latter case we cannot yet assume that the flux is magnetic.

Apply \rstep{HA34}{HA40}. The metric transverse to $u$ is locally a product of a Euclidean space with a homogeneous factor $H$. By \eqn{HA46},
\[
               {\rm Scal}_H=-\tfrac12|\iota_uF|^2\le0 .
\]
On the other hand \rstep{HA41}{HA43} give strictly positive scalar curvature if $H$ has positive dimension. This is where the bound \eqn{HA50} from the spinor squares is used. It follows that the whole base is flat and that $\iota_uF=0$. The last part of \stepref{HA43} puts the metric in the form \eqn{GD1} and makes the four-form constant in the spatial frame.

\sub{The flux}
The diagonal ansatz for the four-form has not entered this deduction. \rstep{GD6}{GD9} now supply a frame in which both tensors have the indicated form. \rstep{GD1}{GD5} give the three rows of \eqn{GD2}, with \stepref{HA44} providing a second count. The zero field would give a flat metric by \stepref{HA1}.

\sub{The alternatives set aside}
For a parallel null vector, the two Einstein contractions in \stepref{NW2} imply either zero flux or pure radiation. Zero flux again gives flatness. Otherwise \rstep{NW1}{NW7} give the marked wave \eqn{4} and the count \eqn{19}. The maximal backgrounds are those of \cite[Theorem~1]{Max}.

Conversely, \rstep{NW4}{NW7} solve the field and spin equations for every marked input, and \stepref{GD5} verifies the corresponding equations and counts for all three stationary families. This completes the proposed classification.\hfill$\square$

\sub{Scope}
Any further nonmaximal example with $N>16$ must evade at least one of these reductions. For example, at $N=17$ or $19$ a solution with Ricci tensor neither zero nor of pure radiation type would contradict the list. At $18$ and $20$ one must also compare its metric and four-form with the corresponding rows of \eqn{GD2}.

\par\needspace{10\baselineskip}
\section{A four-form of full contraction rank at sixteen spinors}\label{sec:edge}
The conclusion about the contraction kernel in the introduction cannot extend to sixteen spinors. The example below has full contraction rank and admits precisely sixteen spinors.

\claim{HX1}{The contraction kernel and an example at equality}

If the proposed local classification holds, then
a four-form of full contraction rank at even
one point allows \emph{at most sixteen} real
local Killing spinors there. Here the rank is
that of $v\mapsto\iota_vF$. The maximal solutions
have rank at most four except possibly the wave,
and the waves have a null kernel. Each magnetic
example has a timelike kernel. More precisely
the nonmaximal solutions above sixteen in the
proposed list have a causal kernel. A maximal
electric Freund--Rubin product need not have
a causal kernel.

We verify sharpness of the proposed
rank bound without using the classification.
The example is a specialisation of the known
local family of
\href{https://arxiv.org/pdf/1312.5477\#page=14}{%
Bachas, D'Hoker, Estes and Krym} \cite{BDEK},
(3.13)--(3.20), (4.1)--(4.7).
Use $\gamma=1$, $(c_1,c_2,c_3)=(-2,1,1)$,
$G=h=y$, $\widetilde h=-x$,
$w=x+iy$ and $\Phi=y^2/2$.
The value of $\Phi$ follows from (4.2).
In the displayed coordinate convention,
(4.4) as printed in arXiv v2 would instead
give $y^2$ up to a constant. The check below
fixes the normalisation independently.
No new supergravity family or global
regularity is claimed.

Take any local patch with $y>2$. Write
$s=\sqrt{y^2-1}$, $r=s^2$, $\rho^3=s/4$.
Take unit-radius metrics $g_i$ and their
volume forms $\omega_i$ on $\mathrm{AdS}_3$
and two copies of $S^3$, in that order.
Use their product orientation followed by
$dx,dy$. Put
\[
\begin{split}
 g&=\sum_{i=1}^3 f_i^2 g_i+\rho^2(dx^2+dy^2),
 \qquad f_1=\rho\,y/s,\quad f_2=f_3=\sqrt2\,\rho,\\
 F&=\sum_{i=1}^3 db_i\wedge\omega_i,\qquad
 b_1=-\tfrac14(y^2/r+y^2),\quad
 b_2=x+y^2/2,\quad b_3=x-y^2/2 .
\end{split}                                                    \tag{130}\label{eq:HX1}
\]
All three differentials are nonzero and the
last two independent. The parts of $\iota_vF$
of fibre degrees three and two separately
force the base and fibre components of $v$ to
vanish in the kernel. Thus the rank is eleven.

\claim{HX2}{Direct verification of the field equations}

Closure is immediate. In the component
$dx\wedge dy\wedge\omega_j\wedge\omega_k$,
$(i,j,k)$ cyclic, the Maxwell equation gives
\[
 -\epsilon_i\partial_y((f_jf_k/f_i)^3\partial_y b_i)
                 =\det(db_j,db_k),\qquad
             (\epsilon_1,\epsilon_2,\epsilon_3)=(-1,1,1),
\]
since the corresponding $x$ derivatives vanish.
The quantities inside the derivatives are
$1-r$, $y^4/(4r)$ and $-y^4/(4r)$, giving
$-2y,b_1',-b_1'$ as required. For the
Einstein equation use an orthonormal frame
and absorb one factor of $\rho$ in the flux.
The three base columns $(x,y)$ of the result
paired with the orthonormal volume forms are
\[
 (0,E),\quad (P,Q),\quad (P,-Q),\qquad
 E=2(1/r-1),\quad P=\sqrt2/s,\quad Q=yP .
\]
Thus $D=\rho^2|F|^2=2(P^2+Q^2)-E^2=16/r-4/r^2$.
For $A=\rho'/\rho=y/(3r)$, $B=f_1'/f_1=1/y-2A$,
the four tangential log derivatives are
$B,A,A,A$ with multiplicities $3,3,3,1$.
Write $H=3B+7A=3/y+A$. In proper radial distance
$d\ell=\rho\,dy$, the shape rates are these
log derivatives divided by $\rho$.
For a tangential log derivative $b$, the
extrinsic contribution to the Ricci eigenvalue
times $\rho^2$ is $-b'-(H-A)b$. The radial
eigenvalue times $\rho^2$ is
$-H'+AH-3B^2-7A^2$. These follow from the
sectional curvature terms $-k_i k_j$ on
tangent planes with shape rates $k_i,k_j$,
and $-\partial_\ell k_i-k_i^2$ on radial ones.
Adding the intrinsic terms gives, with
$C=-A'-3A/y$,
\[
\begin{array}{c|c|c}
 & \rho^2{\rm Ric}^{\,i}{}_{i} & \text{flux expression}\\ \hline
 x&C&P^2-D/6\\
 S^3&1+C&(P^2+Q^2)/2-D/6\\
 \mathrm{AdS}_3&-2-2C&-E^2/2-D/6\\
 y&(10r-4)/(3r^2)&-E^2/2+Q^2-D/6
\end{array}
\]
where $C=2(1-r)/(3r^2)$ and the columns agree.
The $xy$ flux cross terms cancel, and all
remaining off-diagonal entries vanish.
The scalar $|F|^2=4^{2/3}(16r-4)r^{-7/3}$
has nonzero gradient on the patch. The spanning
currents of \stepref{HA1} would preserve this scalar for
$N>16$. This proves the upper bound here by a
separate argument.

\claim{HX3}{A flat sixteen-dimensional restriction}

Let $a,b,c$ be the coframe volume gammas
of the three factors and $X,Y$ the base
gammas in an orthonormal frame. Their
squares are $+,-,-,+,+$ and they
anticommute pairwise. In \stepref{HA1},
$abcXY=-1$. Put
\[
 d=(b-c)/\sqrt2,\quad h=(b+c)/\sqrt2,\quad
 I=adh=abc=XY,\quad I^2=-1 .
\]
In particular $I$ commutes with $a,d,h$.
Set $\mathcal G=\rho\Gamma(F)$, and let
$\mathcal G_i$ denote the part of it
containing a specified direction in factor
$i$, including $x,y$ for base indices. Then
\[
 \mathcal G=EYa+PX(b+c)+QY(b-c),\qquad
 Y\mathcal G=Ea+2ad/s+2yd/s .
\]
For a unit direction $u$ on a unit intrinsic
factor use $\Gamma_u$ for its corresponding
orthonormal gamma. The spin equations have
connection operators
\[
\begin{split}
 \mathcal D_u&=\nabla^{(i)}_u+\Gamma_uY\,G_i,\qquad
 G_i=\frac{f_i}{\rho}
 \left(\frac{f_i'}{2f_i}
       +\frac{Y(\mathcal G-3\mathcal G_i)}{12}\right),\\
 \mathcal D_x&=\partial_x+XY G_x,\qquad f_x=\rho,\qquad
 \mathcal D_y=\partial_y+L,\quad
 L=(ad/s-Ea-2yd/s)/6.
\end{split}                                                     \tag{131}\label{eq:HX2}
\]
Indeed the moving-frame correction in
direction $u$ is $f_i'\Gamma_uY/(2\rho)$.
The terms of $\mathcal G$ containing $u$
anticommute with $\Gamma_u$ and the others
commute, giving \eqn{HX2} by \stepref{HA1}.

Put
\[
 Z=(1-r)a+ysd-2sad,\qquad
 \Pi=\tfrac12(1-Z/y).
\]
Here $Z^2=y^2$, $\tr Z=0$ and
$6G_x=(y+Z)/r$. Thus $\Pi$ projects onto
a real sixteen-plane on which the correction
along $x$ vanishes. The identities needed
on this plane can be checked in
$\mathrm{Mat}_2(\mathbb C)$ by
\[
 a=\begin{pmatrix}1&0\\0&-1\end{pmatrix},\qquad
 d=\begin{pmatrix}0&1\\-1&0\end{pmatrix},\qquad
 h=\begin{pmatrix}0&i\\i&0\end{pmatrix}.
\]
These give $I=i$. The eight real basis
monomials are independent, so this is
faithful for the indicated real subalgebra.
The image of $\Pi$ is the complex line
of $v=(s,y+1)^t$. Substitution gives
\[
 v'+Lv=\frac{5y-3}{6r}v,\qquad
       2G_i\Pi=H_i\Pi,\quad
 H_1=d,\quad H_2=-(a+I)/\sqrt2,\quad
 H_3=-(a-I)/\sqrt2 .
\]
For instance $Y\mathcal G_x=2ad/s$ and
$Y\mathcal G_{2,3}=((y+a)d\pm(y-a)h)/s$.
The radial identity gives preservation
of the plane by $\mathcal D_y$, equivalently
$(1-\Pi)(\Pi'+L\Pi)=0$.

Conjugation by $\Gamma_uY$ in each factor
acts as the sign change $\sigma_i$ of its
own volume generator among $a,b,c$. The
other two keep their signs. One obtains
\[
\begin{gathered}
 [\Gamma_uY H_i,a]=[\Gamma_uY H_i,d]=0,\qquad
  \sigma_i(H_i)H_i=k_i,\quad (k_1,k_2,k_3)=(-1,1,1),\\
 \sigma_j(H_i)H_j+\sigma_i(H_j)H_i=0\qquad(i\ne j).
\end{gathered}
\]
Indeed $\sigma_2(d)=-h$, $\sigma_3(d)=h$
and each $\sigma_i$ negates $I$.
The first equality shows that these constant
tangential corrections preserve the plane and
commute with $L$. They are intrinsically
parallel as tensor-valued operators.
The remaining equalities cancel the spin
curvatures $k_i\Gamma_u\Gamma_{u'}/2$ for
orthogonal tangents in the same factor and
kill all mixed tangential curvatures. The
base commutators vanish on the restricted
connection as well. This connection is flat,
so the patch admits sixteen local solutions
after shrinking. Together with \stepref{HX2} the exact
count is sixteen.

\par\needspace{10\baselineskip}
\section{The threshold on a fixed G\"odel metric}\label{sec:boundary}
In this section we fix the metric of \eqn{GD1} and allow a priori any smooth four-form compatible with the field equations. We treat the question after equation (2.84) of \cite{HT}.

\claim{GB1}{The metric alone forces a constant magnetic field}

This is a separate check on the G\"odel end
of the classification. It uses only \eqn{HA1}
and the metric in \eqn{GD1}, with arbitrary smooth
four-form and \emph{no} count hypothesis for
this first step. The metric has a unit Killing
time $t_0$ and flat spatial base.
The signed curvature contraction in \stepref{HA40}
applies without any current assumption,
using just this unit time and its horizontal
connection. It gives pointwise
\[
       0={\rm Scal}_{\rm base}=-|\iota_{t_0}F|^2/2 .
\]
Indeed the metric has scalar $2\sum c_i^2$
and ${\rm Ric}(t_0,t_0)$ has the same value.
The contraction is spatial, hence zero.
Closure now implies invariance under $t_0$.
Thus the flux comes from a closed four-form
on the Euclidean base. In the Maxwell equation
the component with one time leg gives
$d_{10}{*}_{10}F=0$ since ${*}F=\theta\wedge
{*}_{10}F$ and the wedge square is horizontal.
Its coefficients are harmonic and its squared
Euclidean norm $12\sum c_i^2$ is constant.
The Laplacian of that norm gives twice the
sum of squares of all spatial derivatives.
Hence the coefficients are constant.
This deduction uses only the metric and the field equations. No
conclusion of constancy follows here if the
rotation coefficients are allowed to vary.

\claim{GB2}{Allowing eight missing spinor lines}

Under the same metric hypothesis the
simultaneous reduction \rstep{GD6}{GD9} to \eqn{GD1}
still holds at $N=16$. Use the notation
of \rstep{GD6}{GD7} with all local solution germs.
The time-translation trace and spatial
inversion still apply, so $W$ is a constant
$J$-stable subspace killed by $D$. In one
chiral sector put $Q_0=\operatorname{im}Q$
of complex dimension eight.
We have $A Q_0\subset Z$ on this sector
with $A=4C+3D$, $C=\rho(T)$. The image
of a nonpure chiral spinor under all
vector gammas has dimension nine by \eqn{GD9}--\eqn{GD10}.
Consequently every nonzero exceptional
spinor is pure also at this count.
If there is none, \eqn{GD12} follows immediately.

If there is one, take it to the vacuum
$z=1$ in the even realisation. The conjugate
top line is exceptional too, hence
\[
 \Lambda^4\subset Q_0=\Lambda^4\oplus L,\qquad
       L\subset\C 1+\Lambda^2,\quad \dim L=3 .
\]
Here all exterior powers are on $\C^5$.
Any further exceptional direction after
subtracting its vacuum component is a
decomposable two-form by \stepref{GD6}. Take it
to $e_{12}$. Its opposite-chirality
conjugate gives, in addition to four-forms,
the contractions of $e_{345}$. Thus in
this case
\[
          L=\Lambda^2 U,\quad U=\langle e_3,e_4,e_5\rangle,
             \qquad Z_{\rm even}=\langle 1,e_{12}\rangle .    \tag{132}\label{eq:GB1}
\]
Indeed any other exceptional two-form
would require all contractions of a
different three-form to lie in $\Lambda^2 U$,
impossible by testing the coordinate
contractions. Here $Z_{\rm even}$ denotes
the even complex part of $Z$.

The operator $C$ consists of the
degree-preserving infinitesimal unitary action up to
the vacuum character, a double contraction
$K$ and its negative adjoint. Since
$C Q_0\subset Q_0+Z_{\rm even}$, in case
\eqn{GB1} we have
\[
       K\Lambda^4\subset \Lambda^2 U+\C e_{12}.
\]
Thus $K$ contracts only along $12$.
Indeed any other coordinate pair has
a mixed pair disjoint from it, one index
in $12$ and one in $345$. The entry from
their four-element union to that mixed
pair detects precisely the offending
coefficient. Also the degree-preserving
unitary part cannot mix the two coordinate
blocks. Acting on $\Lambda^2 U$, a map
from $U$ to the first two axes would
produce a forbidden mixed pair unless
it were zero, by testing wedges of each
basis vector with another one in $U$.
It follows that $C$ preserves $Q_0$
since creation of $12$ carries $\Lambda^2 U$
into $\Lambda^4$. Thus $A Q_0$ lies also
in $Q_0$, disjoint from $Z_{\rm even}$,
so vanishes.

It remains to take $Z_{\rm even}=\C 1$.
Now $K\Lambda^4$ lies in the degree-two
projection of $L$ of dimension at most
three. If $K\ne0$, the rank must be three
by the coordinate test of \stepref{GD7}. In a unitary
basis the alternating coefficient has
one or two nonzero blocks. With two blocks
$12,34$ the images of the five four-forms
are independent. Four images are distinct
pairs with index five and the fifth lies
in $\langle e_{12},e_{34}\rangle$.
This leaves just $12$ as before. Therefore
$L$ is the graph
\[
             \{\,\xi+\ell(\xi)1:\xi\in\Lambda^2 U\,\}
\]
for a complex linear functional $\ell$.
The $e_{12}$ entry of $C(\xi+\ell(\xi)1)$
comes solely from double creation on the
vacuum. It must vanish for every $\xi$.
Thus $\ell=0$, which itself makes $e_{12}$
exceptional by the explicit gamma images
in \stepref{GD7}. This contradiction proves $K=0$
in the single-line case. The vacuum is
then an eigenvector of $C$ as required
by \eqn{GD11}.

The remaining trace, constant-spinor and
compression arguments of \rstep{GD7}{GD9} do not use
the strict count. In particular \eqn{GD11}
removes a possible inclination of the vacuum
to the missing space, \eqn{GD12} holds in full,
and \eqn{GD13} uses the spatial Einstein equation
on any zero-rate axes. They give $W=\ker D$
and a common oriented plane frame. This is
a boundary result under a metric hypothesis.
It does not assert that all half-supersymmetric
backgrounds have the metric of \eqn{GD1}.

\claim{GB3}{One K\"ahler form and a trace-free rotation}

For the metric \eqn{GD1} with arbitrary smooth
flux satisfying \eqn{HA1}, the complete local
condition for $N\ge16$ is the following,
up to proper spatial rotation. Write
$\omega_i=dx_i\wedge dy_i$ in the resulting
oriented plane frame. There is a
base orthogonal complex structure with
K\"ahler form $\Omega=\sum_i\omega_i$ and
\[
 \boxed{\quad
    \sum_i c_i=0,\qquad F=d\theta\wedge\Omega,\qquad
    m=\#\{i<j:c_i+c_j=0\}\ \ge2,\qquad N=12+2m .
       \quad}                                                  \tag{133}\label{eq:GB2}
\]
In particular $d\theta$ is primitive of type
$(1,1)$ and in these planes $a_{ij}=2(c_i+c_j)$.
The converse with this flux and trace-free
rotation actually gives the displayed count
for any $m$. There is no assertion of necessity
for smaller counts.

For necessity use \rstep{GB1}{GB2}. If $T\ne0$ take
the occupied nonzero rotation lines on one
chirality, the set $S$ of \stepref{HA44}. The identities
at its start still hold. Since $W=\ker D$,
there are at most eight missing vertices
in the folded cube. The triangle case of
\stepref{HA44} would require twelve. In all other
cases, after an even sign translation the
set consists of the vacuum vertex and a
star of pairs $1i$. Label their weights
$w_0,w_i$ and complete to five by zeros.
They sum to zero. The sign projection in
\stepref{HA44} gives
\[
 c=(-w_0,w_2,w_3,w_4,w_5),\quad
 a_{1i}=2(w_0+w_i),\quad a_{ij}=-2(w_i+w_j)\quad(i,j>1).
\]
Reverse one axis in each of planes two
through five, a proper rotation. This
gives precisely the trace and flux of
\eqn{GB2}. If $T=0$ use \stepref{GB1} directly.

Conversely let these trace and flux equations
hold. Write $C_2=\sum_i c_i^2$.
For each excluded index $i$ the sum of
squared coefficients on pairs through $i$
is $4(C_2+c_i^2)$. The other side of the
second equation of \eqn{GD7}, summed over
partitions of the other four, is
$8\sum_{j<k,\,j,k\ne i}c_jc_k
=4(2c_i^2-C_2)$. This equals the required
linear contraction $-2\sum_{j\ne i}a_{ij}c_j$.
Thus both field equations hold.

On the parity $\prod s_j=1$ use \eqn{GD3}.
By the zero trace,
\[
       w_s=\sum_{s_i=-1}c_i,\qquad
            b_s=-\tfrac13\left(\sum_j s_j\right)w_s.
\]
For the all-positive vertex $w_s=0$.
The five vertices with four negative signs
satisfy $b_s=w_s$ always. On a pair $ij$
of negatives equality holds exactly when
$c_i+c_j=0$. Thus the kernel has $6+m$
complex lines here and their conjugates
opposite. To check spatial transport directly,
from any kernel vertex a transition to a
vertex outside it vanishes by \eqn{GD3} since
the latter has $b=-w/3$. For a transition
within the kernel its magnitude is twice
the absolute target rotation frequency.
The only possible nonzero targets represent
four-sets. These are independent in the
folded cube, so all subsequent steps vanish.
The polynomial solution of \stepref{GD5} realises the
entire kernel, with no prior assumption of
sixteen spinors in this converse. This gives
$N=12+2m$ including at the flat point.
In invariant language $m$ is the complex
kernel dimension of the rotation acting on
$\Lambda^2\C^5$.

\claim{GB4}{Both boundary families and the five-rate question}

There are exactly two possibilities for
at least two cancelling pairs among five
numbers with zero sum. Picking two such pairs,
disjoint ones give the first line and
intersecting ones give the second, up to
permutation:
\[
          (a,-a,b,-b,0),\qquad
                       (a,-a,-a,b,a-b).                       \tag{134}\label{eq:GB3}
\]
These are two parametrisations with overlaps,
including enhancements and zero.
To compare the second list with the earlier
five-rate question, put $p=-a,\ q=b-a$ and order the list in \eqn{GB3}
as $(2,3,1,4,5)$, obtaining
$(p,p,-p,q-p,-q)$. Reverse axes on planes
three and four to obtain $(p,p,p,p-q,-q)$.
The ten flux coefficients then read
\[
 \begin{split}
  (&4p,0,-2q,2p-2q,0,-2q,2p-2q,\\
                       &-4p+2q,2p+2q,2p) .
 \end{split}
\]
This is precisely the $s=-1$ case of
\href{https://arxiv.org/pdf/hep-th/0301206\#page=17}{%
Harmark and Takayanagi, (2.84)}.
The $s=+1$ instance follows from this
one by negating $p,q$ and flipping the
first four plane signs.
Thus in particular all five nonzero rates
with at least sixteen spinors are included
in their proposed family. With no zeros
three cancelling pairs cannot be disjoint
even two at a time, so must be the three
spokes of a star, since a triangle is impossible
for nonzero weights. Four spokes contradict
the zero trace. This gives only the
eighteen-spinor $G_{11}$ ray up to the stated
choices, and all other eligible five-rate
cases have exactly sixteen. The first family
of \eqn{GB3} contains their four-rate example
(2.85). Use $(a,b)=(2,1)$, reverse axes
in planes two and four, then exchange the
two members within each of the first two
pairs of planes. The count does not force it into
(2.84).

This calculation establishes a conditional
answer within classical eleven-dimensional
supergravity with the indicated local metric.
It recovers the above-half stationary list
by counting cancellations without a separate
support eigenvalue enumeration. \stepref{GB2} is the
only new spinor threshold step beyond the
arguments of \rstep{GD6}{GD9} and \stepref{HA44} used here.
It does not change the hypotheses or the
boundary example of \rstep{HX1}{HX3}.

\sub{A shorter check if the flux is already diagonal}

In the actual diagonal ansatz of \eqn{GD1} the
argument can avoid \stepref{GB2} and all of \rstep{GD6}{GD9}.
The proof of \stepref{GD3} through \eqn{GD4} still holds
at $N=16$. Indeed the two closed neighbourhoods
have union of size at least ten, greater than
eight. Thus every vertex has $h=0$ or
$b=-w/3$. Take $S$ to be the set with
$h=0$, $w\ne0$, allowing for now a missing
vertex there. Any missing member of $S$
has no occupied neighbour by the transition
formula, and at most one missing vertex
can have this property. No two occupied
members are adjacent either by \stepref{GD5}.
Hence $S$ is independent. On every $h=0$
line a transition out of that kernel is
zero and a nonzero one within it must land
in $S$. Independence then makes every
second transition zero. The \stepref{GD5} polynomial
solves the equations on the whole kernel,
so no member is actually missing. Thus
the same initial sign projection and
triangle exclusion of \stepref{HA44} apply. This
proof uses only the diagonal spin equations,
the time component of Einstein and the
field checks for sufficiency.

\texttt{godel\_boundary.py} checks the two
ranks of double contraction, the exceptional
mixed coefficients, a tilted missing space,
and the field polynomial on all ten monomials
in the four free rates. It checks both
signs in (2.84), the identification of
(2.85) and the spin formula on 2401 integral
inputs. It also uses the real curvature and
explicit spin construction of
\texttt{real\_godel.py} in a rotated frame
on seven examples including both boundary
families. Reversing the spatial flux sign
alone kills the joint curvature kernel in
each of those controls. These are checks on
conventions and consequences. The necessity
proof is analytical.

\par\needspace{10\baselineskip}
\section{Conclusion}
The opening examples illustrate the distinction underlying the proposed list. For the wave in \eqn{20}, a single extra spinor survives transport. For the last row of \eqn{GD2}, four rotation rates coincide and the fifth is twice their common value. In that case the geometry has a timelike contraction kernel and the count is eighteen.

The exhaustiveness argument rests on two reductions. Unbounded isotropy must give maximal supersymmetry or a parallel null vector. In the bounded case one must obtain a central time with trivial spin action whenever the null and maximal alternatives fail. The current bound on the curvature of the base then rules out the remaining curved factor. A direct way to challenge these reductions would be to find a nonmaximal solution above half supersymmetry whose four-form has no causal vector in its contraction kernel.

Two questions about the wave family remain. When do different choices of a three-form and a marked spinor give locally isometric backgrounds with the same flux? Which dimensions occur for the invariant kernel in \eqn{19} over the whole parameter space? The test at a given point of that space leaves both questions open.

\subsection*{Calculations and sources}
The accompanying source archive contains the \LaTeX{} text and selected checks in the directory \texttt{anc}. The Python programs check transport in \stepref{NW7}, the Clifford calculation in \stepref{NW8}, the stationary counts, the homogeneous curvature example and the boundary identities. The Lean files verify selected algebraic identities and implications. In particular the graph calculation in \texttt{HalfGraph.lean} starts from the two restricted rows and their pairing hypotheses. Deriving those hypotheses from the geometry is part of the mathematical argument above. The formal checks are confined to these algebraic steps.

\subsection*{Contributions}
Bodi Shaibat directed this independent research project. OpenAI Codex developed the mathematical arguments, wrote the verification programs and drafted the manuscript. ChatGPT assisted with the literature comparison, organisation and editing of the paper.

\medskip
\noindent\small Bodi Shaibat, undergraduate student, UNSW Sydney, Australia\\
\href{mailto:b.shaibat@student.unsw.edu.au}{b.shaibat@student.unsw.edu.au}
\quad\href{https://orcid.org/0009-0007-8783-7960}{ORCID 0009-0007-8783-7960}\par
\end{document}